\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,longtable}
\usepackage[margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Quantum affine representations and cluster characters},pdfauthor={Hernandez Juan}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\g}{\mathfrak g}

\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gr}{Gr}

\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\Supp}{supp}

\DeclareMathOperator{\coker}{coker}

\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\add}{add}

\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\IC}{IC}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Ad}{Ad}
\newcommand{\chq}{\chi_q}
\newcommand{\one}{\mathbf 1}

\title{Quantum affine representations and cluster characters}
\author{Hernandez Juan}
\date{19 November 2026}
\begin{document}
\begin{abstract}
We prove that cluster monomials in the shifted cluster algebra of finite simply laced type represent real simple classes. We establish the correspondence between rigid objects and real simple modules in every finite Hernandez--Leclerc window after removing frozen tensor factors, including the correspondence between indecomposable objects and prime modules, and prove the generic-kernel formula for their truncated $q$-characters. We disprove Hernandez's conjectural description of simple modules over truncated shifted quantum affine algebras by a type $G_2$ counterexample.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{intro:section}

Quantum affine representations carry two related kinds of character data.
Ordinary weights record the action of the finite Cartan algebra; rational
$\ell$-weights record the joint eigenvalues of all Drinfeld Cartan currents.
Cluster structures on their Grothendieck rings relate tensor or fusion
products to mutation, while quiver Grassmannians express character
coefficients through Euler characteristics. We prove the shifted
cluster-monomial assertion of Hernandez and the two real--rigid and
generic-kernel conjectures of Duan--Schiffler. We also give a counterexample
to Hernandez's finite-chain description of simple modules over truncated
shifted quantum affine algebras.

\subsection{Characters and cluster categorification}

The quantum groups of Drinfeld and Jimbo arose from deformations of
enveloping algebras and the Yang--Baxter equation \cite{Dri87,Jim85}.
For quantum affine algebras, the current presentation makes the Cartan
eigenvalues into rational functions. Chari and Pressley classified
finite-dimensional simple representations in rank one and then developed
the general classification by Drinfeld polynomials \cite{CP91,CP95}.
This parametrization specifies the highest $\ell$-weight, but the remaining
$\ell$-weights and the decomposition of tensor products require finer
information.

Frenkel and Reshetikhin introduced the $q$-character homomorphism
\cite{FR99}. It takes a finite-dimensional representation to the sum of
its $\ell$-weight monomials, with their multiplicities, and is injective
on the Grothendieck ring. Multiplication of $q$-characters records tensor
product. The highest monomial of a simple finite-dimensional module is
dominant, and its other terms are
obtained by multiplying inverse simple-root monomials. In simply laced
type, Nakajima's quiver-variety construction realizes representations and
their character data geometrically, with intersection cohomology
distinguishing simple objects from standard ones \cite{N01}. This supplies
both a deformation of the character ring and positive multiplicity
polynomials.

Fomin and Zelevinsky introduced cluster algebras in their study of total
positivity and canonical bases \cite{FZ02}. Their exchange relations
generate distinguished Laurent polynomials from an initial seed. Additive
categorification gives a different interpretation of these relations:
indecomposable summands of reachable cluster-tilting objects represent
cluster variables, and sums of summands from one such object represent
cluster monomials. Caldero and Chapoton expressed cluster
variables through Euler characteristics of quiver Grassmannians in the
Dynkin case \cite{CC06}. Palu extended cluster characters and their
multiplication formula to triangulated $2$-Calabi--Yau categories
\cite{Palu08}. Amiot constructed the generalized cluster categories
associated with Jacobi-finite quivers with potential \cite{Amiot09}.
These constructions provide the additive categories and the
$F$-polynomials used below.

Hernandez and Leclerc introduced monoidal categorification by quantum
affine representations \cite{HL10}. Here a simple module is \emph{real}
if its tensor square is simple. A nontrivial simple module is
\emph{prime} if it has no factorization into two nontrivial tensor
factors. They introduced finite
level subcategories $\cC_\ell$ and related their Grothendieck rings to
cluster algebras. Nakajima proved the corresponding results in the
level-one geometric setting \cite{N11}. Hernandez's tensor-product theorem
shows that a product of finite-dimensional simple modules is simple
exactly when every pairwise product is simple \cite{H10}. In particular,
all positive tensor powers of a real simple module are simple.

Hernandez and Leclerc subsequently constructed a cluster algorithm for
Kirillov--Reshetikhin $q$-characters and introduced the generic-kernel
description in terms of a quiver with potential \cite{HL16KR}. Their
formula identifies normalized characters with $F$-polynomials obtained
from general maps between injective modules. The relation between real
simple representations and arbitrary rigid objects goes beyond the
objects produced by a specified sequence of mutations. The monoidal
categorification results developed by Kashiwara, Kim, Oh, and Park
\cite{KKOP21}, and the cluster structures considered by Duan and
Schiffler \cite{DS26}, provide the cluster-monomial direction.

Duan and Schiffler allow an arbitrary height function $\xi$ on the
Dynkin diagram and define the finite categories $\cC_\ell^{\le\xi}$
\cite{DS26}. They construct the compatible quantum seeds and their finite
Jacobian algebras, prove the real--rigid correspondence at level one,
and establish further cases of finite cluster type. Their journal
Conjectures 6.1 and 6.2 ask for the correspondence and the generic-kernel
formula at every finite level. These are Conjectures 5.21 and 5.22 in
the second arXiv version. The correspondence includes all rigid objects
and all real simples after removal of the frozen tensor factors.

The classification theorem of Duan and Schiffler in \cite[Theorem 3.5]{DS26b}
assumes multiplicative reachability; its Corollary 3.7 concerns reachable
objects. Baur, Fu, and Li formulate a general correspondence between
additive and monoidal categorifications and prove further relations and
cases \cite{BFL26}; the general real--rigid comparison remains their
Conjecture 3.14. Negu\c{t}'s quiver-moduli construction gives character
formulas involving critical $K$-theory \cite{Negut25}. The formula in
Duan--Schiffler Conjecture 6.2 uses the ordinary Euler characteristic of
the prescribed generic kernel. Theorems~\ref{thm:rigid-real-main} and
\ref{thm:character-main} give these two original conclusions for every
finite height window.

\subsection{Shifted algebras and truncations}

Hernandez and Jimbo constructed asymptotic representations and the
prefundamental modules of quantum affine Borel category $\cO$
\cite{HJ12}. Their highest $\ell$-weights are rational functions, and
their transfer matrices enter Baxter relations. Hernandez and Leclerc
identified cluster structures in suitable Grothendieck rings of this
category \cite{HL16O}.

Finkelberg and Tsymbaliuk introduced shifted quantum affine algebras and
their relations to quantized $K$-theoretic Coulomb branches \cite{FT19}.
Hernandez developed their category $\cO$, highest-weight classification,
fusion products, finite-dimensional modules, and polynomial truncations
\cite{H23}. A positive prefundamental shifted module is
one-dimensional. The finite-dimensional shifted categories therefore
provide initial seeds different from the finite-dimensional ordinary
categories used in the Duan--Schiffler problem. Fusion gives multiplication
on the sum of shifted Grothendieck groups; Hernandez and Zhang proved
closure of finite-length modules under this multiplication \cite{HZ25}.

Geiss, Hernandez, and Leclerc constructed, in simply laced type, a family
of shifted cluster structures indexed by the Weyl group \cite{GHL24}.
The longest Weyl group element gives the cluster algebra whose completion
is the shifted Grothendieck ring. Its initial variables are the
Weyl-indexed $Q$-variables related by extended $QQ$ systems
\cite{FH24,GHL24}. Their general cluster-monomial simplicity assertion
appears as Conjecture 9.16 in \cite{GHL24} and as Conjecture 9.10 in
Hernandez's ICM lecture \cite{HICM26}.

The subsequent work of Kamnitzer, Labelle, Leroux-Lapierre, Pinet, and
Weekes relates truncated shifted Yangians and the bi-infinite
Bott--Samelson variety and establishes the relevant simply laced
$Q$-variable results \cite{KLLLPW26}. Geiss, Hernandez, and Leclerc extend
the cluster constructions to nonsimply laced types and develop cluster
expansions in \cite{GHL26}. That paper distinguishes the simple
$Q$-variables from the general cluster-monomial assertion, which appears
as its Conjectures 11.11 and 11.18. Our first theorem concerns the original
finite simply laced assertion, with the prescribed embedding and its
weight normalization.

Truncations introduce a different question. For a tuple of polynomials
$P$ with constant term 1, the auxiliary Cartan series become polynomials
of prescribed degrees. Hernandez related the resulting simple modules
to mixed characters constructed using Langlands dual data \cite{H23}.
The formulation in \cite[Conjecture 11.4]{HICM26} permits a finite
sequence of polynomial truncation parameters, each obtained from the
mixed character of its predecessor. Its Example 11.7 already shows why
one step does not suffice in general. Varagnolo and Vasserot construct
geometric categories, completed-localization equivalences, and character
comparisons for shifted affine quantum groups and Coulomb branches
\cite{VV25}. Their monomial-crystal identification remains Conjecture
4.4.7. Our type $G_2$ example constructs a simple in the original
polynomial truncation whose highest label makes the two assertions of
the ICM conjecture incompatible.

\subsection{Statements of the results}

Fix $q\in\C^*$ which is not a root of unity. In the first three theorems,
$\g$ is a finite-dimensional simple Lie algebra of type $A$, $D$, or
$E$, with Dynkin vertex set $I$. For a highest $\ell$-weight $h$, write
$L(h)$ for the corresponding simple module. Multiplication in shifted
category $\cO$ means fusion; multiplication in the ordinary
finite-dimensional category means tensor product.

For the first theorem, let $P$ be the weight lattice,
$\overline P=\tfrac12P$, and let
$\omega_i$ be the fundamental weights. Write $P_{i,r}$ for the rational
$\ell$-weight whose $i$th component is $1-q^rx$ and whose other
components are 1. For a pure divisor $p=\prod P_{i,r}^{e_{i,r}}$, put
\[
 \Omega(p)=\sum_{i,r}\frac r2e_{i,r}\omega_i.
\]
The symbol $[\lambda]$ denotes the constant weight class. Let
$\cA_{w_0}=\cA_{\Gamma'_\infty}$ be the shifted cluster algebra of
\cite{GHL24,HICM26}, and let $\mathcal I$ be its prescribed embedding
in the shifted Grothendieck ring with coefficients extended from
$\Z[P]$ to $\Z[\overline P]$. Its explicit
seeds, formal series, and normalization are recalled in
Section~\ref{sh:section}.

\begin{theorem}\label{thm:shifted-main}
For every cluster monomial $M$ of $\cA_{\Gamma'_\infty}$ there is a pure
highest divisor $p_M$ such that
\[
 \mathcal I(M)=[-\Omega(p_M)]\,[L(p_M)].
\]
The fusion square of $L(p_M)$ is simple. Thus every cluster monomial
represents a real simple class under the prescribed weight normalization.
\end{theorem}

For the next two theorems, a height function is a map $\xi:I\to\Z$
with $|\xi_i-\xi_j|=1$ whenever $i,j$ are adjacent. For $\ell\ge1$, put
\[
 \widetilde W=\{(i,r):r=\xi_i-2\ell,\xi_i-2\ell+2,\ldots,\xi_i\},
 \qquad W=\{(i,r)\in\widetilde W:r>\xi_i-2\ell\}.
\]
Let $\cC_\ell^{\le\xi}$ be the category of ordinary finite-dimensional
type-one modules whose simple constituents have dominant highest
monomials $m=\prod_{\widetilde W}Y_{i,r}^{u_{i,r}}$, $u_{i,r}\in\N$.
Here $Y_{i,r}=Y_{i,q^r}$ is the usual fundamental $\ell$-weight variable.
The frozen highest monomials are
\[
 f_i=\prod_{r=\xi_i-2\ell,\,\mathrm{step}\,2}^{\xi_i}Y_{i,r}.
\]
Let $A=A_\ell^\xi$ be the finite mutable Jacobian algebra of
\cite[Section 3.2]{DS26}, let $\cC_A$ be its Amiot category, and let
$T$ be its canonical cluster-tilting object. An object $M$ is rigid if
$\Ext^1_{\cC_A}(M,M)=0$. Its Duan--Schiffler degree is
$g(M)=\ind_T(M[-1])\in\Z^W$. The index is the difference of the
multiplicities of the two terms in a minimal $\add(T)$ presentation.
The quiver, potential, and these conventions are specified in
Section~\ref{ds:section}.

For a highest monomial $m$, extend $u$ by zero outside $\widetilde W$
and define
\begin{equation}\label{intro:g}
 g_{i,r}(m)=u_{i,r}-u_{i,r-2},\qquad(i,r)\in W.
\end{equation}
For any $g\in\Z^W$, its unique nonnegative row multiplicities $u$
satisfying \eqref{intro:g} and $\min_r u_{i,r}=0$ are obtained by
integrating these differences and subtracting the row minimum.

\begin{theorem}\label{thm:rigid-real-main}
The equality $g(M)=g(m)$ defines a bijection between isomorphism classes
of rigid objects of $\cC_A$ and real simple modules $L(m)$ in
$\cC_\ell^{\le\xi}$ having no tensor factor $L(f_i)$. Under this
bijection, indecomposable rigid objects correspond exactly to real prime
simple modules other than the $L(f_i)$.
\end{theorem}

Let $I_{i,r}$ be the indecomposable injective $A$-module with simple socle
at $(i,r)$. Define $K(m)$ as the kernel of a general map
\begin{equation}\label{intro:kernel}
 \bigoplus_{(i,r)\in W}I_{i,r}^{[-g_{i,r}(m)]_+}
 \longrightarrow
 \bigoplus_{(i,r)\in W}I_{i,r}^{[g_{i,r}(m)]_+},\qquad
 [a]_+=\max(a,0).
\end{equation}
For a finite-dimensional $A$-module $K$, put
\[
 F_K(y)=\sum_{e\in\N^W}\chi(\Gr_e(K))\prod_{(i,r)\in W}y_{i,r}^{e_{i,r}},
\]
where $\Gr_e(K)$ is the projective variety of submodules of dimension
vector $e$, and $\chi$ is the topological Euler characteristic. Define
the ordinary root monomial
\[
 A_{i,r-1}=Y_{i,r-2}Y_{i,r}\prod_{j\sim i}Y_{j,r-1}^{-1}.
\]
The truncation $\chq(L(m))^{\le\xi}$ retains the monomials in the
original Hernandez--Leclerc spectral window; its exact relation to
the root variables is proved in Proposition~\ref{geo:original-truncation}.

\begin{theorem}\label{thm:character-main}
For every real simple $L(m)\in\cC_\ell^{\le\xi}$ having no tensor factor
$L(f_i)$, the general kernel in \eqref{intro:kernel} satisfies
\[
 m^{-1}\chq(L(m))^{\le\xi}
 =F_{K(m)}\bigl((A_{i,r-1}^{-1})_{(i,r)\in W}\bigr).
\]
\end{theorem}

For the last theorem, take $\g$ of type $G_2$, with vertex 1 long,
Cartan matrix $\left(\begin{smallmatrix}2&-1\\-3&2\end{smallmatrix}\right)$,
and $(q_1,q_2)=(q^3,q)$. The notation $z_{i,k}$ denotes the tuple with
component $1-q^kx$ at $i$ and component 1 at the other vertex.

\begin{theorem}\label{thm:truncation-main}
Hernandez's Conjecture 11.4 is false. Its two assertions are incompatible
for the polynomial parameters $P_L=z_{2,-3}$, $P_R=z_{2,1}$, and
$P=P_LP_R$. The original polynomial truncation at $P$ has the simple
highest-weight module with rational weight
\[
 \begin{aligned}
 \Psi_{*,1}(x)&=q^4(1-q^{-6}x)(1-q^{-4}x)(1-x)(1-q^2x),\\
 \Psi_{*,2}(x)&=q^{-4}
 \frac{1-q^{-3}x}{(1-q^{-7}x)(1-q^{-1}x)}.
 \end{aligned}
\]
\end{theorem}

\subsection{Proofs}

The proof of Theorem~\ref{thm:shifted-main} compares a finite set of
mutations in an inserted shifted seed with mutations in the
finite-dimensional shifted category. The comparison keeps the full
exchange divisor at each relevant vertex. Its error is confined to
spectral parameters below a movable lower boundary. The local shuffle
description of Hernandez and Negu\c{t} \cite{HN26} implies that
multiplication of a highest weight by a unit at a fixed finite spectral
set leaves the corresponding normalized character coefficients unchanged.
This identifies the prescribed $QQ$ solution with actual simple
characters and then treats a whole cluster monomial and its square.

For Theorem~\ref{thm:rigid-real-main}, tensor powers and local residue
bounds first force strict inequalities on the nonhighest support of a
real simple character. Quantum triangular and theta bases convert these
inequalities into the absence of semistable walls next to its degree
vector. A source-framing calculation detects the actual walls, including
their critical multiplicities. The two-term silting chambers then give
a rigid object with the required degree.

For the reverse direction, an exact category of projective modules over
the Dynkin preprojective algebra, equipped with a degree-two operator,
lifts every rigid object. A framing potential realizes the submodule
varieties of its generic kernel as proper components of critical loci.
The decomposition theorem gives nonnegative integer coefficients in the
simple quantum-character basis. Hyperbolic restriction gives an exact
tensor-power identity. A degree comparison in the quantum torus eliminates
every lower simple constituent. The weight-one action on the potential
then identifies the resulting character with the ordinary Euler
$F$-polynomial. Restriction of injective copresentations and a maximal
spectral-excess argument return this formula to the original finite
window, proving Theorem~\ref{thm:character-main}. An evaluation-map
calculation identifies direct-sum and prime decompositions.

The proof of Theorem~\ref{thm:truncation-main} constructs a simple from
the small resolution of the hypersurface $BA_L=0$. Explicit current and
Cartan formulas give its action through the original polynomial
truncation. A rank-one descendant excludes its highest label from the
product of the two one-factor highest-label sets. Finally, a
nonnegative period-24 weight on spectral factors shows that $P$ has
no proper polynomial successor. The two assertions of the conjecture
then force contradictory character supports.

\section{Cluster monomials for shifted quantum affine algebras}\label{sh:section}

Throughout this section, $\g$ has finite type $A$, $D$, or $E$, and
$q\in\C^*$ is not a root of unity.  Let $I$ be the set of vertices of its
Dynkin diagram, $C=(c_{ij})$ its Cartan matrix, $P$ its weight lattice,
$\omega_i$ its fundamental weights, and $\alpha_i=\sum_jc_{ji}\omega_j$ its
simple roots.  Write $j\sim i$ when $c_{ij}=-1$, and let $W$ and $w_0$
be its Weyl group and longest element.  Multiplication of shifted
representation classes means fusion multiplication.

\subsection{Highest weights, normalization, and formal series}

For $i\in I$ and $a\in\C^*$, let $\Psi_{i,a}$ be the rational
$\ell$-weight whose $i$th component is $1-au$ and whose other components
are $1$.  A \emph{pure divisor} is a finite Laurent monomial in these
$\Psi_{i,a}$.  For $\lambda\in P$, the symbol $[\lambda]$ denotes the
constant $\ell$-weight with components $q^{\langle\lambda,\alpha_i^\vee\rangle}$,
and also the corresponding invertible one-dimensional class.  Set
$\overline P=\frac12P$ and extend scalars to $\Z[\overline P]$ when
normalizing cluster variables.  This is the coefficient extension in
\cite[\S7.1 and Theorem~9.15]{GHL24}.

Every rational highest $\ell$-weight $h$, regular and nonzero at $u=0$,
defines a simple shifted module $L(h)$.  Its shift is determined by the
degrees of the components of $h$.  The highest $\ell$-weight space has
dimension one, and all its other $\ell$-weights are obtained by
multiplication by inverse root monomials
\begin{equation}\label{sh:root}
 Y_{i,a}=[\omega_i]\frac{\Psi_{i,aq^{-1}}}{\Psi_{i,aq}},\qquad
 A_{i,a}=Y_{i,aq^{-1}}Y_{i,aq}\prod_{j\sim i}Y_{j,a}^{-1}.
\end{equation}
These facts, the fusion multiplication, and the injectivity of the
$q$-character map are established in \cite{H23}; see also
\cite[\S9.1]{GHL24}. For any rational $\ell$-weight $h$, the symbol
$[h]$ denotes its basis monomial in the $\ell$-weight group algebra.
We use
\begin{equation}\label{sh:normalized-character}
 F(h)=\frac{\chq L(h)}{[h]}.
\end{equation}
Constant weight twists leave $F(h)$ unchanged.

Choose a bipartite coloring $\epsilon_i\in\{0,1\}$ and put
\[
 V=\{(i,r)\in I\times\Z:r\equiv\epsilon_i\pmod2\},\qquad
 P_{i,r}=\Psi_{i,q^r}.
\]
Let $\cP_V$ be the free abelian group on the $P_{i,r}$, $(i,r)\in V$.
For $p=\prod_{i,r}P_{i,r}^{e_{i,r}}\in\cP_V$, define
\begin{equation}\label{sh:omega}
 \Omega(p)=\sum_{i,r}\frac r2e_{i,r}\omega_i,
 \qquad \nu(p)=[-\Omega(p)]p,
 \qquad \Supp_\Psi(p)=\{r:e_{i,r}\ne0\text{ for some }i\}.
\end{equation}
We set $\max\Supp_\Psi(1)=-\infty$.
The normalization $\nu$ is multiplicative.  In particular, if
\begin{equation}\label{sh:basic-divisor}
 d_{i,r}=\frac{P_{i,r+2}}{P_{i,r-2}}
               \prod_{j\sim i}\frac{P_{j,r-1}}{P_{j,r+1}},
\end{equation}
then $\Omega(d_{i,r})=\alpha_i$ and
$\nu(d_{i,r})=A_{i,q^r}^{-1}$.

\begin{lemma}\label{sh:independence}
The root monomials $A_{i,a}$ are multiplicatively independent for
finite-support integer exponents.  Consequently their nonnegative
monoid is free and pointed.
\end{lemma}
\begin{proof}
Partition $\C^*$ into its $q^\Z$-orbits.  Each root monomial involves
only one orbit, so it suffices to work on an orbit $a_0q^\Z$.  Encode a
finite exponent sequence by a Laurent polynomial in $z$, with
multiplication by $z$ representing an increase of the spectral
exponent by one.  The map from the exponents of the inverse root
monomials to their pure $\Psi$-divisors is the matrix
\[
 B(z)_{ii}=z^2-z^{-2},\qquad
 B(z)_{ij}=z^{-1}-z\quad(j\sim i),\qquad B(z)_{ij}=0\quad(i\ne j,\ j\not\sim i).
\]
At $z=1$ its expansion is
$B(z)=2(z-1)C+O((z-1)^2)$.  Since $\det C\ne0$,
$\det B(z)$ is a nonzero Laurent polynomial.  The matrix is therefore
injective on $\Z[z,z^{-1}]^I$: multiply a vector in its kernel by its
adjugate and use that $\Z[z,z^{-1}]$ is an integral domain.  A
multiplicative relation between full root monomials would induce a
relation between their pure divisors, and thus has all exponents
zero.  A product of nonnegative powers can equal $1$ only when every
power is zero, which proves pointedness.
\end{proof}

Put $t_{i,a}=A_{i,a}^{-1}$.  Let $\mathscr M$ be the free commutative
monoid of finite-support nonnegative exponent vectors in the variables
$t_{i,a}$, and use the ring
\begin{equation}\label{sh:completion}
 \mathscr R=\prod_{m\in\mathscr M}\Z m,\qquad
 (fg)_m=\sum_{m_1m_2=m}f_{m_1}g_{m_2}.
\end{equation}
Each sum in this definition is finite.  This ring allows infinitely
many different spectral variables in one total degree.  A series with
constant coefficient $1$ is invertible: in
$(1+h)^{-1}=\sum_{k\ge0}(-h)^k$, the coefficient of a monomial of total
degree $d$ receives contributions only from $k\le d$.
For a finite colored spectral set $S\subset I\times\C^*$, let
\[
 \pi_S:\mathscr R\longrightarrow\Z[[t_{i,a}:(i,a)\in S]]
\]
set all variables outside $S$ equal to zero.  This is a ring
homomorphism and commutes with inversion of constant-one series.
The maps $\pi_S$ jointly separate elements of $\mathscr R$, since
every monomial has finite support.  Formula
\eqref{sh:normalized-character} belongs to $\mathscr R$, has constant
coefficient $1$, and has nonnegative integer coefficients.

\subsection{Invariance under local units}

We will use the local description of shifted simple modules in
\cite[Corollary~3.9 and equations~(132)--(136)]{HN26}.  We specify the
coordinate convention.  For an $\ell$-weight $h(u)$, the corresponding
function in the coordinate of that paper is $\psi(z)=h(z^{-1})$.
Thus $1-au$ becomes $1-a/z$, and its zero is the local point $z=a$.
The root parameter $a$ in $A_{i,a}$ is unchanged.

\begin{lemma}[Local units]\label{sh:local-unit}
Let $h$ and $g$ be rational $\ell$-weights.  Suppose that, for every
$(i,a)\in S$, the function $g_i(z^{-1})$ is regular and nonzero at
$z=a$.  Then
\begin{equation}\label{sh:local-unit-equality}
 \pi_S F(hg)=\pi_S F(h).
\end{equation}
In particular, if every $h_i(z^{-1})$ is regular and nonzero at the
points of $S$ of color $i$, then $\pi_SF(h)=1$.
\end{lemma}
\begin{proof}
Fix a colored multiset
$\mathbf x=((i_1,x_1),\ldots,(i_n,x_n))$ supported in $S$, with
$n_i$ entries of color $i$.  Repetitions of a spectral point are
allowed.  Let $\mathcal S_{-\mathbf n}$ denote the corresponding
negative shuffle space.  It is the fixed space, independent of $h$,
in the shuffle realization used in \cite[\S2]{HN26}.  Its elements
are rational functions, symmetric in the variables of each color,
with products of linear differences as denominators.  The local
quotient theorem identifies the multiplicity of
$\prod_{b=1}^nt_{i_b,x_b}$ in $F(h)$ with
\[
 \dim_\C\bigl(\mathcal S_{-\mathbf n}/J(h)_{\mathbf x}\bigr).
\]
Here $J(h)_{\mathbf x}$ consists of the shuffle functions $f$ for which
\begin{equation}\label{sh:local-residue}
 \Res_{z_n=x_n}\cdots\Res_{z_1=x_1}
 \frac{f(z_1,\ldots,z_n)\,p(z_1,\ldots,z_n)
                \prod_{b=1}^n h_{i_b}(z_b^{-1})}
      {\prod_{b<c}\zeta_{i_ci_b}(z_c/z_b)}=0
\end{equation}
for every polynomial $p$ and every ordering compatible with the
colored multiset, where
$\zeta_{ij}(z)=(z-q^{-c_{ij}})/(z-1)$.
Residues are taken in the iterated local expansions of the cited
formula.  Using $dz_b/z_b$ in place of $dz_b$ multiplies the displayed
integrand by regular units and has no effect on this argument.

We first verify the finite-jet assertion needed for
\eqref{sh:local-residue}.  Set $y_b=z_b-x_b$, fix $f$ and an ordering,
and remove the polynomial $p$ from the integrand.  Near
$\mathbf x$, its denominator is a product of powers of linear forms
in the $y_b$, multiplied by an invertible regular function.  Indeed,
the shuffle denominators and the factors of $\zeta^{-1}$ are linear
differences; poles of a component of $h$ give powers of an individual
$y_b$.  A factor which does not vanish at $\mathbf x$ is a unit.
Let $D$ be the total degree of the vanishing denominator factors,
counted with multiplicity.  Expanding reciprocal linear forms in
any of the prescribed orders preserves their homogeneous degree.
The resulting rational germ consequently has no homogeneous term
of total degree less than $-D$.  If a regular multiplier vanishes to
order greater than $D+n$, every term of the product has degree greater
than $-n$.  Its coefficient of $y_1^{-1}\cdots y_n^{-1}$ is therefore
zero.  The iterated residue depends on only a finite Taylor jet of
the multiplier.  This reasoning also applies when several $x_b$
coincide: factors $y_b-y_c$ still have homogeneous degree one.

Now put
$G(z_1,\ldots,z_n)=\prod_b g_{i_b}(z_b^{-1})$.  Both $G$ and $G^{-1}$
are regular at $\mathbf x$.  For fixed $f$ and $p$, replace $Gp$ by
a polynomial having the required finite Taylor jet.  If
$f\in J(h)_{\mathbf x}$, equation \eqref{sh:local-residue} for that
polynomial shows that the residue for $hg$ and $p$ vanishes.
There are finitely many orderings; one can choose a jet order large
enough for all of them.  Thus
$J(h)_{\mathbf x}\subseteq J(hg)_{\mathbf x}$.  Apply the same
argument to $G^{-1}$ and $hg$ to obtain the reverse inclusion.
The annihilator subspaces, and hence their quotient dimensions,
are equal.  Lemma~\ref{sh:independence} identifies these dimensions
with the coefficients of distinct root monomials.  Varying
$\mathbf x$ over all multisets in $S$ proves
\eqref{sh:local-unit-equality} in every degree.  Taking the reference
highest weight to be $1$, whose simple module is one-dimensional,
gives the last assertion.
\end{proof}

If a pure divisor is supported on the $P_{i,r}$ with $r\le b$ and
$b\to-\infty$, it is eventually a unit at every fixed finite set $S$.
This follows from the infinite order of $q$: a fixed nonzero complex
number equals at most one $q^r$.  Lemma~\ref{sh:local-unit} applies to
any finite product of such divisors, with positive or negative powers.
Its conclusion does not depend on the number of factors.

\subsection{The prescribed shifted seeds}

The basic quiver $\Gamma_e$ has vertex set $V$ and arrows
\begin{equation}\label{sh:basic-quiver}
 (i,r)\longrightarrow(i,r+2),\qquad
 (i,r)\longrightarrow(j,r-1)\quad(j\sim i).
\end{equation}
All vertices are mutable.  Its initial variable at $(i,r)$ has
$q$-character $\nu(P_{i,r})$, the normalized one-dimensional positive
prefundamental shifted class.  Denote its cluster algebra by
$\cA_e$.  The input from finite-dimensional representation theory is
\begin{equation}\label{sh:finite-input}
 \text{every cluster monomial of $\cA_e$ is a real simple shifted class.}
\end{equation}
This is \cite[Theorem~8.10(ii)]{H23}; part~(i) identifies the ring and
its finite-dimensional shifted category.  The same starting algebra
is described in \cite[Theorem~9.18]{GHL24}.  Consequently every finite
mutation sequence from \eqref{sh:basic-quiver} consists of actual
simple classes, and every monomial in any resulting cluster is an
actual simple class.

We recall explicitly the inserted seeds of \cite[\S3]{GHL24}.
In a region identified with $\Gamma_e$, an insertion of color $i$
at height $a$ has the following rule.  Insert a vertex $*$ between
$(i,a)$ and $(i,a-2)$; replace
$(i,a-2)\to(i,a)$ by
$(i,a)\to *\leftarrow(i,a-2)$; and replace each
$(i,a)\to(j,a-1)$, $j\sim i$, by $*\to(j,a-1)$.
Give $*$ the label $(i,a-2)$ and decrease by two the second coordinate
of each old vertex of color $i$ below it.  The upper vertex $(i,a)$
is called red and the inserted vertex is called green.
In particular, the vertex set remains $V$.

The pure braid operators are
\begin{equation}\label{sh:braid}
 T'_iP_{j,r}=P_{j,r}\quad(j\ne i),\qquad
 T'_iP_{i,r}=P_{i,r-2}^{-1}\prod_{j\sim i}P_{j,r-1}.
\end{equation}
They act multiplicatively and satisfy the braid relations.  For a
reduced expression of $w$, let $T'_w$ be the resulting product.  The
chamber label $T'_wP_{i,r}$ depends only on $w\omega_i$; these are the
highest monomials in \cite[\S7.1]{GHL24} and
\cite[\S\S7--9]{GHL26}.

Fix a reduced word
$\mathbf i=(i_1,\ldots,i_\ell)$ and its prefixes
$w^{(m)}=s_{i_1}\cdots s_{i_m}$, with $w^{(0)}=e$.
Put
\[
 n_j^{(m)}=\#\{b\le m:i_b=j\}.
\]
Choose integers $r_1,\ldots,r_\ell$ with
$r_m\equiv\epsilon_{i_m}\pmod2$ and large decreasing gaps.
After the first $m-1$ insertions, use the tail coordinates
\begin{equation}\label{sh:tail-height}
 h(j,r)=r+2n_j^{(m-1)}.
\end{equation}
Perform the next insertion at tail height $r_m$, that is, at physical
vertex $(i_m,r_m-2n_{i_m}^{(m-1)})$.  Choose the gaps so that its entire
local pattern is below the preceding patterns.  These are the
separated adapted insertion seeds used below.  Their pure labels
are fixed by the following rule.  Above a new insertion retain the
old labels.  In the old tail the labels are $T'_{w^{(m-1)}}P_{j,h}$;
after the insertion, the new tail labels are $T'_{w^{(m)}}P_{j,h'}$,
where $h'=r+2n_j^{(m)}$ is the new tail coordinate.  In particular,
the red and green labels are
\begin{equation}\label{sh:red-green-labels}
 T'_{w^{(m-1)}}P_{i_m,r_m},\qquad
 T'_{w^{(m)}}P_{i_m,r_m},
\end{equation}
respectively.  Formula \eqref{sh:braid} shows that labels in the
other columns are unchanged in the common tail.

For the original embedding, let $\mathcal Q_{w,i,r}\in\mathscr R$
be the constant-one inverse-root series of the GHL $Q$-variable with
highest monomial $T'_wP_{i,r}$, and write
\begin{equation}\label{sh:prescribed-Q}
 \mathbf Q_{w,i,r}=\nu(T'_wP_{i,r})\mathcal Q_{w,i,r}.
\end{equation}
These are the identity-chamber components of the formal $Q$-variables
constructed in \cite[Definitions~6.1 and~6.3, \S7.1]{GHL24}, with
the weight normalization of its \S7.2.  In particular,
$\mathcal Q_{e,i,r}=1$, and the pair consisting of its highest
monomial and its series depends only on the chamber $w\omega_i$.
The family can equivalently be specified by these properties and
the following $QQ$ relations; their constant-one solution is unique
by the coefficient argument in Proposition~\ref{sh:Q-simple}.
The renormalized $QQ$ relation is
\begin{equation}\label{sh:QQ}
 \mathbf Q_{ws_i,i,r}\mathbf Q_{w,i,r-2}
 =\prod_{j\sim i}\mathbf Q_{w,j,r-1}
       +\mathbf Q_{w,i,r}\mathbf Q_{ws_i,i,r-2},
 \qquad \ell(ws_i)=\ell(w)+1.
\end{equation}
It is \cite[Proposition~7.2]{GHL24}, also
\cite[Proposition~9.3]{GHL26}.  At each vertex of an inserted seed,
assign the $\mathbf Q$ with the chamber and spectral label just
defined.  For $w=w_0$, these are the initial $q$-character values of the
prescribed embedding
\begin{equation}\label{sh:prescribed-embedding}
 \mathcal I:\cA_{w_0}\hookrightarrow
 \Z[\overline P]\otimes_{\Z[P]}K_0(\cO_{\Z})
\end{equation}
of \cite[Theorems~7.4 and~9.15]{GHL24}.
The category $\cO_{\Z}$ consists of shifted category-$\cO$ modules
whose simple highest weights use the spectral factors $P_{i,r}$
with $(i,r)\in V$ and integral constant weights.

Mutating a red vertex at height $a$ moves the insertion to $a+2$;
mutating the green vertex moves it to $a-2$
\cite[Lemma~3.2]{GHL24}.  Relation \eqref{sh:QQ} gives these moves
with exactly the normalized labels \eqref{sh:prescribed-Q}.
Thus a finite change of insertion parameters preserves the embedded
cluster algebra, as well as its quiver mutation class.  Any fixed
admissible parameters can be moved to separated parameters in
finitely many such moves, keeping the insertions in their order
\cite[Proposition~3.4]{GHL24}; see also
\cite[Theorem~5.1 and Remark~9.5(ii)]{GHL26}.
It is therefore enough to work with one separated seed for a fixed
reduced expression of $w_0$.

\subsection{Exchange divisors and dominant highest monomials}

For a locally finite quiver with pure labels $p_v$, use signed arrows
\[
 a_{uv}=\#(u\longrightarrow v)-\#(v\longrightarrow u)
\]
and define its \emph{full exchange divisor} at $k$ by
\begin{equation}\label{sh:full-D}
 D_k=\prod_vp_v^{a_{kv}}.
\end{equation}
The product includes every neighbor of $k$.  Put $[b]_+=\max(b,0)$.
The two numerator highest monomials in an exchange are
\[
 H_k^{\rm out}=\prod_v\nu(p_v)^{[a_{kv}]_+},\qquad
 H_k^{\rm in}=\prod_v\nu(p_v)^{[-a_{kv}]_+}.
\]
Their quotient is $\nu(D_k)$.

\begin{lemma}\label{sh:dominance}
In an actual seed obtained by finitely many mutations from
$\Gamma_e$, exactly one of $H_k^{\rm in}$ and $H_k^{\rm out}$ is
the highest monomial of the left side of the exchange.  The ratio
of the other numerator highest monomial to it is a nontrivial
monomial in the $t_{i,a}$.
\end{lemma}
\begin{proof}
Write the exchange as $X_kX'_k=X^{\rm in}+X^{\rm out}$ and apply
$\chq$.  The two factors on the left and the two cluster monomials
on the right are actual simple classes by \eqref{sh:finite-input}.
The product on the left has highest monomial
$H=\nu(p_k)\nu(p'_k)$ with coefficient one.  Every term on either
side is its highest monomial times an inverse-root monomial, and
all coefficients are nonnegative.  Hence each right-hand highest
monomial equals $H$ times an inverse-root monomial.  Conversely,
the occurrence of $H$ on the right forces one of those highest
monomials to equal $H$: otherwise two nonnegative root exponent
vectors would add to zero.  This uses
Lemma~\ref{sh:independence}.  Both right-hand highest monomials
cannot equal $H$, since its coefficient on the left is one.
The remaining ratio is therefore a nontrivial inverse-root monomial.
\end{proof}

If the incoming term is dominant, the highest-label update is
\begin{equation}\label{sh:incoming-update}
 p'_k=p_k^{-1}\prod_vp_v^{[-a_{kv}]_+}.
\end{equation}
For outgoing dominance replace $[-a_{kv}]_+$ by $[a_{kv}]_+$.
In particular all actual normalized highest monomials remain of
the form $\nu(p_v)$.

\begin{lemma}\label{sh:D-mutation}
For the incoming update \eqref{sh:incoming-update}, matrix mutation
and highest-label mutation give
\begin{equation}\label{sh:D-incoming}
 D'_k=D_k^{-1},\qquad
 D'_j=D_jD_k^{[-a_{kj}]_+}\quad(j\ne k).
\end{equation}
For the outgoing update they give
\begin{equation}\label{sh:D-outgoing}
 D'_k=D_k^{-1},\qquad
 D'_j=D_jD_k^{[a_{kj}]_+}\quad(j\ne k).
\end{equation}
These are identities for the full quiver.
\end{lemma}
\begin{proof}
Use additive notation $x_v$ for the exponent vector of $p_v$ and
$d_j=\sum_va_{jv}x_v$ for that of $D_j$.  For $j,v\ne k$, matrix
mutation is
\[
 a'_{jv}=a_{jv}+[a_{jk}]_+[a_{kv}]_+
                       -[-a_{jk}]_+[-a_{kv}]_+,
 \qquad a'_{jk}=-a_{jk}.
\]
The incoming update is
$x'_k=-x_k+\sum_v[-a_{kv}]_+x_v$.  Substitution yields
\begin{align*}
 d'_j-d_j
 &=\sum_{v\ne k}
 \bigl([a_{jk}]_+[a_{kv}]_+
       -[-a_{jk}]_+[-a_{kv}]_+-a_{jk}[-a_{kv}]_+\bigr)x_v\\
 &=[a_{jk}]_+\sum_va_{kv}x_v
   =[-a_{kj}]_+d_k.
\end{align*}
In the second line we used $[-b]_++b=[b]_+$.
For the outgoing update the corresponding coefficient is
\[
 [a_{jk}]_+[a_{kv}]_+-[-a_{jk}]_+[-a_{kv}]_+
                    -a_{jk}[a_{kv}]_+
   =[-a_{jk}]_+a_{kv},
\]
which gives $d'_j-d_j=[a_{kj}]_+d_k$.
Finally, every arrow incident with $k$ reverses, and $a_{kk}=0$,
so $d'_k=-d_k$.  Local finiteness makes all sums finite.
\end{proof}

Consider a separated prefix seed, a tail chamber $w$, and a proposed
next color $i$ with $\ell(ws_i)=\ell(w)+1$.  At a red front of tail
height $a$, its outgoing labels are
$T'_wP_{i,a+2}$ and $T'_wT'_iP_{i,a}$, and its incoming labels are
$T'_wP_{j,a+1}$, $j\sim i$.  Therefore
\begin{align}
 D_{i,a}^{\rm red}
 &=T'_w\left(
   \frac{P_{i,a+2}T'_iP_{i,a}}{\prod_{j\sim i}P_{j,a+1}}
          \right)=T'_wd_{i,a},\label{sh:red-D}\\
 \frac{\prod_{j\sim i}T'_wP_{j,a+1}}{T'_wP_{i,a}}
 &=T'_wT'_iP_{i,a+2}.\label{sh:red-update}
\end{align}
The basic tail at the same vertex has the same full divisor:
its additional incoming vertical label $T'_wP_{i,a-2}$ replaces
the green label in \eqref{sh:red-D} by the identity
\eqref{sh:braid}.

Extend $T'_i$ to constant weights by $T'_i[\lambda]=[s_i\lambda]$.
On a pure divisor having total exponent zero in each color,
\begin{equation}\label{sh:omega-braid}
 \Omega(T'_ip)=s_i\Omega(p).
\end{equation}
Indeed, on a generator the difference is
$\Omega(T'_iP_{j,r})-s_i\Omega(P_{j,r})=
\delta_{ij}\alpha_i/2$; summing with the exponents of $p$ gives zero.
The zero-total-exponent property is preserved by every $T'_i$.
Applying \eqref{sh:omega-braid} successively to $d_{i,a}$ gives
\begin{equation}\label{sh:front-root}
 \nu(T'_wd_{i,a})=T'_w(A_{i,q^a}^{-1}),\qquad
 \operatorname{wt}\bigl(\nu(T'_wd_{i,a})\bigr)=-w\alpha_i.
\end{equation}
Here $\operatorname{wt}$ takes a constant $[\lambda]$ to $\lambda$
and each pure $\Psi$-divisor to zero.  Since $w\alpha_i$ is a positive
root, its negative belongs to $-Q_+\setminus\{0\}$, where
$Q_+=\sum_i\N\alpha_i$.
Whenever an actual front has divisor \eqref{sh:red-D},
Lemma~\ref{sh:dominance} first shows that one of
$\nu(D)$ and $\nu(D)^{-1}$ is a positive inverse-root monomial.
Its ordinary weight then forces the incoming branch, and
$\nu(D)$ has total inverse-root degree
$\operatorname{ht}(w\alpha_i)>0$.

\subsection{Finite sweeps and the entire upper region}

We prove a uniform comparison with an actual finite mutation seed.
All vertices in the following statement retain their physical
labels in $V$.  An ideal inserted seed is the seed defined above;
an actual seed is obtained from $\Gamma_e$ by finitely many ordinary
cluster mutations.  Only the latter uses
\eqref{sh:finite-input}.

\begin{proposition}[Finite patch]\label{sh:patch}
Fix a reduced word $\mathbf i=(i_1,\ldots,i_\ell)$ and separated
insertion heights $r_1,\ldots,r_\ell$.  Let
$(a^{(m)},p^{(m)})$ be the ideal seed after its first $m$ insertions.
There are constants $B_m,C_m$, independent of the cutoffs below,
with the following property.
Choose
\[
 R_m\equiv r_m\pmod2,\qquad
 R_1\ll R_2\ll\cdots\ll R_\ell,
\]
all sufficiently negative.  At stage $m$, set $i=i_m$ and
$n=n_i^{(m-1)}$, and, in the actual seed from the preceding stage,
mutate successively at
\begin{equation}\label{sh:sweep}
 (i,R_m-2n),\ (i,R_m-2n+2),\ \ldots,\ (i,r_m-2n-2).
\end{equation}
This is a finite sequence of $(r_m-R_m)/2$ mutations.
The resulting actual seed $(a^{\rm act},p^{\rm act})$ satisfies,
with $U_m=\{(j,r)\in V:r\ge R_m+C_m\}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.7em]
\item\label{sh:patch-I}
$a^{\rm act}_{uv}=a^{(m)}_{uv}$ for every pair $u,v\in U_m$;
\item\label{sh:patch-II}
$\prod_up_u^{{\rm act}\,a^{\rm act}_{vu}}
 =\prod_u(p_u^{(m)})^{a^{(m)}_{vu}}$ for every $v\in U_m$;
\item\label{sh:patch-III}
$\Supp_\Psi(p_v^{\rm act}/p_v^{(m)})\subseteq(-\infty,R_m+C_m]$
for every $v\in U_m$;
\item\label{sh:patch-IV}
for every $(j,r)\in V$,
\begin{equation}\label{sh:global-support}
 \max\Supp_\Psi(p_{j,r}^{\rm act})
        \le\max\{r,R_m\}+B_m.
\end{equation}
\end{enumerate}
The products in \textup{(ii)} include all neighbors, including those
outside $U_m$.
\end{proposition}
\begin{proof}
We first establish bounds for the ideal seeds, including the
intermediate seeds in which the newest insertion moves upward.
At most $\ell$ insertions occur.  Each insertion changes a physical
coordinate by either zero or two and introduces only the pattern
in the insertion rule.  Hence there is a constant $L_q$ such that
\begin{equation}\label{sh:ideal-geometry}
 a^{\rm ideal}_{(j,r),(k,s)}\ne0\quad\Longrightarrow\quad
 |r-s|\le L_q
\end{equation}
for every intermediate ideal seed.  For example, increasing a
bound by four at each insertion bounds the change of every old
arrow length and the lengths of the newly introduced arrows.
The bound does not depend on the location of the insertion.
A label is obtained from a $P_{j,s}$ by at most $\ell$ operators
\eqref{sh:braid}, each of which changes a spectral index by at most
two, and by at most $\ell$ coordinate changes of size two.
Consequently there is a constant $L_p$ such that
\begin{equation}\label{sh:ideal-support}
 \max\Supp_\Psi(p_{j,r}^{\rm ideal})\le r+L_p
\end{equation}
for all these seeds.  Choose the fixed gaps between the $r_m$ large
enough that the local pattern of each moving insertion, throughout
its upward motion to $r_m$, stays below all preceding insertion
patterns.  The bounds just obtained allow one choice of gaps for
the entire word.

Set $B_0=C_0=0$.  For $m=0$, actual and ideal seeds are both $\Gamma_e$, with
$p_{j,r}=P_{j,r}$.  They have identical adjacency and full divisors,
all label ratios are $1$, and the global support bound is exactly
$r$.  Thus all four assertions begin with exact equalities.
Suppose that they have been proved after stage $m-1$, and put
$R=R_m$, $i=i_m$, and $w=w^{(m-1)}$.
Choose $R$ above the preceding boundary by a fixed amount so that
\begin{equation}\label{sh:cutoff-gap}
 R-2\ell\ge R_{m-1}+C_{m-1}.
\end{equation}
For $m=1$ this requirement is empty.
Use the prefix heights $h(j,r)=r+2n_j^{(m-1)}$.
Let $c_0$ exceed the finitely many offsets in the insertion pattern
and the bounds needed to exclude its other-color endpoints, and set
\begin{equation}\label{sh:sector}
 S_R=\{(i,r):h(i,r)\ge R\}
       \ \cup\!\!\bigcup_{j\ne i}\{(j,r):h(j,r)\ge R+c_0\}.
\end{equation}
Every vertex mutated in \eqref{sh:sweep} belongs to $S_R$.
The prefix ideal seed and the ideal seed with a new insertion
initially at height $R$ have identical labels and principal matrices
on $S_R$.  The new green vertex and the shifted lower vertices are
outside $S_R$, as are the changed other-color endpoints.  By
\eqref{sh:cutoff-gap}, the entire set $S_R$ belongs to the preceding
upper region.  Actual and moving ideal principal matrices therefore
agree on $S_R$ before the sweep.

\emph{Principal matrices.}
For $u,v,k\in S_R$, the mutated entry $a'_{uv}$ depends only on
$a_{uv},a_{uk},a_{kv}$.  Restricting to $S_R$ consequently commutes
with mutation at $k\in S_R$.  Induction over the finite sequence
\eqref{sh:sweep} proves equality of the two principal matrices on
\emph{all} of $S_R$ at every step.  The moving ideal seed ends at the
ideal insertion of height $r_m$, by the red-vertex mutation rule.
This proves assertion~(i) on any upper region contained in $S_R$.

\emph{Full front divisors and dominant branches.}
The current-color vertices at heights $R,R+2,\ldots,r_m$ form an
upward path in the principal quiver on $S_R$.  Only this color is
mutated in the stage.  At its first vertex all remaining path arrows
point toward higher vertices.  Upon mutating that vertex the one
edge to the next vertex reverses; there is no directed two-path
through it between two unmutated path vertices.  Inductively, just
before mutating the next vertex, its edges to the already mutated
part point backward and its edge to the remaining part points
forward.  No arrow from a future front enters the current front.
Equivalently, if $k$ is the current front and $j$ a future front,
$a_{kj}\ge0$.  This path calculation remains valid in the full
quiver, because principal restriction to the current-color set
commutes with its mutations.

Initially, all actual front divisors equal the corresponding prefix
ideal divisors by assertion~(ii) of stage $m-1$ and
\eqref{sh:cutoff-gap}.  Each is $T'_wd_{i,a}$ at its height $a$.
At the first ideal red front the same equality follows from
\eqref{sh:red-D}.  Apply Lemma~\ref{sh:dominance} to the first actual
exchange.  Formula \eqref{sh:front-root} selects the incoming
branch.  Formula \eqref{sh:D-incoming}, together with $a_{kj}\ge0$,
then leaves every future-front divisor unchanged.  Thus at the next
front the actual full divisor is still its original prefix divisor,
and the same argument again selects the incoming branch.
Induction gives, at every front of height $a$,
\begin{equation}\label{sh:all-fronts}
 D_k^{\rm act}=D_k^{\rm ideal}=T'_wd_{i,a},
 \qquad
 \nu(D_k^{\rm act})\in\mathscr M\setminus\{1\}.
\end{equation}
The ideal label update is \eqref{sh:red-update}, so its incoming
updates are exactly the specified chamber labels.  This proves
\eqref{sh:all-fronts} using the full divisors, including any actual
neighbors below $S_R$.

\emph{Full divisors above a fixed strip.}
Before the sweep, actual and prefix ideal divisors agree throughout
$S_R$.  Comparing the prefix ideal seed with the newly inserted
ideal seed changes full divisors only within a bounded strip of
height $R$.  To see this, above the strip the labels agree, and
\eqref{sh:ideal-geometry} places every ideal neighbor above the
portion whose labels or arrows changed.  Therefore
$D_j^{\rm act}/D_j^{\rm ideal}=1$ for every $j\in S_R$ above that
strip.  At a front the ratio is also one by
\eqref{sh:all-fronts}.  When a front $k$ is mutated, the ratio at
any other $j\in S_R$ is unchanged: the exponents in
\eqref{sh:D-incoming} agree by principal-matrix equality, and the
multiplier $D_k$ agrees by \eqref{sh:all-fronts}.  At $k$ both
divisors invert.  Thus all full divisors initially equal above the
strip remain equal there throughout the sweep.  One fixed upper
threshold proves assertion~(ii), uniformly over all vertices above
it.

\emph{Global support.}
We next prove a bound independent of the number of fronts.  For a
current front $k=(i,r)$, every neighbor outside $S_R$ has physical
coordinate at most $R+c$ for a fixed constant $c$ depending only on
$c_0$ and $\ell$.  Such a neighbor is never mutated during this
stage.  By the preceding global bound, its entire label is supported
below $R+c+B_{m-1}$; the inequality $R>R_{m-1}$ is used here.
An incoming neighbor of another color inside $S_R$ is also unchanged.
Principal-matrix equality and \eqref{sh:ideal-geometry} put its
coordinate at most $r+L_q$, so its support is at most
$\max\{r,R\}+L_q+B_{m-1}$.  An already mutated same-color incoming
neighbor, if present, has smaller physical coordinate than $r$.
Its inductive bound is therefore at most
$\max\{r,R\}+B_m$.  The path argument excludes incoming
same-color neighbors still to be mutated.  Finally, the old
denominator label $p_k$ is unmutated and satisfies the previous
bound.

Choose $B_m\ge B_{m-1}+\max\{c,L_q,0\}$, increasing it by the fixed
coordinate offsets if necessary.  The incoming update
\eqref{sh:incoming-update} multiplies and divides Laurent monomials.
The support of such a product is contained in the union of the
supports of its factors; no new spectral position is introduced.
The bound $\max\{r,R\}+B_m$ consequently holds at this front.
Induction over the fronts uses the same $B_m$ at each step.
Unmutated vertices retain the previous bound, which is at most
\eqref{sh:global-support} because $R_m>R_{m-1}$ and
$B_m\ge B_{m-1}$.  This proves assertion~(iv) on the whole quiver.

\emph{Ratios of labels.}
Initially, all actual-to-ideal ratios on $S_R$ are supported below
$R_{m-1}+C_{m-1}\le R$.  At a front the two incoming updates have
identical exponents for neighbors in $S_R$.  Their quotient is a
product of previously existing internal ratios, divided by the old
front ratio, and of factors from neighbors outside $S_R$.
The latter actual factors are supported below $R+c+B_{m-1}$,
and the ideal factors are supported below $R+c+L_p$, by
\eqref{sh:ideal-support}.  There is consequently a constant $E_m$,
independent of the front and the sweep length, such that every one
of these external factors is supported below $R+E_m$.
Induction over the incoming updates preserves the same bound on
all internal ratios, because multiplication and division only take
unions of supports.  Unmutated internal ratios already satisfy it.
This proves assertion~(iii) on $S_R$ with threshold $R+E_m$.

Choose $C_m$ large enough that $U_m\subseteq S_R$, that $R+C_m$
lies above the full-divisor exceptional strip, and that $C_m\ge E_m$.
Assertions~(i)--(iv) now hold together after stage $m$.  Their
constants depend on the fixed word and ideal patterns and not on
any cutoff or sweep length.  This completes the induction.
\end{proof}

\begin{corollary}\label{sh:remote-boundary}
In Proposition~\ref{sh:patch}, take even integers $N\to\infty$ and
\begin{equation}\label{sh:cutoff-family}
 R_m(N)=-(\ell-m+1)N+\delta_m,
\end{equation}
where the bounded integers $\delta_m$ impose the required parities.
Every fixed finite set of vertices is eventually contained in
$U_\ell$.  Any additional actual neighbor of such a set, absent
from the ideal quiver, has its entire pure label supported below
a bound tending to $-\infty$.
\end{corollary}
\begin{proof}
All fixed gap inequalities in the proposition hold for sufficiently
large $N$, and $R_\ell(N)+C_\ell\to-\infty$.
If both endpoints of an arrow lie in $U_\ell$, its signed
multiplicity agrees with the ideal one by assertion~(i).
Thus an additional neighbor has physical coordinate
$r<R_\ell+C_\ell$.  Assertion~(iv) bounds its support by
$R_\ell+\max\{C_\ell,0\}+B_\ell$, which tends to $-\infty$.
\end{proof}

\subsection{Identification of the initial \texorpdfstring{$Q$}{Q}-variables}

\begin{proposition}\label{sh:Q-simple}
For every chamber label and admissible spectral exponent,
\begin{equation}\label{sh:Q-simple-equality}
 \mathcal Q_{w,i,r}=F(T'_wP_{i,r}),\qquad
 \mathbf Q_{w,i,r}=[-\Omega(T'_wP_{i,r})]
                         \chq L(T'_wP_{i,r}).
\end{equation}
\end{proposition}
\begin{proof}
First derive the $QQ$ identity for the simple characters themselves.
Fix an ascent $ws_i>w$ and an exponent $r$.
Choose a reduced word for $w$ and separated insertions whose lower
tail contains the local pattern of an additional color-$i$ insertion
with red height $r-2$.  The preceding insertion heights can be chosen sufficiently large
for every specified $r$.  Apply Proposition~\ref{sh:patch} to
this seed and retain the one red exchange at that vertex.
Fix a finite colored spectral set $S$ containing the root support
of $T'_w(A_{i,q^{r-2}}^{-1})$.
For sufficiently large $N$, the central labels have ratios to the
ideal labels which are units at $S$, by assertion~(iii).
Every additional actual neighbor has a whole label which is a unit
at $S$, by Corollary~\ref{sh:remote-boundary}.
After dividing the actual exchange by its dominant highest
monomial, Lemma~\ref{sh:local-unit} identifies the normalized
characters of the central factors with those of their ideal pure
labels, and sends the normalized characters of additional factors
to $1$.  Assertion~(ii) supplies the exact coefficient
\[
 D_r=T'_w(A_{i,q^{r-2}}^{-1}).
\]
The highest-label update at the red vertex is
\eqref{sh:red-update}.  Thus, writing
$F_{w,i,r}=F(T'_wP_{i,r})$, the resulting equality is the restriction
under $\pi_S$ of
\begin{equation}\label{sh:simple-QQ}
 F_{ws_i,i,r}
 =\frac{\prod_{j\sim i}F_{w,j,r-1}}{F_{w,i,r-2}}
    +D_r\frac{F_{w,i,r}}{F_{w,i,r-2}}F_{ws_i,i,r-2}.
\end{equation}
To justify the newly mutated label in this passage, its quotient
with $T'_wT'_iP_{i,r}$ is the quotient of the two incoming highest
updates.  Its internal factors are the central label ratios, and
its external factors are the additional neighbor labels.  All are
units at $S$.  This proves the stated application of
Lemma~\ref{sh:local-unit} to that label as well.
Enlarging $S$ by any finite set and using separation of coefficients
proves \eqref{sh:simple-QQ} in $\mathscr R$.

The same normalized recurrence follows from
\eqref{sh:QQ} for $\mathcal Q_{w,i,r}$: the two dominant pure
highest products agree by \eqref{sh:red-update}, and the ratio of
the other product is $D_r$ by \eqref{sh:red-D}.
The actual front argument in the proof of
Proposition~\ref{sh:patch} shows that $D_r$ is a nontrivial
inverse-root monomial of total degree
$d=\operatorname{ht}(w\alpha_i)>0$.
We now prove uniqueness, which will also identify the prescribed
series with the simple characters.

Proceed by reduced length.  For $w=e$, both families are $1$,
since $L(P_{i,r})$ is one-dimensional.
Suppose that all chamber series of length at most $\ell(w)$ have
been identified.  Appending $s_i$ changes only the chamber
$w\omega_i$, since $s_i\omega_j=\omega_j$ for $j\ne i$.
Subtract the two instances of \eqref{sh:simple-QQ} and set
\[
 \Delta_r=F_{ws_i,i,r}-\mathcal Q_{ws_i,i,r},\qquad
 V_r=F_{w,i,r}/F_{w,i,r-2}.
\]
The already identified terms cancel, leaving
$\Delta_r=D_rV_r\Delta_{r-2}$.  For every $K\ge1$,
\begin{equation}\label{sh:QQ-uniqueness}
 \Delta_r=
  \left(\prod_{b=0}^{K-1}D_{r-2b}V_{r-2b}\right)\Delta_{r-2K}.
\end{equation}
Each $V_{r-2b}$ belongs to $\mathscr R$ and has constant term one.
Every monomial on the right has total degree at least $Kd$.
Given a fixed monomial of degree $d_0$, choose $K>d_0/d$;
its coefficient in $\Delta_r$ is then zero.
All coefficients vanish, proving \eqref{sh:Q-simple-equality}.
\end{proof}

The ADE simplicity of these $Q$-variables is also a consequence of
\cite{KLLLPW26}; see \cite[Remark~11.15(iii)]{GHL26}.  The preceding argument
provides the initial-character identification needed for the
finite-mutation proof below.

\subsection{Finite mutation words and full cluster monomials}

\begin{proposition}\label{sh:finite-word}
Let $\Sigma$ be a separated inserted seed of $\cA_{w_0}$ and let
$\boldsymbol\mu=(k_1,\ldots,k_t)$ be any finite mutation sequence.
Every variable $X$ of $\boldsymbol\mu(\Sigma)$ satisfies
$\chq\mathcal I(X)=\nu(p)F(p)$ for a pure divisor $p$.  Moreover, every cluster
monomial $M$ in that seed satisfies
\begin{equation}\label{sh:monomial-character}
 \chq\mathcal I(M)=\nu(p_M)F(p_M),
 \qquad p_M=\prod_vp_v^{e_v}
 \quad\text{if }M=\prod_vX_v^{e_v}.
\end{equation}
\end{proposition}
\begin{proof}
Choose a finite set $U$ containing all mutated vertices, all of their
ideal neighbors at each step of $\boldsymbol\mu$, and all vertices
occurring in $M$.  Such a set is finite: the quiver is locally
finite, each mutation changes finitely many entries, and $M$ has
finite support.  Use the actual finite seeds of
Proposition~\ref{sh:patch} with cutoffs \eqref{sh:cutoff-family},
and then apply the same word $\boldsymbol\mu$ to them.
For sufficiently large $N$, all vertices of $U$ and their specified
ideal neighbors lie in the entire upper region $U_\ell$.

We give the simultaneous induction over this fixed word.
Initially, the ideal variables have the stated simple-character
values by Proposition~\ref{sh:Q-simple}.  On the whole upper region
the actual and ideal principal matrices agree, their full exchange
divisors agree, and their pure highest-label ratios are supported
below a bound tending to $-\infty$.
No vertex outside $U_\ell$ is mutated.  Its actual label is
therefore unchanged during the word and is supported below the
bound in Corollary~\ref{sh:remote-boundary}.
Principal restriction commutes with all mutations in the word,
so the actual and ideal matrices continue to agree on the whole
upper region.  In particular, every additional actual neighbor of
a vertex of $U$ remains outside this region, even if that neighbor
first becomes adjacent during the word.

Suppose the assertions have been proved before the next mutation
at $k$.  Let $D_k$ be the common full pure exchange divisor.
The actual positive exchange and Lemma~\ref{sh:dominance} imply
that exactly one of $\nu(D_k)$ and $\nu(D_k)^{-1}$ is a nontrivial
inverse-root monomial.  Since $D_k$ is the fixed ideal divisor,
this choice is independent of $N$.
Use the corresponding incoming or outgoing update to define the
new ideal pure label $p'_k$.  The quotient of the actual and ideal
updated labels is a product of old internal label ratios and
unchanged external actual labels, divided by the old label ratio
at $k$.  All have support below one bound tending to $-\infty$.
Only finitely many such updates are made, so this assertion persists
throughout the word.
Formulas \eqref{sh:D-incoming} and \eqref{sh:D-outgoing} propagate
full-divisor equality at every vertex of $U$: their exponents agree
by principal equality and their multiplier $D_k$ agrees by the
induction hypothesis.  The divisor at $k$ inverts on both sides.

It remains to identify the character of the new ideal label with
the prescribed mutated variable.  For incoming dominance the
normalized actual exchange is
\begin{equation}\label{sh:normalized-exchange}
 F(p_k^{\rm act})F((p'_k)^{\rm act})
 =\prod_v F(p_v^{\rm act})^{[-a^{\rm act}_{kv}]_+}
      +\nu(D_k)\prod_v F(p_v^{\rm act})^{[a^{\rm act}_{kv}]_+}.
\end{equation}
For outgoing dominance interchange the two products and replace
$\nu(D_k)$ by $\nu(D_k)^{-1}$.
Fix a finite colored spectral set $S$, enlarged to contain the
support of this root coefficient.
All central actual-to-ideal ratios and all external highest labels
are units at $S$ for sufficiently large $N$.
Lemma~\ref{sh:local-unit} turns
\eqref{sh:normalized-exchange} into the same formula for the
simple normalized characters $F(p_v)$ and $F(p'_k)$, with external
factors equal to $1$.  By the induction hypothesis, the old ideal
variables have their prescribed $q$-character values.  Cluster mutation gives
exactly this normalized formula for the new prescribed image.
Division by $F(p_k)$ is legitimate in \eqref{sh:completion}, and
commutes with $\pi_S$.  Thus the new prescribed $q$-character is
$\nu(p'_k)F(p'_k)$ after restriction to every $S$, and hence without
restriction.  This closes the induction for all variables and all
full divisors required by the word.

For the monomial assertion, retain the actual monomial with the
same exponents in the final actual cluster.  Put
\[
 p_{M,N}=\prod_v(p_{v,N}^{\rm act})^{e_v},\qquad
 p_M=\prod_vp_v^{e_v}.
\]
By \eqref{sh:finite-input}, the actual monomial is a simple class.
Its highest monomial is $\nu(p_{M,N})$, so multiplicativity of
$q$-characters gives the equality of normalized series
\begin{equation}\label{sh:whole-actual-product}
 F(p_{M,N})=\prod_vF(p_{v,N}^{\rm act})^{e_v}.
\end{equation}
The whole ratio $p_{M,N}/p_M$ is a finite product of the remote
ratios from the induction, and is therefore a unit at each fixed
$S$ for sufficiently large $N$.
Apply Lemma~\ref{sh:local-unit} to this whole ratio on the left of
\eqref{sh:whole-actual-product}, and to each factor ratio on the
right.  It gives
\[
 \pi_SF(p_M)=\pi_S\prod_vF(p_v)^{e_v}.
\]
Every root monomial is detected by some finite $S$, so
$F(p_M)=\prod_vF(p_v)^{e_v}$ in $\mathscr R$.
Multiplying by $\nu(p_M)=\prod_v\nu(p_v)^{e_v}$ proves
\eqref{sh:monomial-character}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shifted-main}]
Choose the reduced expression used by the original GHL initial
seed, and change its insertion parameters to obtain a separated seed.  Every cluster monomial of
$\cA_{w_0}$ is reached from this seed by a finite mutation sequence:
changing the insertion parameters uses finitely many of the
normalized $QQ$ exchanges, and cluster mutation itself uses finite
words.  Proposition~\ref{sh:finite-word} and injectivity of the
$q$-character map therefore give, for every cluster monomial $M$,
\[
 \mathcal I(M)=[-\Omega(p_M)]\,[L(p_M)].
\]
Apply the same proposition to $M^2$, which is a monomial in the
same cluster.  Its pure highest weight is $p_M^2$, and hence
\[
 [L(p_M)]^2=[L(p_M^2)].
\]
The fusion square has finite length by \cite{HZ25}. Its class is the
class of a single simple module, so its length is one and $L(p_M)$ is real.
The quiver and embedding in \cite[Conjecture~9.10]{HICM26} are the
primed quiver $\Gamma'_\infty$ and the original embedding
\eqref{sh:prescribed-embedding} for $\cA_{w_0}$.
\end{proof}

\section{Real modules and rigid objects in a finite window}\label{ds:section}

\subsection{The finite quiver and its two degree vectors}

Let \(I\) be the vertex set of a simply laced finite Dynkin diagram, and
write \(i\sim j\) for adjacency. Fix a height function
\(\xi:I\longrightarrow\Z\), so that \(|\xi_i-\xi_j|=1\) whenever
\(i\sim j\), and an integer \(\ell\geq1\). Put
\begin{align}
 \widehat I_\xi&=\{(i,r):r-\xi_i\in2\Z\},\notag\\
 \widetilde W&=\{(i,r)\in\widehat I_\xi:
                 \xi_i-2\ell\leq r\leq\xi_i\},\notag\\
 W&=\{(i,r)\in\widehat I_\xi:
                 \xi_i-2\ell+2\leq r\leq\xi_i\},\qquad
 W_{\mathrm{fr}}=\widetilde W\setminus W.                 \label{ds:window}
\end{align}
The vertices in \(W_{\mathrm{fr}}\) are frozen. The ice quiver on
\(\widetilde W\) has the arrows whose endpoints lie in this set:
\[
 \epsilon_{i,r}:(i,r-2)\longrightarrow(i,r),\qquad
 a_{ij,r}:(i,r)\longrightarrow(j,r-1)\quad(i\sim j).
\]
Let \(Q\) be its full subquiver on \(W\). Its potential is
\begin{equation}
 \mathcal W=\sum_{i,r}\ \sum_{j\sim i}
 \bigl((i,r)\longrightarrow(j,r-1)
       \longrightarrow(i,r-2)\longrightarrow(i,r)\bigr),
                                                        \label{ds:potential}
\end{equation}
where only triangles contained in \(W\) occur, and each cyclic path is
included once. Path multiplication is composition of arrow maps.
We use covariant representations of this displayed quiver; these are
the right modules in the convention of \cite[\S3.2]{DS26}. Set
\[
 A=A_\ell^\xi=\C Q/(\partial_a\mathcal W:a\in Q_1).
\]
For \(s\in W\), denote its indecomposable projective and injective
modules by \(P_s\) and \(I_s\).

The derivatives with respect to oblique arrows give
\[
 a_{ij,r}\epsilon_{i,r}
     +\epsilon_{j,r-1}a_{ij,r-2}=0.
\]
Each summand is omitted if one of its vertices lies outside \(W\).
Thus a vertical arrow can be moved past an adjacent oblique arrow;
if the second path leaves \(W\), the first is zero.
Repeatedly applying these relations writes every nonzero
path as a path of vertical arrows followed by a path of oblique arrows.
Let \(R\) be the difference between the largest and smallest spectral
coordinates in \(W\). The first path has length at most
\(\lfloor R/2\rfloor\), and the second at most \(R\). Thus every path of
length greater than \(\lfloor R/2\rfloor+R\) vanishes. In particular,
the arrow ideal of \(A\) is nilpotent. This is the path calculation in
\cite[proof of Proposition 4.17]{HL16KR}, with the boundary relations
retained. The calculation uses only the endpoint inequalities, so it
applies to every height function. That proposition also gives the rigidity, hence
nondegeneracy, of the quiver with potential.

Let \(\mathcal C_A\) be the Hom-finite Amiot cluster category of
\((Q,\mathcal W)\), and let \(T=\bigoplus_{s\in W}T_s\) be its canonical
cluster-tilting object, with
\(\End_{\mathcal C_A}(T)=A\) in the convention just fixed.
For an object \(M\), use the Duan--Schiffler degree
\begin{equation}
 g_{\mathrm{DS}}(M)=\ind_T(M[-1]).                         \label{ds:object-degree}
\end{equation}
More explicitly, if
\[
 T^-\longrightarrow T^+\longrightarrow M[-1]
       \longrightarrow T^-[1],\qquad T^\pm\in\add T,
\]
is a minimal presentation triangle, its degree is
\([T^+]-[T^-]\in K_0(\add T)=\Z^W\).

Write \(Y_{i,r}=Y_{i,q^r}\), and put
\begin{equation}
 A_{i,r-1}=Y_{i,r-2}Y_{i,r}\prod_{j\sim i}Y_{j,r-1}^{-1},
 \qquad
 z_{i,r}=\prod_{\substack{s=r,r+2,\ldots,\xi_i}}Y_{i,s}.
                                                        \label{ds:root-KR}
\end{equation}
The category \(\cC_\ell^{\leq\xi}\) consists of finite-dimensional
type-one quantum affine modules whose simple constituents have
dominant highest monomials in the \(Y_{i,r}\), \((i,r)\in\widetilde W\).
Its frozen simples are \(L(z_{i,\xi_i-2\ell})\).
For
\[
 m=\prod_{(i,r)\in\widetilde W}Y_{i,r}^{u_{i,r}},
 \qquad u_{i,r}\in\N,
\]
extend \(u\) by zero outside \(\widetilde W\). Its exponent in the
\(z\)-coordinates is
\begin{equation}
 \widetilde g_{i,r}=u_{i,r}-u_{i,r-2}\quad((i,r)\in\widetilde W),
 \qquad g=\widetilde g|_W.                               \label{ds:degree}
\end{equation}
We reserve \(g^{\mathrm{full}}_{i,r}=u_{i,r}-u_{i,r-2}\) for the
same difference on the whole lattice. Thus
\(g^{\mathrm{full}}_{i,\xi_i+2}=-u_{i,\xi_i}\), whereas
\(\widetilde g\) has no coordinate there.

The truncated character \(\chq^{\leq\xi}L(m)\) is obtained by deleting
monomials involving a \(Y\)-variable outside \(\widetilde W\), as in
\cite[\S3.1 and \S4.3]{DS26}. In the initial torus its leading
monomial is \(z^{\widetilde g}=m\). For \(e\in\N^W\), put
\[
 \widehat y^e=\prod_{(i,r)\in W}A_{i,r-1}^{-e_{i,r}}.
\]
Let \(P=\widetilde B\) be the extended exchange matrix, with
\(b_{st}=\#(t\to s)-\#(s\to t)\). Direct substitution in
\eqref{ds:root-KR} gives \(\widehat y^e=z^{Pe}\).
The mutable part of \(P\) is denoted by \(B\). The generic kernel
prescribed in the conjecture is
\begin{equation}
 K(m)=\ker\left(
       \bigoplus_{s\in W}I_s^{[-g_s]_+}
          \longrightarrow
       \bigoplus_{s\in W}I_s^{[g_s]_+}\right),             \label{ds:generic-kernel}
\end{equation}
where the map is general in this affine Hom space and
\([a]_+=\max(a,0)\). For a finite-dimensional \(A\)-module \(K\), its
\(F\)-polynomial is
\[
 F_K(y)=\sum_{e\in\N^W}\chi(\Gr_eK)y^e.
\]
Here \(\Gr_eK\) is the projective variety of submodules of dimension
vector \(e\), and \(\chi\) is the topological Euler characteristic.

\subsection{A residue bound for tensor powers}

We first prove a restriction on the support of an actual simple
character. The parameter \(q\in\C^\times\) is fixed throughout this
argument and is not a root of unity.

\begin{lemma}\label{ds:jet}
Let \(L(\psi^r)\) be the simple module of highest rational
\(\ell\)-weight \(\psi^r\). Fix a nonzero colored spectral multiset
\[
 e=\{(i_1,x_1),\ldots,(i_N,x_N)\},\qquad x_a\ne0.
\]
Set \(h_a=-\ord_{z=x_a}\psi_{i_a}(z)\) and
\(H=\sum_{a=1}^Nh_a\). If \(\rho_r(e)\) is the coefficient belonging
to this root correction, then, with \(B_N=2\binom N2\) and
\(T_r=rH+B_N-N\),
\begin{equation}
 \rho_r(e)\leq N!\binom{N+T_r}{N}\quad(T_r\geq0),
 \qquad
 \rho_r(e)=0\quad(T_r<0).                               \label{ds:jet-bound}
\end{equation}
\end{lemma}

\begin{proof}
We use the local residue realization of the actual simple module in
\cite[Corollary 3.9 and equations (127)--(136)]{HN26}.
Its standing parameter assumption is exactly the one fixed above;
Example 2.8 identifies the finite-type shuffle quotient with the
Drinfeld--Serre algebra.

In fixed colored degree \(N\), the negative shuffle algebra is spanned
by symmetrizations of
\[
 z_1^{d_1}\cdots z_N^{d_N}
 \prod_{a<b}\zeta_{i_bi_a}(z_b/z_a),\qquad
 \zeta_{ij}(t)=\frac{t-q^{-c_{ij}}}{t-1}.
\]
Here \(C=(c_{ij})\) is the symmetric Cartan matrix and \(d_a\in\Z\).
Consequently
\[
 D(z)=\prod_{a<b}(z_b-z_a)
\]
is a common denominator. For every shuffle element \(F\), the
function \(G=DF\) is Laurent polynomial and hence regular near the
selected point. This remains true if spectral coordinates coincide.

Put \(u_a=z_a/x_a-1\). Locally,
\[
 \psi_{i_a}(z_a)^r=u_a^{-rh_a}v_a(u_a)^r,\qquad
 v_a\in\C[[u_a]]^\times.
\]
The residue test following equation (132) of \cite{HN26} pairs \(F\)
against arbitrary Laurent polynomials, for each ordering. Apart from
these regular test functions, the fixed rational factor is
\[
 D(z)^{-1}\prod_{a<b}\zeta_{i_bi_a}(z_b/z_a)^{-1}.
\]
Every denominator is a unit at the selected point or a homogeneous
linear form in the \(u_a\). There are at most \(B_N\) possibly
vanishing linear factors; this bound allows both \(D\) and the
shuffle kernels and is independent of \(r\). Numerator factors,
units, test functions, and \(dz_a/z_a=du_a/(1+u_a)\) contribute
nonnegative Taylor degrees.

In every ordered Laurent expansion, an inverse homogeneous linear
form has total degree \(-1\). Thus, if \(\ord_0G=d\), every term of
the integrand has total degree at least \(d-B_N-rH\). The iterated
residue extracts total degree \(-N\). It therefore vanishes for
every test function if \(d>T_r\).

For \(T_r\geq0\), send \(F\) to the jets of \(DF\) of total degree at
most \(T_r\), at the at most \(N!\) orderings and assignments of the
colored multiset. The kernel of this linear map is contained in the
local residue annihilator. The quotient by that annihilator is
therefore a quotient of the jet-map image. Each jet space has
dimension \(\binom{N+T_r}{N}\). Equations (135)--(136) of
\cite{HN26} identify its local quotient dimension with the indicated
simple-character contribution and give \eqref{ds:jet-bound}.
If \(T_r<0\), every regular numerator has order greater than \(T_r\),
so the quotient is zero.
\end{proof}

The root corrections in this lemma are unambiguous. On one spectral
\(q^\Z\)-orbit, a finite relation among the ordinary root monomials
is a vector Laurent polynomial in the kernel of the quantum Cartan
matrix
\[
 C(t)=(t+t^{-1})\id-(\delta_{i\sim j})_{i,j\in I}.
\]
Here \(\delta_{i\sim j}\) is one for adjacent vertices and zero otherwise.
Its determinant is nonzero, since \(C(1)\) is the finite Cartan
matrix. Multiplication by its adjugate proves that the vector is zero.
Different spectral orbits are independent, and the assumption on \(q\)
identifies distinct integral spectral positions. Thus the coefficients
in Lemma \ref{ds:jet} are the coefficients of the specified inverse
root monomials.

\begin{proposition}\label{ds:strict-support}
If \(L(m)\) is real, every nonhighest monomial
\(m\prod A_{i,r-1}^{-e_{i,r}}\) of its full character satisfies
\[
 \sum_{i,r}g^{\mathrm{full}}_{i,r}e_{i,r}<0.
\]
In particular, every nonzero correction of its truncated character
satisfies \(g\cdot e<0\).
\end{proposition}

\begin{proof}
Hernandez's tensor-product theorem \cite{H10} gives
\(L(m)^{\otimes r}=L(m^r)\) for every \(r\geq1\).
Let a nonhighest correction \(e\) have coefficient \(a_e>0\).
The coefficient at the same correction in the \(r\)-th power of the
normalized character is at least \(ra_e\): choose this correction
in one tensor factor and the highest monomial in all other factors.

The highest rational weight in the residue coordinate is
\[
 \psi_i(z)=q^{\sum_su_{i,s}}
 \prod_s\left(\frac{1-q^{s-1}/z}{1-q^{s+1}/z}\right)^{u_{i,s}}.
\]
Its signed pole order at \(z=q^{r-1}\) is
\(u_{i,r-2}-u_{i,r}=-g^{\mathrm{full}}_{i,r}\).
If \(-g^{\mathrm{full}}\cdot e=0\), Lemma \ref{ds:jet} bounds the
coefficient independently of \(r\). If it is negative, that
coefficient eventually vanishes. Both contradict \(ra_e\).
Thus \(-g^{\mathrm{full}}\cdot e>0\). Restriction to \(e\in\N^W\)
gives the last assertion.
\end{proof}

\subsection{The quantum torus and its geometric normalization}

The independent formal parameter in the quantum Grothendieck ring is
\(v\). Let \(\Lambda\) be the integral skew-symmetric form of the
Duan--Schiffler seed. We use normalized monomials with multiplication
\begin{equation}
 X^aX^b=v^{\Lambda(a,b)}X^{a+b},\qquad
 P^T\Lambda=(2\id\mid0),\qquad
 \Lambda(a,Pe)=-2a|_W\cdot e.                            \label{ds:torus}
\end{equation}
The second identity is \cite[Proposition 3.6]{DS26}; their parameter
\(t_{\rm DS}\) equals \(v^2\). It implies that \(P\) has full column rank.
Write \(Y^e=X^{Pe}\). These \(Y^e\) are correction monomials in the
quantum torus; the spectral variables \(Y_{i,r}\) always carry both
indices.

We record the precise conversion from the geometric multiplication
used later. Write \(e_{i,r}\) for a spectral coordinate basis vector.
Let \(\tau\) act on a finitely supported spectral vector by
\((\tau u)_{i,r}=u_{i,r+1}\), and set
\(\mathsf C=\tau+\tau^{-1}-(\delta_{i\sim j})\).
Let \(C(z)=(z+z^{-1})\id-(\delta_{i\sim j})\), and let
\(\widetilde C_{ij}(k)\) be the coefficient of \(z^k\) in
\(C(z)^{-1}\), extended by zero for \(k\leq0\). The inverse
\(\mathsf C^{-1}\) below is computed from the lower spectral boundary:
its application to \(e_{i,r}\) has coefficient
\(\widetilde C_{ji}(s-r)\) at \((j,s)\).
Set \(\widehat I_\xi^\circ=\{(i,r-1):(i,r)\in\widehat I_\xi\}\).
For an index set \(S\), \(\Z^{(S)}\) denotes its finitely supported
integral vectors.

\begin{lemma}\label{ds:parameter-twist}
Define alternating forms on spectral exponent vectors by
\begin{align}
 \varepsilon(u,w)
 &=\langle\mathsf C^{-1}u,\tau^{-1}w\rangle
   -\langle\mathsf C^{-1}w,\tau^{-1}u\rangle,\notag\\
 \mathcal N(e_{i,r},e_{j,s})
 &=\widetilde C_{ij}(s-r+1)+\widetilde C_{ij}(r-s-1)
   -\widetilde C_{ij}(s-r-1)-\widetilde C_{ij}(r-s+1).
                                                        \label{ds:two-forms}
\end{align}
Then \(\beta=2\varepsilon-\mathcal N\) vanishes when either argument
lies in the finite root lattice \(\mathsf C\Z^{(\widehat I_\xi^\circ)}\).
After setting the geometric shift parameter \(t=v^2\), the
multiplication \(t^{\varepsilon(u,w)}e(u+w)\) becomes the
Duan--Schiffler multiplication upon twisting homogeneous products by
\(v^{-\beta(u,w)}\).
For \(u=aw-\mathsf C e_1\) and \(u'=bw-\mathsf C e_2\), this twist
is one.
\end{lemma}

\begin{proof}
All pairings are finite because one argument in each pairing is
finitely supported. The recurrence
\[
 \widetilde C_{ij}(k+1)+\widetilde C_{ij}(k-1)
       -\sum_{h\sim j}\widetilde C_{ih}(k)=\delta_{ij}\delta_{k0}
\]
holds for every integer \(k\). On basis vectors,
\(\varepsilon(e_{i,r},e_{j,s})
=\widetilde C_{ij}(s-r+1)-\widetilde C_{ij}(r-s+1)\).
Applying the recurrence to the second argument gives
\begin{align*}
 \varepsilon(u,\mathsf C e)
   &=\sum_{i,s}e_{i,s}(u_{i,s+1}-u_{i,s-1}),\\
 \mathcal N(u,\mathsf C e)
   &=2\sum_{i,s}e_{i,s}(u_{i,s+1}-u_{i,s-1}).
\end{align*}
Thus \(\beta(u,\mathsf C e)=0\); alternation gives the assertion in
the first argument. The form \(\beta\) consequently descends to the
quotient of spectral exponents by root exponents. Bilinearity makes
\(v^{-\beta}\) a multiplicative two-cocycle, so the indicated twist
is associative. Its new exponent is \(2\varepsilon-\beta=\mathcal N\).
Under \(X_{i,r}\mapsto z_{i,r}\), the latter form is exactly
\(\Lambda\), by \cite[equations (3.1)--(3.3)]{DS26}.
Finally,
\[
 \beta(aw-\mathsf C e_1,bw-\mathsf C e_2)
       =ab\beta(w,w)=0.\qedhere
\]
\end{proof}

Nakajima's geometric simple characters have coefficients in
\(\N[t^{\pm1}]\) by the IC-stalk construction of
\cite[equation (3.18)]{N11}. Their multiplication constants have the
same positivity property \cite[Theorem 3.22]{N11}. The twist in Lemma
\ref{ds:parameter-twist} is constant on each pair of pointed
root cosets. It changes only the leading product phase. Thus it
preserves positivity, bar invariance, and every normalized
injective-standard expansion. More explicitly, in a normalized
product of standard factors the cocycle multiplier is the same
on every product of constituent monomials as on the product of
highest monomials; normalization cancels it. The standard
characters, and their unique bar-invariant triangular
corrections, are unchanged as coefficient vectors.
In particular, the actual simple
characters in \eqref{ds:torus} have nonnegative Laurent
coefficients, and their multiplication constants specialize at
\(v=1\) to the usual composition multiplicities.

We invert the frozen classes. Normalized multiplication by them
preserves actual simples, as proved in Lemma \ref{ds:frozen}.
Write \(L_a\) for the resulting normalized simple basis element of
extended degree \(a\in\Z^{\widetilde W}\). A localized simple class
is called real if \(L_a^2=L_{2a}\); this agrees with reality of
any dominant frozen translate.

Orient each Dynkin edge from higher to lower \(\xi\), choose a
Coxeter order \(c=(i_1,\ldots,i_{|I|})\) adapted to that orientation,
and take the word \(c^{\ell+1}\). Number the occurrences of each
color by \(p=0,\ldots,\ell\), and identify the occurrence \((i,p)\)
with \((i,\xi_i-2p)\). The last occurrence is frozen. The initial
interval module at this occurrence has highest monomial
\(z_{i,\xi_i-2p}\). A fundamental highest monomial \(Y_{i,r}\)
has degree
\[
 e_{(i,r)}-e_{(i,r+2)},
\]
where the second term is zero above the window. Summing these
degrees gives exactly \(\widetilde g\) in \eqref{ds:degree}.
The positive-word seed \(\dot{\mathbf s}(c^{\ell+1})\) has exchange
matrix \(P\): its vertical arrows are
\((i,p+1)\to(i,p)\), and, when \(\xi_i=\xi_j+1\), its oblique
arrows are \((i,p)\to(j,p)\) and \((j,p)\to(i,p+1)\), whenever
the endpoints lie in the word. These are the arrows of
\eqref{ds:window}. Theorem A.12 of \cite{Qin25} uses the opposite
seed, whose matrix is \(-P\). Its canonical anti-isomorphism,
followed by the inverse character anti-isomorphism of
\cite[Remark A.9]{Qin25}, cancels the two product reversals.
The resulting algebra isomorphism identifies the positive-word
seed with the present seed and sends its initial interval
variables to the classes with highest monomials \(z_{i,r}\).
The compatible multiplication is
\eqref{ds:torus}, with the conversion of Lemma
\ref{ds:parameter-twist}. Thus \cite[Theorems 6.7 and A.12]{Qin25}
identify the common triangular basis with the \(L_a\), including
their degrees. This finite-word seed is injective-reachable.
The equality of the ordinary and upper algebras for this finite word
is \cite[Theorem 6.17(2)]{Qin25}. Hence
\cite[Proposition 4.14]{DM21} puts each \(L_a\), and each injective
standard element, in the finite span of the quantum theta functions
\(\vartheta_p^v\).

Each \(L_a\) is bar invariant, is pointed at
\(X^a\), and has an injective-standard expansion
\begin{equation}
 L_a=I_a+\sum_{0\ne f\in\N^W}b_{a,f}(v)I_{a+Pf},
 \qquad b_{a,f}(v)\in v^{-1}\Z[v^{-1}].                 \label{ds:triangular}
\end{equation}
This equality is interpreted coefficientwise in positive correction
degree. The theta expansion is finite. In every generic scattering
chart a theta function is pointed at its label, with leading
coefficient one, integral Laurent coefficients, and positive
classical specialization. Transport preserves the bar involution.
These assertions are respectively
\cite[Lemma 6.2 and Definitions 6.3--6.4]{Qin25} and
\cite[Theorems 3.2 and 3.9, Proposition 3.12]{DM21}.

\subsection{Finite-degree transport and positive theta coefficients}

We give the coefficient argument with all frozen coordinates retained.
For \(c\in\Z^W\), define the automorphism
\[
 \sigma_c(Y^e)=v^{-4c\cdot e}Y^e.
\]

All infinite products are taken in the positive correction
completion over \(\Q(v)\). A calculation modulo
\(\{e:e\not\leq E\}\) means equality of coefficients for
\(0\leq e\leq E\), where \(E\in\N^W\) and inequalities are
componentwise. This is a finite positive-degree quotient:
the omitted set is upward closed, so products and inverses of
units with constant term one respect it.

Let \(H\) be the scattering group element from the positive chamber
to the negative chamber supplied by injective reachability.
Normalize the injective variables by frozen monomials, so their
mutable leading degrees are the negatives of the coordinate vectors.
The injective standard of degree \(a\) is the normalized product of
the positive part of \(a\) and the injective monomial for its negative
part. Commuting its leading monomial past \(H^{-1}\) gives
\begin{equation}
 I_a=X^a\sigma_{a_-}(H^{-1})H,                           \label{ds:standard}
\end{equation}
where \((a_-)_s=[-a_s]_+\) for \(s\in W\). The frozen leading
phase is removed by normalization, and compatibility in
\eqref{ds:torus} makes it independent of correction degree.

Fix a box \(0\leq e\leq E\), and a vector \(\nu\in\Z^W\) with
\(\nu\cdot e\ne0\) for every nonzero \(e\) in that box. Extend it
by zero in the frozen coordinates. Canonical factorization at a
nearby generic endpoint gives
\begin{equation}
 H=TF,\qquad
 F=1+\sum_{\nu\cdot d<0}f_dY^d,\qquad
 T=1+\sum_{\nu\cdot d>0}t_dY^d.                          \label{ds:factorization}
\end{equation}
The equalities here and in the next calculation are in the fixed
box. The chart transport is \(\iota_\nu=\Ad_F\). Since
\(F X^a=X^a\sigma_{-a|_W}(F)\), equations
\eqref{ds:standard}--\eqref{ds:factorization} give the exact identity
\begin{equation}
 \iota_\nu(I_a)
   =X^a\sigma_{-a|_W}(F)\sigma_{a_-}(H^{-1})T.           \label{ds:three-factors}
\end{equation}

\begin{lemma}\label{ds:far-label}
Fix \(E\), a finite set of extended integral vectors \(h\), and
\(\nu\) as above. For all sufficiently large \(N\), uniformly for
these \(h\),
\[
 \iota_\nu(L_{N\nu+h})=X^{N\nu+h}
       \pmod{\{e:e\not\leq E\}}.
\]
\end{lemma}

\begin{proof}
For a rational function of \(v\), let \(\deg_v\) mean its degree at
infinity. Put \(a=N\nu+h\), and take a term of correction degree
\(e=d_1+d_2+d_3\) in \eqref{ds:three-factors}.
The coefficients of \(F,H^{-1},T\) and their internal multiplication
phases are fixed functions of \(v\). The remaining phase, relative
to the normalized monomial \(X^{a+Pe}\), is
\[
 4a|_W\cdot d_1-4a_-\cdot d_2-2a|_W\cdot e.
\]
For sufficiently large \(N\), the coefficient of \(N\) in this
expression is
\begin{equation}
 2\bigl(\nu\cdot d_1-|\nu|\cdot d_2-\nu\cdot d_3\bigr).
                                                        \label{ds:degree-slope}
\end{equation}
Here \(|\nu|\) is taken coordinatewise. If a contribution is nonzero,
\(\nu\cdot d_1\leq0\) and \(\nu\cdot d_3\geq0\). Consequently
\[
 \nu\cdot d_1-|\nu|\cdot d_2-\nu\cdot d_3
 \leq-|\nu\cdot d_1|-|\nu\cdot d_2|-|\nu\cdot d_3|
 \leq-|\nu\cdot e|<0
\]
for \(e\ne0\). There are finitely many splittings in the fixed box.
All remaining degrees are bounded uniformly for the finite offset
set. Every nonleading coefficient of the transported \(I_a\) therefore
has negative degree for large \(N\).

Apply \eqref{ds:triangular}. At a target \(e\leq E\), only
\(f\leq e\) can contribute. Enlarge the finite offset set by all
\(Pf\), \(f\leq E\). If \(f<e\), the estimate just proved applies to
the remaining nonzero correction \(e-f\). If \(f=e\), the
coefficient is \(b_{a,e}(v)\), already of negative degree. Thus
every nonleading coefficient of \(\iota_\nu(L_a)\) has negative
degree.

The coefficients are Laurent polynomials: the ordinary cluster
algebra lies in the finite quantum theta span, and its theta
functions have integral expansions in this chart. They are bar
invariant because \(L_a\), its transport, and the normalized
monomials are bar invariant. A Laurent polynomial invariant under
\(v\mapsto v^{-1}\) and of negative highest degree is zero.
\end{proof}

\begin{proposition}\label{ds:theta-positive}
The classical theta expansion of every localized actual simple is
finite and has the form
\begin{equation}
 L_a\big|_{v=1}=\vartheta_a+
       \sum_{0\ne e\in\N^W}c_e\,\vartheta_{a+Pe},
 \qquad c_e\in\N.                                      \label{ds:theta-positive-eq}
\end{equation}
Here \(\vartheta_p=\vartheta_p^v|_{v=1}\). In particular,
the Laurent support of \(\vartheta_a\) in the initial torus is
contained coefficientwise in that of \(L_a|_{v=1}\).
\end{proposition}

\begin{proof}
Begin with the finite quantum theta expansion, allowing signed
coefficients. Its labels lie in \(a+P\N^W\).
Indeed, among any labels outside that cone choose one minimal in
the positive-correction order. Its leading monomial cannot be
cancelled by a label in the cone, nor by a larger label, and
minimality excludes a smaller offending label. It would then occur
outside the pointed support of \(L_a\), a contradiction.
The coefficient of \(\vartheta_a^v\) is one.

Fix a target \(p=a+PE\), \(E\ne0\), and put
\[
 \nu=(1+|E|)p|_W+\one,\qquad |E|=\sum_sE_s.
\]
For \(0<d\leq E\), an integral nonzero \(p|_W\cdot d\) has the
same sign as \(\nu\cdot d\), since
\(|\one\cdot d|\leq|E|<1+|E|\). If \(p|_W\cdot d=0\), then
\(\nu\cdot d=|d|>0\). Choose the generic endpoint of
\(\iota_\nu\) sufficiently close to \(\nu\) to preserve these signs.

A broken line contributing \(X^p\) has reverse final segment
\(Q+tp\), \(t\geq0\). A last bend would lie on \(d^\perp\) for a
nonzero \(d\leq E\). If \(p|_W\cdot d\ne0\), the pairing of this
ray with \(d\) stays strictly of one sign. If it is zero, that
pairing is the nonzero constant \(Q|_W\cdot d\).
Thus no last bend exists. Only the straight line with initial
label \(p\) contributes. Writing
\(c_p(v)=[\vartheta_p^v]L_a\), we obtain
\[
 [X^p]\iota_\nu(L_a)=c_p(v).
\]

Expand the actual product \(L_aL_{N\nu}\). Its labels lie in
\(N\nu+a+P\N^W\), by pointedness and the same minimal-label argument.
To read its coefficient at \(N\nu+p\), only labels
\(N\nu+a+Pf\), \(f\leq E\), can occur. Apply Lemma
\ref{ds:far-label} simultaneously to this finite set and to
\(L_{N\nu}\). The latter becomes \(X^{N\nu}\), and every possible
output becomes its leading monomial in the box. Therefore
\begin{equation}
 [L_{N\nu+p}](L_aL_{N\nu})
       =v^{\Lambda(p,N\nu)}c_p(v).                      \label{ds:extract}
\end{equation}
This is an equality of Laurent polynomials. At \(v=1\) the left
side is a nonnegative composition multiplicity. Hence
\(c_p(1)\geq0\).
The theta functions themselves have nonnegative classical
coefficients, so \eqref{ds:theta-positive-eq} also gives the support
assertion.
\end{proof}

\subsection{Positive tensor powers and simplicity}

\begin{theorem}\label{ds:scalar-ray}
Let \(a\in\Z^{\widetilde W}\). Suppose elements \(C_r\) of the
localized quantum Grothendieck ring, for all \(r\geq1\), satisfy
\begin{align}
 C_r&=C_1^r,\notag\\
 C_r&=L_{ra}+
        \sum_{0\ne f\in\N^W}\mu_{r,f}L_{ra+Pf},
       \qquad \mu_{r,f}\in\N,                           \label{ds:ray-input}\\
 C_1&=X^a+
       \sum_{\substack{0\ne e\in\N^W\\a|_W\cdot e<0}}
                      c_e(v)X^{a+Pe}.                 \notag
\end{align}
Each sum in the second line is finite; its multiplicities are
ordinary integers. Then \(C_r=L_{ra}\) for every \(r\geq1\).
Consequently \(L_a\) is real and
\(L_a|_{v=1}=\vartheta_a\).
\end{theorem}

\begin{proof}
Fix a correction box \(0\leq e\leq E\). Choose a generic \(\nu\)
arbitrarily close to \(a|_W\), preserving every nonzero sign
of \(a|_W\cdot d\) for \(0<d\leq E\). Form \(H=TF\) as in
\eqref{ds:factorization}. For \(k=ra+h\), with \(h\) in a fixed
finite set, the coefficient of \(r\) in the phase of
\eqref{ds:three-factors} is
\begin{equation}
 2\bigl(a|_W\cdot d_1-\lvert a|_W\rvert\cdot d_2
                   -a|_W\cdot d_3\bigr)\leq0.          \label{ds:weak-slope}
\end{equation}
Indeed \(d_1\) has nonpositive \(a|_W\)-pairing and \(d_3\)
nonnegative pairing; the middle term is nonpositive.
For each fixed target the remaining rational-function degrees
are bounded independently of \(r\).

Expand all actual basis terms in \eqref{ds:ray-input} by
\eqref{ds:triangular}. At \(ra+Pe\), only \(f\leq e\) and subsequent
triangular corrections \(f'\leq e-f\) can contribute. Thus all
offsets \(h=P(f+f')\) belong to one finite set independent of \(r\).
The triangular coefficients have degree at most zero.
The scalars \(\mu_{r,f}\) have degree zero even when their numerical
values grow with \(r\). Equation \eqref{ds:weak-slope} therefore
gives a constant \(D_E\) such that
\begin{equation}
 \deg_v[X^{ra+Pe}]\Ad_F(C_r)\leq D_E
            \quad(e\leq E)                             \label{ds:ray-bound}
\end{equation}
for all sufficiently large \(r\).

Set \(G=\Ad_F(C_1)\) in the chosen box. The corrections of \(F\)
and \(F^{-1}\) have nonpositive \(a|_W\)-pairing. Hence the same is
true of the corrections of \(G\).
On the algebra supported in nonpositive pairing, the projection
onto pairing zero is multiplicative: a sum of two nonpositive
pairings is zero precisely when both are zero. The pairing-zero
part of \(C_1\) is \(X^a\). Every pairing-zero monomial in \(F\)
commutes with \(X^a\), by compatibility. Thus the pairing-zero
part of \(G\) is also exactly \(X^a\).

If \(G\) has a nonleading term in the box, choose one of smallest
positive total correction degree, say
\(b_e(v)X^{a+Pe}\). Its pairing \(a|_W\cdot e\) is strictly negative.
No expression of \(e\) as a sum of two nonzero supported corrections
is possible, since each would have smaller total degree. In \(G^r\)
the target correction therefore comes from exactly one insertion
of this term. Commuting the \(r-1\) leading monomials on its two
sides gives the coefficient
\begin{equation}
 b_e(v)\sum_{j=0}^{r-1}
       v^{(2j-r+1)\Lambda(a,Pe)}.                      \label{ds:one-insertion}
\end{equation}
The nonzero integer \(\Lambda(a,Pe)=-2a|_W\cdot e\)
implies that the displayed powers are distinct, and that the
largest power has coefficient one. Hence its degree is
\[
 \deg_v b_e+(r-1)|\Lambda(a,Pe)|.
\]
This contradicts \eqref{ds:ray-bound}, since
\(G^r=\Ad_F(C_r)\). It follows that
\begin{equation}
 \Ad_F(C_1)=X^a,\qquad
 \Ad_F(C_s)=X^{sa}
       \pmod{\{e:e\not\leq E\}}                         \label{ds:ray-monomial}
\end{equation}
for every fixed \(s\).

By Proposition \ref{ds:theta-positive}, the classical theta
expansion of \(C_s\) is finite and nonnegative, and its coefficient
at \(\vartheta_{sa}\) is one. If a further label \(sa+PE\) had
positive coefficient, its theta function would contribute its
leading monomial with positive coefficient in the generic chart
used for this box. All other theta contributions are nonnegative.
This contradicts \eqref{ds:ray-monomial}.
Thus \(C_s|_{v=1}=\vartheta_{sa}\).
Each nonzero \(\mu_{s,f}\) in \eqref{ds:ray-input} would contribute
at least \(\mu_{s,f}\) to the coefficient of
\(\vartheta_{sa+Pf}\). Therefore every such \(\mu_{s,f}\) is zero.
This proves \(C_s=L_{sa}\) already over \(\Z[v^{\pm1}]\).
Taking \(s=1,2\) gives the last assertions.
\end{proof}

\begin{corollary}\label{ds:real-theta}
For every actual real simple of extended degree \(a\),
\[
 L_a^r=L_{ra}\quad(r\geq1),\qquad
 L_a|_{v=1}=\vartheta_a.
\]
\end{corollary}

\begin{proof}
Every ordinary tensor power is simple by \cite{H10}. Positivity of
the quantum structure constants makes a quantum product whose
classical specialization is one simple with multiplicity one a
Laurent monomial times that simple. Its leading phase here is
\(\Lambda(ra,a)=0\). Induction gives \(L_a^r=L_{ra}\).
Nonnegative quantum monomial coefficients cannot vanish on
specializing \(v=1\), so Proposition \ref{ds:strict-support} gives
the strict quantum support required in Theorem
\ref{ds:scalar-ray}. Apply that theorem to \(C_r=L_{ra}\).
\end{proof}

\subsection{Nonzero critical invariants on a stability wall}

For a finite-dimensional \(A\)-module \(M\), let \(\dim M\in\N^W\)
be its dimension vector. A real vector \(\theta\in\R^W\) defines
semistability by
\[
 \theta\cdot\dim M=0,\qquad
 \theta\cdot\dim N\leq0\quad\text{for every }N\subset M.
\]
Stability replaces the latter inequality by a strict inequality
for every proper nonzero submodule. The semistable wall of \(M\)
is the set of weights making it semistable.

Giving the vertical arrows of \(Q\) weight one and the oblique
arrows weight zero gives an algebraic \(\C^\times\)-action.
Every summand of \(\mathcal W\) has weight one, and the quiver
remaining after deletion of vertical arrows is acyclic.
These two facts will provide nonvanishing of the critical
invariant of a nonempty wall.

\begin{lemma}\label{ds:BB}
Let \(X\) be a smooth quasi-projective complex variety with a
linearized algebraic \(\C^\times\)-action. Suppose every orbit has
a limit at zero and the fixed locus is proper. Let
\(f:X\longrightarrow\C\) satisfy \(f(tx)=tf(x)\).
If \(\Crit(f)\ne\varnothing\), the compactly supported weight
polynomial of the shifted vanishing-cycle complex
\(\phi_f[-1]\Q_X\) is nonzero.
\end{lemma}

\begin{proof}
Write \(X_F^+\to F\) for the attracting stratum of a connected
fixed component and \(r_F\) for its affine-fiber rank. The
Białynicki--Birula decomposition and the absolute motivic
vanishing-cycle formula apply under the stated hypotheses
\cite[Proposition 2.12 and Appendix B]{BBS13}.
Locally over \(F\), the attracting fiber admits homogeneous
positive-weight coordinates. To obtain these coordinates, lift a
homogeneous basis of its augmentation ideal modulo its square;
graded Nakayama and smoothness identify the resulting graded
algebra with a polynomial algebra.
Every positive weight is an integer at least one. The restriction
of a weight-one regular function is therefore linear in the
weight-one coordinates and independent of the others. Write it as
\(\langle s_F,y_1\rangle\), and put \(Z_F=Z(s_F)\subset F\).

At a fixed point, \(df\) can be nonzero only on the weight-one
tangent subspace. Hence \(Z_F=F\cap\Crit(f)\).
Over \(F\setminus Z_F\), the zero and one fibers of the linear
form are affine bundles of the same rank \(r_F-1\). Over \(Z_F\)
only the zero fiber occurs, with rank \(r_F\). In the
Grothendieck ring of varieties,
\begin{equation}
 [f^{-1}(0)]-[f^{-1}(1)]
       =\sum_F\mathbb L^{r_F}[Z_F],                    \label{ds:BB-motive}
\end{equation}
where \(\mathbb L=[\mathbb A^1]\).
The left side is the absolute class of the shifted vanishing
cycles by the cited motivic formula; weight one makes its
character primitive.

The limit of a critical point is critical, since the critical
locus is closed and invariant. Thus some \(Z_F\) is nonempty.
All \(Z_F\) are proper. In their compactly supported
Hodge--Deligne polynomials, the coefficient of the highest
diagonal degree is the positive number of irreducible components
of maximal dimension. Choose the maximal value of
\(r_F+\dim Z_F\) in \eqref{ds:BB-motive}. At its highest weight,
all contributions are positive and lower-dimensional terms do
not contribute. Their sum is nonzero. This proves the assertion
after weight realization. A virtual shift or Tate twist
multiplies it by an invertible sign and monomial.
\end{proof}

\begin{proposition}\label{ds:wall-visible-geometric}
Suppose \(\theta\in\Q^W\) admits a nonzero semistable \(A\)-module.
There is a nonzero dimension vector \(d\) for which the actual
critical weight polynomial of the \(\theta\)-stable moduli is
nonzero.
\end{proposition}

\begin{proof}
Choose a nonzero semistable dimension vector \(d\) of smallest
total dimension. Every semistable module of dimension \(d\) is
stable: a proper Jordan--Hölder factor in the abelian category of
semistable modules would have smaller positive dimension.

Choose positive integers \(m_s\), \(s\in W\), add a source vertex
\(\infty\), and add \(m_s\) arrows \(\infty\to s\).
Give the source dimension one and these arrows weight zero.
The potential remains \(\mathcal W\).
Set \(R=\sum_s m_sd_s>0\), and choose a sufficiently small
positive rational number \(\epsilon\). Put
\[
 \zeta_s=\theta_s-\epsilon m_s,\qquad
 \zeta_\infty=\epsilon R.
\]
For every proper nonzero subdimension vector \((e,\eta)\) with
\(\eta=0,1\), choose \(\epsilon\) small enough that it preserves
the sign of every nonzero \(\theta\cdot e\).
If \(\theta\cdot e=0\), its \(\zeta\)-value is
\(-\epsilon m\cdot e<0\) when \(\eta=0\), and
\(\epsilon m\cdot(d-e)>0\) when \(\eta=1\), apart from the
excluded zero and total vectors. Hence every free-quiver
\(\zeta\)-semistable representation of dimension \((d,1)\)
is stable. Its quotient \(X_{\mathrm{fr}}\) is smooth:
the projective base-change group acts freely on the stable locus.
The function \(f_{\mathrm{fr}}=\Tr\mathcal W\) descends to this
smooth quotient and has weight one.

On its critical locus the underlying representation is
\(\theta\)-semistable. Otherwise a submodule with positive
\(\theta\)-weight, taken with source component zero, would remain
destabilizing for \(\zeta\). Minimality of \(d\) makes the
underlying critical representation stable.
Conversely, a stable representation of dimension \(d\) and any
nonzero framing is \(\zeta\)-stable. Subobjects with a proper
nonzero underlying submodule have strictly negative
\(\theta\)-weight, whose sign is preserved. The subobject with
the entire underlying module and no source has weight
\(-\epsilon R\). A source-only subobject exists exactly for the
zero framing and then has positive weight. This proves the
description of the whole framed critical locus and its
nonemptiness.

The GIT map from \(X_{\mathrm{fr}}\) to the affine quotient of
the free-quiver representation space is projective
\cite[\S2]{King94}. Its invariant functions are generated by
traces of oriented cycles \cite{LBP90}.
The source belongs to no cycle, and every old cycle contains
a vertical arrow. Every nonconstant trace invariant thus has
positive cut weight. The cut action contracts the affine
quotient to zero. The valuative criterion for the projective
GIT map gives a limit at zero for every orbit in
\(X_{\mathrm{fr}}\), and its fixed locus is contained in the
projective zero fiber. The polarization is linearized.
Lemma \ref{ds:BB} applies, so the framed critical weight
polynomial is nonzero.

It remains to remove the frame. Let \(X_{\mathrm{st}}\) be the
smooth moduli of free-quiver \(\theta\)-stable representations
of dimension \(d\), with function \(f_{\mathrm{st}}=\Tr\mathcal W\).
The open part of \(X_{\mathrm{fr}}\) where the underlying free
representation is stable and the framing is nonzero is a
Brauer--Severi bundle
\[
 \pi:U_{\mathrm{fr}}\longrightarrow X_{\mathrm{st}},
 \qquad \pi^{-1}(x)\simeq\mathbb P^{R-1}.
\]
It contains the entire critical locus just described, and
\(f_{\mathrm{fr}}=f_{\mathrm{st}}\pi\) there. Smooth pullback
commutes with shifted vanishing cycles. The rational class
\(-c_1(\omega_\pi)/R\) restricts to the hyperplane class on
every fiber. Its powers give the rational projective-bundle
decomposition
\[
 R\pi_*\Q=\bigoplus_{j=0}^{R-1}\Q[-2j](-j).
\]
Proper base change and the support in \(U_{\mathrm{fr}}\) therefore
multiply the unframed critical weight polynomial by
\(1+t^2+\cdots+t^{2R-2}\) to give the framed one.
The unframed polynomial is consequently nonzero.
\end{proof}

\subsection{Critical wall crossing and the cluster diagram}

We now compare wall factors as elements of the completed charge
group. This will retain charges central in the smaller mutable
torus. Let
\[
 \chi(d,e)=\sum_{s\in W}d_se_s-
              \sum_{s\to t\in Q_1}d_se_t,\qquad
 \omega(d,e)=\chi(d,e)-\chi(e,d)=d^TBe.
\]
For compactly supported, virtually normalized vanishing cycles,
use the charge multiplication
\[
 x^d*x^e=\mathbb L^{\omega(d,e)/2}x^{d+e}.
\]
This is the opposite of the product in \cite[equation (48)]{DMe20}.
We therefore reverse the increasing slope order in its compactly
supported Harder--Narasimhan formula (70), obtaining decreasing
slopes \cite[Theorem 4.12]{DMe20}.
Weight realization sends \(\mathbb L^{1/2}\) to \(-t\).
Put \(q_0(d)=\chi(d,d)\pmod2\). Since
\[
 q_0(d+e)=q_0(d)+q_0(e)+\omega(d,e)\pmod2,
\]
the substitution \(x^d\mapsto(-1)^{q_0(d)}Z^d\) converts this
realization into
\begin{equation}
 Z^dZ^e=t^{\omega(d,e)}Z^{d+e}.                         \label{ds:critical-torus}
\end{equation}
Its positive rank-one factor is
\begin{equation}
 \mathbb E(t,Z)=
 \sum_{n\geq0}\frac{t^{n^2}Z^n}{[\GL_n]_{t^2}}
 =\exp\left(\sum_{n\geq1}
        \frac{(-1)^{n-1}Z^n}{n(t^n-t^{-n})}\right),       \label{ds:dilog}
\end{equation}
where
\([\GL_n]_{t^2}=\prod_{j=0}^{n-1}(t^{2n}-t^{2j})\)
and the \(n=0\) coefficient is one.

The embedding of \eqref{ds:critical-torus} into
\eqref{ds:torus} is exactly
\begin{equation}
 t=v^2,\qquad Z^d\longmapsto Y^d=X^{Pd},                \label{ds:DT-embedding}
\end{equation}
because \(\Lambda(Pd,Pe)=2d^TBe\).
For a positive-to-negative crossing of the initial \(s\)-wall,
the action for \(a_s\geq0\) is
\begin{equation}
 \Ad_{\mathbb E(t,Y^{e_s})}(X^a)
       =X^a\prod_{j=1}^{a_s}(1+t^{2j-1}Y^{e_s}).        \label{ds:initial-action}
\end{equation}
Indeed \(Y^{e_s}X^a=t^{2a_s}X^aY^{e_s}\), and division of
the exponential products in \eqref{ds:dilog} gives
\[
 \frac{\mathbb E(t,t^{2a_s}Y)}{\mathbb E(t,Y)}
 =\prod_{j=1}^{a_s}(1+t^{2j-1}Y).
\]
At \(v=1\) this is \(X^a(1+Y^{e_s})^{a_s}\).
Thus these are the quantum and classical cluster wall actions
for \(P\) with incoming direction \(Pe_s\).

\begin{proposition}\label{ds:critical-cluster}
For the finite quiver with potential \((Q,\mathcal W)\), the
actual critical semistable wall factors, with the normalization
above, coincide with the positive quantum cluster wall factors
in the full completed charge group.
\end{proposition}

\begin{proof}
The cohomological Harder--Narasimhan theorem
\cite[Theorem 4.12]{DMe20} applies to the trace of a polynomial
potential on the smooth stack of free-quiver representations,
at arbitrary stability. Its vanishing cycles are supported on
Jacobian representations. It gives a total element
\(G_{\mathrm{crit}}\) in the group completed by positive
dimension vectors and a canonical factorization
\[
 G_{\mathrm{crit}}
   =G_+(\theta)G_0(\theta)G_-(\theta).
\]
The middle factor is exactly the critical semistable series.
This canonical factorization defines the consistent critical
scattering diagram. For any bounded dimension vector only
finitely many degrees occur, so the statement is an identity
in the full completed group.

The finite adapted-word seed is injective reachable. Its
reddening gallery runs from the positive to the negative
chamber through finitely many reachable cluster chambers.
The categorical mutation equivalences at a generic facet,
\cite[Propositions 4.15--4.16 and Theorem 4.17]{Mou19},
identify its semistable category with the category of finite
vector spaces at a vertex of the mutated loopless quiver.
Consequently it is \(\add E\) for a rigid brick \(E\), with
\[
 \End_A(E)=\C,\qquad \Ext_A^1(E,E)=0.
\]
Its dimension vector \(d\) is the primitive positive normal
to that facet, because mutations of the charge lattice are
unimodular. The adjacency convention in that categorical
description is \(-B\); its direction map is
\((-B)^T=B\). It therefore gives these same facet hyperplanes
and directions, with the same covariant representations and
stability inequalities.

We compute the critical factor at this facet at every multiple
of \(d\). Near \(E\), the stable free-quiver quotient is smooth
of dimension
\[
 r=1-\chi(d,d).
\]
The tangent space of its critical scheme at \([E]\) is
\(\Ext_A^1(E,E)=0\), so the normal Hessian is nondegenerate.
The cut action preserves the unique critical point \([E]\).
Its integral tangent weights are paired by the weight-one
Hessian as \(w\) and \(1-w\). No integer equals \(1/2\).
Thus \(r\) is even and \(\chi(d,d)\) is odd.

For \(n\geq1\), the critical locus in the free semistable
representation space of dimension \(nd\) consists of the orbit
\[
 \mathcal O_n=G_{nd}/\GL_n,\qquad
 G_{nd}=\prod_s\GL_{nd_s}.
\]
Its tangent space equals the orbit tangent space, since
\(\Ext_A^1(E^n,E^n)=0\).
The orbit is a smooth subvariety of the critical scheme.
Its dimension is therefore both a lower bound for the local
dimension and the dimension of the Zariski tangent space.
Equality makes the critical local ring regular and reduced.
The normal Hessian has rank
\[
 r_n=(1-\chi(d,d))n^2.
\]
The holomorphic Morse--Bott calculation gives a Tate
contribution \(\mathbb L^{r_n/2}\), tensored with its orientation
sign local system. This local system is trivial: the function,
Hessian, and vanishing cycles are \(G_{nd}\)-equivariant, and
the stabilizer \(\Aut(E^n)=\GL_n\) is connected. Equivariant
rank-one sign local systems on this orbit factor through that
stabilizer's component group.

The virtual normalization of the smooth quotient stack is
\(\mathbb L^{\chi(d,d)n^2/2}\). The coefficient at \(nd\) is
therefore exactly
\[
 \frac{\mathbb L^{\chi(d,d)n^2/2}
             \mathbb L^{(1-\chi(d,d))n^2/2}}{[\GL_n]}
       =\frac{\mathbb L^{n^2/2}}{[\GL_n]}.
\]
Weight realization and the quadratic sign give
\[
 \frac{(-t)^{n^2}(-1)^{q_0(nd)}}{[\GL_n]_{t^2}}
        =\frac{t^{n^2}}{[\GL_n]_{t^2}},
\]
because \(q_0(d)=1\) and \(q_0(nd)\equiv n^2\pmod2\).
The entire semistable factor is thus
\(\mathbb E(t,Z^d)\), including every multiple of the primitive
charge.

At each crossing of the reddening gallery the actual factor
equals the cluster factor, with the inverse taken when the
crossing direction is reversed. Their ordered products along
the gallery are equal. Canonical factorization is unique:
in the first nonzero total degree, assign each charge to its
positive, zero, or negative \(\theta\)-factor; divide out
these terms and repeat in the next degree. This induction
works in every finite positive-degree quotient and then in
the completion. A consistent charge-valued diagram is
recovered by these factorizations of its total
positive-to-negative group element. Thus the equal total
elements give equal factors at every \(\theta\).
This comparison took place before passing to adjoint actions,
so it includes the central part of the charge group.
\end{proof}

\begin{corollary}\label{ds:full-wall-support}
An open subset of stability space containing no essential
classical cluster wall contains no nonzero semistable
\(A\)-module.
\end{corollary}

\begin{proof}
For one module, semistability is defined by the dimension
vector and its finitely many possible subdimension vectors.
Its wall is rational polyhedral. If it meets the given open
set, a rational point on that wall lies in the open set.
Choose a minimal nonzero semistable dimension there.
Proposition \ref{ds:wall-visible-geometric} gives a nonzero
critical weight polynomial in that degree. The stable
representation stack is a \(\C^\times\)-gerbe over its
coarse moduli, so its rational weight realization differs
by the nonzero factor \((t^2-1)^{-1}\) and the invertible
virtual monomial. There are no smaller nonzero semistable
degrees, so the semistable series is nontrivial. The same is
true of the quantum cluster factor
by Proposition \ref{ds:critical-cluster}.

A stable module remains stable in a relatively open subset
of its dimension hyperplane: its finitely many proper
subdimension inequalities are strict. We may therefore
choose a nearby generic point of this hyperplane within the
given open set and away from the finitely many other walls
of any fixed degree truncation detecting our factor.
Quantum cluster wall positivity
\cite[Theorems 2.15 and 2.19]{DM21} writes the nonzero
normalized wall data as positive Laurent polynomials of
fixed parity. Such a polynomial has positive value at one.
Thus this factor has nontrivial classical action. The
extended realization is faithful on charges, since
\(\Lambda(Pd,e_s)=2d_s\) and \(d\ne0\).
We have obtained an essential classical cluster wall in
the open set, a contradiction.
\end{proof}

\subsection{A strict support inequality gives a silting cone}

Let \(J:\R^W\to\R^{\widetilde W}\) be the coordinate inclusion,
and use for valuations the rational skew form
\begin{equation}
 \Lambda_{\mathrm{val}}=-\tfrac12\Lambda,\qquad
 \Lambda_{\mathrm{val}}P=J,\qquad
 P^T\Lambda_{\mathrm{val}}=-J^T.                        \label{ds:valuation-form}
\end{equation}
This is a rational \(\Lambda\)-structure for the seed datum
\((P,J)\) of \cite[\S5.1]{CMMM26}.
The valuation of the monomial \(X^{a+Pe}\) at
\(\Lambda_{\mathrm{val}}p\) is
\begin{equation}
 (a+Pe)^T\Lambda_{\mathrm{val}}p
      =a^T\Lambda_{\mathrm{val}}p-e\cdot p|_W.           \label{ds:valuation}
\end{equation}

\begin{lemma}\label{ds:open-wedge}
Suppose a classical theta function \(\vartheta_a\) is a
Laurent polynomial and each nonleading exponent \(a+Pe\)
in it satisfies \(a|_W\cdot e<0\). Then there is an open
convex neighborhood \(U\) of \(a\) such that
\[
 U\cap\{a+b:b|_W\in\R_{>0}^W\}
\]
is disjoint from the closure of the semistable walls of \(A\).
\end{lemma}

\begin{proof}
There are finitely many nonleading exponents. Choose \(U\)
small and convex so that \(p|_W\cdot e<0\) for all of them
and every \(p\in U\). Equation \eqref{ds:valuation} makes
the leading exponent the unique minimizer of the initial
theta expansion for each such valuation.
By \cite[Lemma 5.17]{CMMM26}, its minimum equals the
minimum over broken lines with label \(a\) and any generic
endpoint \(p\in U\). The straight broken line exists and
has final exponent \(a\); it attains that minimum.
Theorem 3.5 and Lemma 5.14 of that paper make this straight
line \(\Lambda_{\mathrm{val}}^T\)-taut. Lemma 5.12 requires
such a line to take its largest possible bend at every
nontrivial negative-to-positive wall crossing.

Suppose an essential conical wall meets the displayed
open wedge. Choose a relative interior point
\(r=a+b\) in that intersection, with \(b|_W>0\), and
let \(d\in\N^W\setminus\{0\}\) be its positive normal.
Then
\[
 a|_W\cdot d=-b|_W\cdot d<0.
\]
Take \(s>1\) sufficiently close to one that \(p=a+sb\)
still lies in \(U\). The reverse straight ray
\[
 p+ta,\qquad t\geq0,
\]
meets the same conical wall at
\(t=s-1\), where \(p+(s-1)a=sr\).
Its forward traversal is from the negative side to the
positive side. A small generic perturbation retains this
transverse crossing and the endpoint in \(U\).
The line has no bend, whereas maximal bending at a
nontrivial crossing with \(a|_W\cdot d\ne0\) is nonzero.
This contradicts tautness.

The wedge therefore contains no essential cluster wall.
Corollary \ref{ds:full-wall-support} excludes all semistable
wall points. Since the wedge is open, it is disjoint from
the closure of their union as well.
\end{proof}

\begin{theorem}\label{ds:real-rigid}
Let \(L(m)\in\cC_\ell^{\leq\xi}\) be real, and let \(g\) be
its mutable degree in \eqref{ds:degree}. There is a unique
rigid object \(M\in\mathcal C_A\) with
\[
 g_{\mathrm{DS}}(M)=g.
\]
Its associated module is the exact generic kernel:
\[
 \Hom_{\mathcal C_A}(T,M)\simeq K(m).
\]
\end{theorem}

\begin{proof}
By Proposition \ref{ds:strict-support} and Corollary
\ref{ds:real-theta}, the theta function
\(\vartheta_{\widetilde g}\) has the strict support
property of Lemma \ref{ds:open-wedge}.
Project the resulting open convex wedge to mutable
stability space. The projection is open and convex,
avoids the closure of all semistable walls, and has \(g\)
in its closure.

Asai's chamber theorem \cite[Theorem 3.17]{Asai20}
identifies the connected components of this complement
with the open cones
\[
 \left\{\sum_j c_j[U_j]:c_j>0\right\},
\]
where \(U=\bigoplus_jU_j\) ranges over basic two-term
silting complexes. The connected projected wedge lies
in one such cone. Hence \(g\) is a nonnegative real
combination of the \([U_j]\).
These classes form a basis of the integral Grothendieck
group \cite[Proposition 1.6 and Theorem 5.1]{AIR14}.
Its coefficients are therefore nonnegative integers.
The corresponding direct sum of the \(U_j\) is a
two-term presilting complex of class \(g\).

Write its minimal differential as
\(f:P^-\to P^+\), in degrees \(-1,0\).
The two terms have no common indecomposable projective.
Indeed, if they shared \(P_s\), the map with an identity
component on this summand would be nonzero modulo
the radical in \(\Hom_A(P^-,P^+)\). Since \(f\) is minimal,
every map \(af-fb\) is radical. That component would
survive in
\[
 \Hom_{K^b(\operatorname{proj}A)}(f,f[1])
 =\Hom_A(P^-,P^+)/
        \{af-fb:a\in\End(P^+),\,b\in\End(P^-)\},
\]
contrary to presilting. Thus
\[
 P^-=\bigoplus_sP_s^{[-g_s]_+},\qquad
 P^+=\bigoplus_sP_s^{[g_s]_+}.
\]

The same quotient is the tangent cokernel of the
change-of-basis orbit of \(f\). It vanishes, so the orbit
is open in the affine space \(\Hom_A(P^-,P^+)\).
That space is irreducible and hence has a unique open orbit.
Write \(D=\Hom_\C(-,\C)\) for linear duality. The Nakayama equivalence
\(\nu_A=D\Hom_A(-,A)\) identifies this Hom space and
its automorphism action with those for the injectives.
Therefore \(\nu_A(f)\) is a general map in
\eqref{ds:generic-kernel}.

Lift \(f\) to \(\add T\) and complete it to a triangle
\[
 T^-\xrightarrow{f}T^+\longrightarrow X
                 \longrightarrow T^-[1].
\]
The two-term presilting--rigid correspondence
\cite[Proposition 4.6 and Theorem 4.7]{AIR14} makes
\(X\) rigid. Set \(M=X[1]\).
The rotated triangle is
\[
 M\longrightarrow T^-[2]\xrightarrow{f[2]}T^+[2]
                 \longrightarrow M[1].
\]
On \(\add T\), the functor \(\Hom(T,-[2])\) is the
Nakayama functor, by the \(2\)-Calabi--Yau property.
Moreover \(\Hom(T,T^+[1])=0\).
The long exact sequence thus identifies
\[
 \Hom(T,M)
 =\ker\bigl(\nu_A\Hom(T,T^-)\longrightarrow
            \nu_A\Hom(T,T^+)\bigr)=K(m).
\]
The presentation triangle gives
\(\ind_T(M[-1])=[T^+]-[T^-]=g\).
Finally, the index determines a rigid object up to
isomorphism \cite[\S2.3]{DK08}, applied to \(M[-1]\).
\end{proof}

The generic kernel here is itself rigid as a module.
To see this directly, put \(u=\nu_A(f):J^0\to J^1\)
and \(K=\ker u\). The orbit tangent calculation gives
\(\Hom(J^0,J^1)=\{au-ub\}\).
Every \(h:K\to J^1\) extends to \(J^0\), since \(J^1\)
is injective, and restricting \(au-ub\) to \(K\) gives
\(h=-ub|_K\). Thus
\(\Hom(K,J^0)\to\Hom(K,J^1)\) is surjective.
The kernel of the next differential in an injective
resolution is a subspace of \(\Hom(K,J^1)\), so the
first self-extension group vanishes.

\subsection{The frozen normalization}

\begin{lemma}\label{ds:frozen}
For each mutable integral vector \(g\in\Z^W\), there is
exactly one dominant monomial \(m\) in the finite window
such that \(L(m)\) has no frozen simple tensor factor and
has mutable degree \(g\). Explicitly, number a column
from bottom to top by \(j=0,\ldots,\ell\), put
\[
 s_{i,0}=0,\qquad s_{i,j}=\sum_{k=1}^jg_{i,k},
 \qquad
 u_{i,j}=s_{i,j}-\min_{0\leq k\leq\ell}s_{i,k}.
                                                        \label{ds:min-normalization}
\]
Then \(m=\prod_{i,j}Y_{i,\xi_i-2\ell+2j}^{u_{i,j}}\).
\end{lemma}

\begin{proof}
The equations \(u_{i,j}-u_{i,j-1}=g_{i,j}\) have all
solutions \(u_{i,j}=c_i+s_{i,j}\).
Dominance is the inequality
\(c_i\geq-\min_js_{i,j}\). Increasing \(c_i\) by one
multiplies \(m\) by the full-column monomial
\(f_i=z_{i,\xi_i-2\ell}\).

Normalized multiplication by a frozen variable preserves
the common triangular basis. Indeed its pairing with
every correction \(Pe\) is zero, so its multiplication
has one constant phase on a pointed element. Removing
that leading phase makes the product bar invariant.
Its injective-standard expansion is the translation of
\eqref{ds:triangular}, with the same negative-degree
coefficients. Uniqueness of the bar-invariant triangular
element identifies it with the basis element of the
translated degree. Under the actual-simple identification,
specialization at one gives
\[
 L(f_i)\otimes L(m')=L(f_im')
\]
for every dominant \(m'\) in the same window.
Conversely, such an actual tensor factor multiplies
highest monomials by \(f_i\).
Thus it occurs precisely when every \(u_{i,j}\) in that
column is positive. The absence of this factor is
\(\min_ju_{i,j}=0\), which is exactly
\eqref{ds:min-normalization}.
\end{proof}

Theorem \ref{ds:real-rigid} and Lemma \ref{ds:frozen}
give an injection from the real simples without frozen
factors to all rigid objects of \(\mathcal C_A\).
The shift in \eqref{ds:object-degree} retains the
decoration: degree \(e_s\) gives \(T_s[1]\), even though
its module in \eqref{ds:generic-kernel} is zero.
The converse construction and the character formula
are proved in the next section.

\section{Rigid operators and the original finite category}\label{op:section}

Throughout Sections~\ref{op:section}--\ref{geo:factor-section}, the Dynkin
diagram is of type ADE. Choose an orientation $Q$ and write $\overline Q$
for its doubled quiver, with reverse arrow $h^*$ for $h\in Q_1$.
Let $e_i$ be the vertex idempotents and let
$\Pi=\C\overline Q/(\sum_{h\in Q_1}(hh^*-h^*h))$ be the
preprojective algebra. Give every doubled arrow degree $-1$, and put
\[
 B=\Pi[u],\qquad \deg u=2.
\]
The variable $u$ is central. All module maps and extension groups in these
sections preserve the displayed grading unless a superscript specifies
another degree. Write $Q_i=\Pi e_i$ and $J_i=D(e_i\Pi)$, where
$D=\Hom_\C(-,\C)$; the generator of $Q_i$ and the socle of $J_i$ have
degree zero. The shift $\langle s\rangle$ raises degrees by $s$.
A finite-dimensional graded $B$-module whose restriction to $\Pi$ is
projective is a pair $(P,U)$, where $P$ is graded projective over $\Pi$
and $U\in\Hom_\Pi^2(P,P)$.

\subsection{An exact category of operators}

Fix a height function $b=(b_i)$, so $|b_i-b_j|=1$ on each edge,
and an integer $\ell\geq0$. Set
\[
 a_i=b_i-2\ell,\qquad
 \Omega=\{(i,b_i-2k):i\in I,\ 0\leq k\leq\ell\}.
\]
Let $\mathcal E_\Omega$ be the full subcategory of finite-dimensional
graded $B$-modules whose restrictions to $\Pi$ are projective and whose
graded $\Pi$-tops are supported on $\Omega$. Its conflations are short
exact sequences of graded $B$-modules with terms in this subcategory.
Every such sequence splits over $\Pi$. Conversely, an extension of two
objects has a graded $\Pi$-splitting, so its top is the direct sum of the
two endpoint tops. Consequently $\mathcal E_\Omega$ is extension closed
and
\begin{equation}\label{op:ext-one}
 \Ext^1_{\mathcal E_\Omega}(M,N)=\Ext_B^{1,0}(M,N).
\end{equation}

A nonzero map $Q_i\langle s\rangle\to Q_j\langle t\rangle$ is represented
by a path of length $t-s$, and therefore requires
$t-s\geq\operatorname{dist}(i,j)$, where $\operatorname{dist}$ is
graph distance. The height inequality
$|b_i-b_j|\leq\operatorname{dist}(i,j)$ gives, on the chosen parity lattice,
\begin{equation}\label{op:boundaries}
 \Hom_\Pi^0(Q_i\langle s\rangle,M)=0\quad(s>b_i),\qquad
 \Hom_\Pi^0(M,Q_i\langle t\rangle)=0\quad(t<a_i)
\end{equation}
for $M\in\mathcal E_\Omega$. For the first equality, a component into a
summand $Q_j\langle t\rangle$ of $M$ would satisfy
$t-s\leq b_j-b_i-2<\operatorname{dist}(i,j)$. For the second, a component
from $Q_j\langle s\rangle$ would satisfy
$t-s\leq a_i-a_j-2<\operatorname{dist}(i,j)$.

For $(i,s)\in\Omega$ define
\begin{align*}
 P_i(s)&=\bigoplus_{r=0}^{(b_i-s)/2}Q_i\langle s+2r\rangle,\\
 I_i(s)&=\bigoplus_{r=0}^{(s-a_i)/2}Q_i\langle s-2r\rangle.
\end{align*}
In each expression $u$ is the identity from a summand to the summand two
degrees higher, and is zero on the highest summand. Evaluation on the
first summand in $P_i(s)$ and projection onto the highest summand in
$I_i(s)$ give
\begin{equation}\label{op:representing}
 \Hom_B^0(P_i(s),M)=\Hom_\Pi^0(Q_i\langle s\rangle,M),\qquad
 \Hom_B^0(M,I_i(s))=\Hom_\Pi^0(M,Q_i\langle s\rangle).
\end{equation}
Indeed, a map in the first right-hand side extends uniquely by successive
applications of $U_M$; its last required vanishing is
\eqref{op:boundaries}. For a map $c:M\to Q_i\langle s\rangle$, the
component of the second extension in $Q_i\langle s-2r\rangle$ is
$cU_M^r$, with its prescribed shift. Its last boundary condition is the
second equality in \eqref{op:boundaries}. Both right-hand functors are
exact on $\Pi$-split sequences. Thus $P_i(s)$ is projective and $I_i(s)$
is injective in $\mathcal E_\Omega$.

Choose a decomposition of $M|_\Pi$ into shifted $Q_i$'s. Extending its
inclusions by the first equality in \eqref{op:representing} produces an
epimorphism from a sum of $P_i(s)$'s to $M$. Its underlying $\Pi$-map
has a section supplied by the initial summands, so its kernel belongs
to $\mathcal E_\Omega$. Extending the projections of the decomposition
by the second equality produces an admissible monomorphism from $M$
to a sum of $I_i(s)$'s. Its underlying $\Pi$-map has a retraction, so its
cokernel also belongs to $\mathcal E_\Omega$. There are enough
projectives and injectives.

An endomorphism of either interval acts by a single scalar on its
$\Pi$-top: the top is a one-dimensional chain at one color. The kernel
of this scalar map consists of endomorphisms with image in the
$\Pi$-radical; it is nilpotent. Hence each interval has local
endomorphism ring and is indecomposable. Every projective or injective
is a summand of the respective displayed sums. Comparison of their tops
then identifies all projective-injectives:
\begin{equation}\label{op:full-interval}
 F_i=P_i(a_i)=I_i(b_i).
\end{equation}

\begin{lemma}\label{op:relative-resolution}
For a graded $B$-module $(P,U)$ with $P$ projective over $\Pi$, the sequence
\[
 0\longrightarrow (B\otimes_\Pi P)\langle2\rangle
 \xrightarrow{\ u\otimes1-1\otimes U\ }
 B\otimes_\Pi P\longrightarrow (P,U)\longrightarrow0
\]
is a projective resolution in the graded module category. In particular
$\Ext_B^{j,0}((P,U),N)=0$ for $j\geq2$, and
\begin{equation}\label{op:orbit-ext}
 \Ext_B^{1,0}((P,U),(P,U))
 =\coker\bigl(\End_\Pi^0(P)\xrightarrow{H\mapsto HU-UH}
                   \Hom_\Pi^2(P,P)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The last map sends $u^r\otimes x$ to $U^rx$. If a nonzero polynomial
$\sum_{r=0}^d u^r\otimes x_r$ has $x_d\ne0$, its image under the first
map has highest coefficient $x_d$ in degree $d+1$; the first map is
injective. Modulo its image, $u^r\otimes x=1\otimes U^rx$, so the kernel
of the last map equals that image. Induction from a projective
$\Pi$-module gives a projective $B$-module. Applying graded Hom proves
the assertions, including the stated differential.
\end{proof}

The category $\mathcal E_\Omega$ is hereditary as an exact category.
To check this inside the category, represent a two-fold extension by
\[
 0\to N\to E_1\to H\to0,\qquad
 0\to H\to E_2\to M\to0.
\]
The ambient vanishing in Lemma~\ref{op:relative-resolution} lifts the
first class to an extension of $E_2$ by $N$. That extension is
$\Pi$-split, and its top remains in $\Omega$; it is therefore a
conflation in $\mathcal E_\Omega$. The lift trivializes the two-fold
Yoneda class there. Moreover, the terminal segment of a full interval
gives a conflation
\begin{equation}\label{op:dominant-dimension}
 0\longrightarrow P_i(s)\longrightarrow F_i
       \longrightarrow I_i(s-2)\longrightarrow0,
\end{equation}
where the last term is zero for $s=a_i$. Thus every projective embeds
in a projective-injective. For $s<b_i$, the same sequence with index
$s+2$ expresses $I_i(s)$ as a quotient of $F_i$ with projective
kernel; $I_i(b_i)=F_i$. Thus every injective is a quotient of a
projective-injective. These properties make $\mathcal E_\Omega$
a Hom-finite, Krull--Schmidt, algebraic $0$-Auslander exact category
in the sense of \cite[Definition~3.7]{GNP23}.

\subsection{The finite Jacobian and all rigid lifts}

Let $C$ be the graded cover of $B$, with vertices $(i,k)$ corresponding
to degrees $b_i-2k$. A doubled $\Pi$-arrow keeps $k$ fixed or raises it
by one; a $u$-arrow lowers $k$ by one. Let $C_+$ be the support quotient
on $k\geq0$. A path starting at level $k$ which visits a negative level
contains at least $k+1$ copies of $u$. Since $u$ is central, these can
be commuted to the beginning. Conversely, a term divisible by
$u^{k+1}$ factors through a negative level when those copies are put
first. Hence the projective at $(i,k)$ in $C_+$ is
\[
 (Be_i)\langle b_i-2k\rangle/
 u^{k+1}(Be_i)\langle b_i-2k\rangle=P_i(b_i-2k).
\]
Write $e_\Omega$ for the sum of the idempotents at $0\leq k\leq\ell$
and $e_{\ell}$ for the sum at $k=\ell$. With left-projective conventions,
\[
 \End_{\mathcal E_\Omega}\Bigl(\bigoplus_{(i,s)\in\Omega}P_i(s)\Bigr)^{\rm op}
       =e_\Omega C_+e_\Omega.
\]
A path between vertices at $0\leq k<\ell$ which reaches a level
$k\geq\ell$ first meets level $\ell$. Thus
\begin{equation}\label{op:jacobian-quotient}
 (e_\Omega C_+e_\Omega)/(e_\ell)
       =C\big|_{0\leq k<\ell}=:\Lambda_\Omega.
\end{equation}
Here the restriction denotes the quotient by the complementary
idempotents. Fujita--Murakami identify $C$ with the Hernandez--Leclerc
Jacobian cover; their height automorphism adjusts the signs of the
potential \cite[Remark~4.3 and Propositions~4.4 and~4.6]{FM22}.
It fixes vertices and rescales arrows, so it preserves these support
quotients. Therefore
$\Lambda_\Omega$ is the finite mutable Jacobian algebra of the original
Hernandez--Leclerc strip after the relabeling below.

Chen's algebraic $0$-Auslander quotient theorem gives an equivalence
of extriangulated categories
\begin{equation}\label{op:chen}
 \Phi:\mathcal E_\Omega/[\mathrm{inj}\to\mathrm{proj}]
       \xrightarrow{\ \sim\ }
       K^{[-1,0]}(\operatorname{proj}\Lambda_\Omega)
\end{equation}
\cite[Theorem~5.7]{Chen24}. The ideal is generated by maps from
injectives to projectives. The construction of this quotient retains
the extension bifunctor \cite[Section~2.2 and Theorem~2.8]{FGPPP24}.
Together with \eqref{op:ext-one}, this yields
\begin{equation}\label{op:unchanged-ext}
 \Ext_B^{1,0}(M,N)
       \simeq\Hom_{K^b(\operatorname{proj}\Lambda_\Omega)}
                    (\Phi M,\Phi N[1]).
\end{equation}
All hypotheses of the theorem hold by the explicit projectives,
injectives, heredity, and \eqref{op:dominant-dimension}; algebraicity
holds because $\mathcal E_\Omega$ is an exact category of modules.

If an identity belongs to the quotient ideal, it factors through a
finite sum of injectives and also through a finite sum of projectives.
Its object is a direct summand of both sums, hence is projective-injective.
For any other indecomposable, the ideal in its local endomorphism ring
is proper and lies in the radical. An isomorphism between two such
objects in the quotient lifts to maps whose composites are units;
these maps give an isomorphism already in $\mathcal E_\Omega$.
Consequently \eqref{op:chen} kills exactly the $F_i$'s and induces a
bijection on all remaining indecomposables. Equation
\eqref{op:unchanged-ext} preserves and reflects rigidity.

The standard correspondence between rigid objects of the Amiot category
and two-term presilting complexes
\cite[Proposition~4.6 and Theorem~4.7]{AIR14} is taken with the convention
$g(X)=\operatorname{ind}_T(X[-1])$ used in \cite{DS26} and
Section~\ref{ds:section}. It includes shifted projective summands.
Thus the density of \eqref{op:chen} lifts every rigid object, with its
decoration, to a rigid object of $\mathcal E_\Omega$.

For the original dominant monomial write
\begin{equation}\label{op:dominant-data}
 m=\prod_{i\in I}\prod_{k=0}^{\ell}Y_{i,\xi_i-2k}^{w_{i,k}},
 \qquad
 P_w=\bigoplus_{i,k}J_i\langle\xi_i-2k+2\rangle^{w_{i,k}}.
\end{equation}
Let $h$ be the Coxeter number and let $i\mapsto i^*$ be the Nakayama
permutation. The graded Frobenius identity is
\begin{equation}\label{op:frobenius}
 J_i\simeq Q_{i^*}\langle h-2\rangle
 \qquad\text{\cite[Corollary~3.4(1)]{FM22}}.
\end{equation}
Hence the summand at $(i,k)$ in \eqref{op:dominant-data} has top at
$(i^*,\xi_i+h-2k)$. Choose $b_{i^*}=\xi_i+h$. This is a height
function, and the map $(i,r)\mapsto(i^*,r+h)$ identifies its strip
with the original one. Its parity is correct: the nonzero socle path
from $i$ to $i^*$ has length $h-2$. We use this relabeling when
comparing \eqref{op:jacobian-quotient} with the original seed.

The construction of \eqref{op:chen} fixes the projective coordinates:
\[
 \Phi(P_{i^*}(b_{i^*}-2p))=\Lambda_\Omega e_{(i,p)}[0]
 \quad(0\leq p<\ell),\qquad
 \Phi(F_{i^*})=0.
\]
If this two-term complex represents $X$ in the fundamental domain of
the Amiot category, then $M=X[1]$ has
$g_{\rm DS}(M)=\operatorname{ind}_T X$.
The interval $P_{i^*}(b_{i^*}-2p)$ has one copy of the projective top
at each level $0\leq k\leq p$. Heredity and enough projectives give
every operator a projective resolution of length at most one.
Taking its $\Pi$-top is additive on conflations, since these split
over $\Pi$. The interval-top vectors form a triangular integral
basis. Thus, if $c_{i,p}$ are its projective Grothendieck coordinates,
\begin{equation}\label{op:column-differences}
 w_{i,k}=\sum_{p\geq k}c_{i,p},\qquad
 c_{i,k}=w_{i,k}-w_{i,k+1},\qquad w_{i,\ell+1}=0.
\end{equation}
Quotienting by the full interval removes the coordinate $k=\ell$.
The remaining differences are precisely the original mutable
Kirillov--Reshetikhin coordinates.

\begin{proposition}\label{op:normalized-lift}
Every rigid object of the original finite category has a unique rigid
operator lift without full-interval summands. Its dominant vector in
\eqref{op:dominant-data} is characterized by the given mutable
differences and
\begin{equation}\label{op:column-minimum}
 w_{i,k}\geq0,\qquad \min_{0\leq k\leq\ell}w_{i,k}=0
                  \quad(i\in I).
\end{equation}
Indecomposability is preserved by this lift.
\end{proposition}

\begin{proof}
Fix the graded projective module $P_w$. Its graded automorphism group
acts by conjugation on $\Hom_\Pi^2(P_w,P_w)$. Lemma~\ref{op:relative-resolution}
identifies the normal space to its orbit with $\Ext_B^{1,0}(K,K)$.
A rigid operator therefore has an open orbit, and an irreducible affine
space has at most one open orbit.

On the $\Pi$-top, $U$ induces, for each color, a chain
\[
 W_{i,\ell}\longrightarrow W_{i,\ell-1}\longrightarrow\cdots
             \longrightarrow W_{i,0},\qquad \dim W_{i,k}=w_{i,k}.
\]
The matrices of these arrows are independent linear coordinates in the
operator space: any prescribed matrix lifts by scalar identity maps
between adjacent shifts of $Q_{i^*}$. Put $d_i=\min_k w_{i,k}$.
The condition that the entire composition have rank $d_i$ is a nonempty
invariant open condition. Nonemptiness follows by choosing a common
$d_i$-dimensional subspace at every level and making the successive
maps identity on it. The open orbit of a rigid operator lies in this
locus.

Choose $d_i$ bottom vectors on which the entire composition is
injective. Formula~\eqref{op:representing} gives a $B$-map
$f:\bigoplus_iF_{i^*}^{d_i}\to K$ whose map on $\Pi$-tops is injective
at every level. Choose a left inverse on these tops. Since $K|_\Pi$ is
projective, it lifts to a $\Pi$-map $H:K\to\bigoplus_iF_{i^*}^{d_i}$.
The map $Hf$ is the identity modulo the radical, and is invertible.
Replacing $H$ by $(Hf)^{-1}H$ gives a $\Pi$-retraction. Thus $f$ is an
inflation in $\mathcal E_\Omega$. Injectivity of the $F_{i^*}$'s splits
it over $B$:
\[
 K\simeq\bigoplus_iF_{i^*}^{d_i}\oplus K_0.
\]
No larger full-interval multiplicity is possible, since each copy
contributes one at every level. Its multiplicity is therefore exactly
$\min_k w_{i,k}$.

Density and \eqref{op:unchanged-ext} first give a rigid lift of any
rigid object. Remove the full intervals. The resulting vector satisfies
\eqref{op:column-minimum}. For each color, successive differences
determine all $w_{i,k}$ up to addition of a constant; their minimum
determines that constant. Thus the vector is unique. For that vector
the rigid operator is unique by the open-orbit argument. The
indecomposable statement follows from the preceding analysis of the
quotient ideal.
\end{proof}

In the common triangular basis, multiplication by a frozen basis
element preserves the actual simple basis, as established in
Section~\ref{ds:section}. The full-column monomial
$\prod_{k=0}^{\ell}Y_{i,\xi_i-2k}$ therefore divides an actual simple
as a frozen tensor factor exactly when every $w_{i,k}$ is positive.
Consequently \eqref{op:column-minimum} is also the frozen-free
normalization on the representation side.

\subsection{The full generic injective kernel}

From now on write $w_{i,r}$ for the multiplicity of $Y_{i,r}$ in $m$,
and extend $w$ by zero at every other degree. Define
\begin{equation}\label{op:full-g}
 g^{\rm full}_{i,s}=w_{i,s}-w_{i,s-2}\qquad(i\in I,\ s\in\Z).
\end{equation}
In particular
$g^{\rm full}_{i,\xi_i+2}=-w_{i,\xi_i}$. Its restriction to the mutable
vertices is the finite degree vector in \eqref{op:column-differences}.
We retain the full vector in all ambient Hom and Ext pairings.

Let
\[
 \mathbb I(i,s)=D(e_iB)\langle s\rangle
       =\bigoplus_{n\geq0}J_i\langle s-2n\rangle.
\]
This is an injective object of the locally finite graded module
category, since
$\Hom_B^0(N,\mathbb I(i,s))\simeq D N_{i,s}$.
For $P=P_w$ put
\[
 C(P)=\bigoplus_{n\geq0}P\langle-2n\rangle,
\]
with $u$ the left shift $S$. The homogeneous map $U$ commutes with $S$.
Finite dimensionality and its positive degree make $U$ nilpotent.
There is an exact sequence
\begin{equation}\label{op:cofree}
 0\longrightarrow K=(P,U)
 \xrightarrow{\ \eta\ } C(P)
 \xrightarrow{\ S-U\ } C(P)\langle-2\rangle\longrightarrow0,
 \qquad \eta(x)=(x,Ux,U^2x,\ldots).
\end{equation}
For the kernel, the equations $x_{n+1}=Ux_n$ give precisely $\eta(P)$.
For surjectivity, given a finitely supported sequence $y$, set
$x_0=0$ and $x_{n+1}=y_n+Ux_n$. This sequence is eventually zero by
nilpotence of $U$ and maps to $y$.
The injective terms in \eqref{op:cofree} are
\[
 I^0=\bigoplus_{i,r}\mathbb I(i,r+2)^{w_{i,r}},\qquad
 I^1=\bigoplus_{i,r}\mathbb I(i,r)^{w_{i,r}}.
\]
In particular $K$ has injective dimension at most one. The relevant
Hom spaces between these terms are finite-dimensional: each is dual
to a fixed homogeneous component of $B$, and the degrees in $\Pi$
are bounded.
Write $[z]_+=\max(z,0)$.

\begin{proposition}\label{op:generic-and-strict}
If $K=(P_w,U)$ is rigid, it is the kernel of a surjective generic map
\begin{equation}\label{op:reduced-copresentation}
 f:I_-=\bigoplus_{i,s}\mathbb I(i,s)^{[-g^{\rm full}_{i,s}]_+}
       \longrightarrow
       I_+=\bigoplus_{i,s}\mathbb I(i,s)^{[g^{\rm full}_{i,s}]_+}.
\end{equation}
For every finite-dimensional graded $B$-module $M$,
\begin{equation}\label{op:euler-pairing}
 g^{\rm full}\cdot\dim M
       =\dim\Ext_B^{1,0}(M,K)-\dim\Hom_B^0(M,K).
\end{equation}
For every nonzero submodule $N\subset K$,
\begin{equation}\label{op:strict-support}
 \Ext_B^{1,0}(N,K)=0,\qquad
 g^{\rm full}\cdot\dim N=-\dim\Hom_B^0(N,K)<0.
\end{equation}
\end{proposition}

\begin{proof}
First take the map $f_0:I^0\to I^1$ of \eqref{op:cofree}. For any
$h:I^0\to I^1$, the restriction $h\eta$ lifts through $f_0$ because
$\Ext_B^{1,0}(K,K)=0$: write $h\eta=f_0\beta$. Injectivity of $I^0$
extends $\beta:K\to I^0$ to $b:I^0\to I^0$. Then $h-f_0b$ vanishes
on $K$ and factors through the surjection $f_0$, say $h-f_0b=af_0$.
Thus
\[
 \Hom_B^0(I^0,I^1)
 =\End_B^0(I^1)f_0+f_0\End_B^0(I^0).
\]
This is the surjectivity of the differential of the change-of-basis
action. The orbit of $f_0$ in its finite-dimensional affine Hom space
is open.

Modulo the categorical radical of the finite additive category of the
injectives occurring here, a map consists of an ordinary matrix for
each common indecomposable type. The locus where all these matrices
have maximal possible rank is a nonempty invariant open subset.
The open orbit of $f_0$ meets it. An invertible matrix pivot in such a
block is an isomorphism of injectives; elementary row and column
operations split it off as an identity summand. Iterating removes all
common indecomposables. The remaining multiplicities are the negative
and positive parts of the difference $[I^1]-[I^0]$, which is
\eqref{op:full-g}.
The reduced map is surjective, has kernel $K$, and
has an open orbit by the same lifting argument. This proves
\eqref{op:reduced-copresentation}.

Applying $\Hom_B^0(M,-)$ to that injective resolution and using dual
evaluation gives \eqref{op:euler-pairing}. For $N\subset K$, any map
$\alpha:N\to I_+$ extends to $h:I_-\to I_+$ by injectivity of $I_+$.
The orbit calculation writes $h=af+fb$. Since $f|_N=0$,
$\alpha=f(b|_N)$. Hence $\Hom_B^0(N,I_-)\to\Hom_B^0(N,I_+)$ is
surjective and $\Ext_B^{1,0}(N,K)=0$. The inclusion $N\hookrightarrow K$
is a nonzero element of $\Hom_B^0(N,K)$ when $N\ne0$, proving the
strict inequality.
\end{proof}

\begin{lemma}\label{op:window-restriction}
For a finite set $S$ of spectral vertices, let $B_S$ be the quotient
of the graded cover by the idempotents outside $S$, and let $\Gamma_SN$
be the largest submodule of $N$ supported on $S$. Then $\Gamma_S$ is left
exact and
\[
 \Gamma_S\mathbb I(i,s)=
 \begin{cases}
  \mathbb I_S(i,s),&(i,s)\in S,\\
  0,&(i,s)\notin S,
 \end{cases}
\]
where $\mathbb I_S(i,s)$ is the injective of the finite support quotient.
Restriction induces a surjection
\begin{equation}\label{op:hom-restriction}
 \Hom_B^0(I_-,I_+)\longrightarrow
 \Hom_{B_S}(\Gamma_S I_-,\Gamma_S I_+).
\end{equation}
The kernel of a generic map on the right is $\Gamma_SK$.
\end{lemma}

\begin{proof}
The inclusion of modules supported on $S$ into ambient modules is
exact, and $\Gamma_S$ is its right adjoint. Thus it is left exact and
sends injectives to injectives. The dual evaluation formula identifies
the stated injectives when $(i,s)\in S$ and gives zero otherwise.
For a map on the right of \eqref{op:hom-restriction}, compose with
$\Gamma_SI_+\hookrightarrow I_+$ and extend from
$\Gamma_SI_-\subset I_-$ using injectivity of $I_+$. Restricting the
extension gives the original map, proving surjectivity.

Restriction of automorphisms is an automorphism, so the image of the
ambient open orbit lies in one finite-window orbit. A surjective
linear map is open; this image contains an open subset of the finite
Hom space. Its orbit is therefore open. Left exactness gives
$\ker(\Gamma_Sf)=\Gamma_S\ker f=\Gamma_SK$, as asserted.
\end{proof}

One may choose an enlarged Hernandez--Leclerc strip containing the
finite support of $K$ and the socle vertices of both terms in
\eqref{op:reduced-copresentation}. In that strip $\Gamma_SK=K$, the
finite mutable degree is $g^{\rm full}$, and the generic kernel is
exactly $K$. The same strip works for every direct sum $K^{\oplus r}$,
since its support and its injective socle vertices do not change.

\section{Framing potentials and positive critical characters}\label{geo:section}

\subsection{The potential of a graded operator}

Fix a rigid $K=(P,U)$ as above. Since $\Pi$ is self-injective, $P$ is
also injective. Let $R=\bigoplus_i\C e_i$, and put
$W=\operatorname{soc}_\Pi P$. A choice of its graded injective
decomposition identifies
\begin{equation}\label{geo:coinduction}
 P=\Hom_R(\Pi,W).
\end{equation}
The left $\Pi$-action on the right is $(a\varphi)(p)=\varphi(pa)$.
Write $\operatorname{ev}:P\to W$ for evaluation on the vertex
idempotents. Choose homogeneous path representatives for a basis of
$\Pi$. The coinduction adjunction expresses $\operatorname{ev}U$
uniquely in the form
\begin{equation}\label{geo:path-coefficients}
 \operatorname{ev}U=\sum_p C_p\operatorname{ev}p.
\end{equation}
Here $C_p$ is a map between the appropriate graded vertex spaces of
$W$, of degree $2+\operatorname{length}(p)$. This degree makes both
sides of \eqref{geo:path-coefficients} homogeneous of degree two.

We use the following framing convention for Nakajima varieties.
The doubled-arrow maps $\alpha_h$ have degree $-1$, the map
$a:V\to W$ has degree zero, and $b:W\to V$ has degree $-2$.
The moment equation and stability condition are
\begin{equation}\label{geo:moment}
 \mu(\alpha,a,b)=\sum_{h\in Q_1}[\alpha_h,\alpha_{h^*}]+ba=0,
 \qquad
 \text{no nonzero $\alpha$-invariant subspace lies in $\ker a$}.
\end{equation}
The stable moment fiber is smooth and the change-of-basis group of $V$
acts freely. Its quotient is the smooth Nakajima variety. Taking the
specified graded fixed component gives $X_e=\mathfrak M^\bullet(e,W)$,
where $e=(\dim V_{i,s})$, and a proper map
\[
 \pi_e:X_e\longrightarrow Y(W)=\mathfrak M_0^\bullet(W).
\]
We use the standard finite stratification of this affine base and the
proper-map decomposition from \cite[Sections~3.1--3.3]{N11}.

Define a regular invariant function on the moment fiber by
\begin{equation}\label{geo:potential}
 A_U(\alpha,a)=\sum_p C_p a p(\alpha),\qquad
 f_U(\alpha,a,b)=\Tr_V\bigl(bA_U(\alpha,a)\bigr).
\end{equation}
It descends to the affine base. The degree of $C_p$ in
\eqref{geo:path-coefficients} makes every trace in
\eqref{geo:potential} have spectral weight zero, so the function
restricts to the graded base. We fix these path representatives
throughout; for $U^{\oplus r}$ we use their block-diagonal copies.

The invariant generators of the affine quotient are the matrix entries
of the framing paths $a p(\alpha)b$ and traces of doubled-quiver cycles
\cite[Theorem~2.2 and Proposition~3.2]{CY25}. Every cycle strictly
lowers spectral degree, so its trace vanishes identically on the graded
locus. Stability makes the combined map
\begin{equation}\label{geo:combined-framing}
 V\longrightarrow\bigoplus_p W,\qquad x\longmapsto(a p(\alpha)x)_p
\end{equation}
injective for a finite set of paths. Indeed, the common kernel over all
paths is $\alpha$-invariant and lies in $\ker a$; finite dimensionality
then reduces to finitely many paths. On a chart where a maximal minor
of \eqref{geo:combined-framing} is invertible, this map has a left
inverse. The equations $a p(\alpha)b=0$ consequently imply $b=0$
over arbitrary base schemes. The converse follows from the invariant
generators and the vanishing cycle traces. Therefore the central fiber
is scheme-theoretically the locus $b=0$.

At $b=0$, the moment equation is the preprojective relation, and
\eqref{geo:combined-framing} becomes the coinduced embedding
\begin{equation}\label{geo:embedding}
 \iota:V\longrightarrow P,\qquad
 \iota(x)(p)=a(px).
\end{equation}
It identifies the central fiber with the graded quiver Grassmannian
$\Gr_\Pi(e,P)$, including its scheme structure.

\begin{lemma}\label{geo:central-critical}
The scheme-theoretic central critical locus of $f_U\pi_e$ is
\begin{equation}\label{geo:central-critical-equality}
 Z_e:=\Crit(f_U\pi_e)\cap\pi_e^{-1}(0)=\Gr_B(e,K).
\end{equation}
\end{lemma}

\begin{proof}
The differential of a spectral-invariant function vanishes on every
nonzero-weight tangent space at a fixed point. Thus being critical
on the fixed component is equivalent to being critical on the
ambient smooth Nakajima variety. On the stable moment fiber the
differential of the moment map is surjective, and its dual is
injective. The Lagrange multiplier for criticality is therefore
unique. At $b=0$, differentiation of
$f_U-\Tr_V(\varepsilon\mu)$ gives
\begin{equation}\label{geo:lagrange}
 [\varepsilon,\alpha_h]=0\quad(h\in\overline Q_1),\qquad
 a\varepsilon=A_U(\alpha,a).
\end{equation}
The arrow derivatives of $f_U$ contain $b$ and vanish there. The
$b$-derivative gives the second equation; the $a$-derivatives vanish.
Homogeneity gives $\deg\varepsilon=2$.

The first equations say that $\varepsilon$ is $\Pi$-linear. Both
$U\iota$ and $\iota\varepsilon$ are then $\Pi$-linear maps to the
coinduced module. Applying evaluation and using
\eqref{geo:path-coefficients} shows that their equality is precisely
the second equation in \eqref{geo:lagrange}. Thus criticality is
equivalent to $U$-stability of the submodule in \eqref{geo:embedding}.
All these equations and the left inverses of
\eqref{geo:combined-framing} hold in families. They identify the
functors of flat graded subbundles with the prescribed dimensions,
which proves the equality of schemes.
\end{proof}

\subsection{Isolation of the central critical component}

For $H\in\End_\Pi^0(P)$ use the same construction to define $f_H$.
Its coefficient at a path of length $d$ has degree $d$, so $f_H$ has
spectral weight $-2$. The ambient symplectic form also has weight
$-2$. Its Hamiltonian vector field $X_H$ therefore has weight zero
and is tangent to every graded fixed component. Fix the global
Poisson sign so that the following identity has the displayed sign.

\begin{lemma}\label{geo:hamiltonian}
Let $\mathfrak m$ be the maximal ideal of the origin in $Y(W)$.
On $X_e$,
\begin{equation}\label{geo:hamiltonian-identity}
 X_H(f_U)=f_{HU-UH}\pmod{\pi_e^*\mathfrak m^2}.
\end{equation}
The classes of $f_T$, for $T\in\Hom_\Pi^2(P,P)$, span
$\mathfrak m/\mathfrak m^2$.
\end{lemma}

\begin{proof}
For a coefficient $C$ and a path $p$, put
$F(C,p)=\Tr_W(Ca p(\alpha)b)$. Framing contractions in the canonical
Poisson bracket give
\begin{equation}\label{geo:framing-contraction}
 \{F(C,p),F(D,q)\}_{a,b}
       =F(CD,qp)-F(DC,pq).
\end{equation}
For example, the derivatives with respect to $a$ and $b$ are
$p(\alpha)bC$ and $Ca p(\alpha)$, respectively. Their two products,
after cyclic permutation of the trace, are the two terms on the
right. Under coinduction, composition of
$C\operatorname{ev}p$ and $D\operatorname{ev}q$ has coefficient
$CD\operatorname{ev}(qp)$. Summing
\eqref{geo:framing-contraction} therefore gives the commutator term.

An arrow contraction can occur when
$p=p_2hp_1$ and $q=q_2h^*q_1$. Its trace, up to its orientation sign,
is
\[
 \Tr_W\bigl((Ca p_2q_1b)(Da q_2p_1b)\bigr).
\]
Writing the trace as a sum of products of matrix entries exhibits two
framing-path factors. Thus it belongs to the square of the ideal of
framing-path coordinates. Reducing a word modulo a preprojective
relation has the same effect: on \eqref{geo:moment}, the relation
is $-ba$, and its insertion introduces a second framing pair.
After restriction to the graded locus, a factor of nonzero spectral
weight vanishes; a product of two weight-zero factors remains in
$\mathfrak m^2$. This proves
\eqref{geo:hamiltonian-identity} for the fixed path representatives.

The invariant generator theorem quoted above gives framing-path
entries and cycle traces. The latter vanish. Modulo
$\mathfrak m^2$, the replacement of a preprojective relation by
$-ba$ shows that every framing path may be reduced in $\Pi$.
Its weight-zero matrix entries are exactly the linear functions
obtained by varying the coefficients of degree $2+\operatorname{length}(p)$
in \eqref{geo:path-coefficients}. Coinduction identifies those
coefficients with $\Hom_\Pi^2(P,P)$. Their classes span
$\mathfrak m/\mathfrak m^2$.
\end{proof}

\begin{proposition}\label{geo:isolation}
The projective scheme $Z_e$ of \eqref{geo:central-critical-equality}
is open and closed in $\Crit(f_U\pi_e)$.
\end{proposition}

\begin{proof}
Fix $x\in Z_e$ and let $J$ be the ideal generated by
$\pi_e^*\mathfrak m$ in the local ring
$\mathcal O_{\Crit(f_U\pi_e),x}$. Choose finitely many $f_T$ spanning
$\mathfrak m/\mathfrak m^2$. Nakayama's lemma at the base origin says
that these generate its local maximal ideal. Rigidity and
\eqref{op:orbit-ext} give, for each chosen $T$, an $H$ with
$HU-UH=T$. Every derivative $X_H(f_U)$ vanishes on the critical
scheme. By Lemma~\ref{geo:hamiltonian}, each generator of $J$ lies in
$J^2$, whence $J=J^2$. The ideal is finitely generated and contained
in the local maximal ideal. Nakayama's lemma gives $J=0$.

Thus the critical scheme is contained in the central fiber near
each point of $Z_e$. Lemma~\ref{geo:central-critical} identifies that
intersection with $Z_e$ scheme-theoretically. It is therefore open
in the critical scheme. It is closed and projective as a quiver
Grassmannian of the finite-dimensional module $K$.
\end{proof}

\subsection{An integer grading and a weight-one action}

Give the cover algebra the second grading
\[
 \deg_{\rm cut}u=1,\qquad \deg_{\rm cut}\alpha_h=0.
\]
The relations are homogeneous. Choose a finite support quotient
containing the support of $K$. Any extension of $K$ by itself is zero
at every vertex where both endpoint spaces are zero; hence its
graded $\Ext^1$ is the same in this finite quotient and in the full
cover. Rigidity gives an open orbit in its representation variety.

\begin{lemma}\label{geo:integer-grading}
The module $K$ admits a $\Z$-grading for this cut, compatible
with its spectral grading.
\end{lemma}

\begin{proof}
Twisting the action of a homogeneous element $a$ by
$a\mapsto t^{\deg_{\rm cut}a}a$ gives an algebraic family of modules
through $K$ at $t=1$. The inverse image of the open orbit contains a
nonempty Zariski-open subset of $\C^*$. Choose in it a number
$\alpha$ which is not a root of unity. An isomorphism to the twist,
with its direction chosen appropriately, gives an invertible
vertex-preserving linear map $\psi$ such that
\[
 \psi(ax)=\alpha^{\deg_{\rm cut}a}a\psi(x).
\]
It follows that a homogeneous $a$ of cut degree $d$ sends the
generalized $\lambda$-eigenspace of $\psi$ to the generalized
$\alpha^d\lambda$-eigenspace. Partition the nonzero eigenvalues
into their $\alpha^\Z$-orbits, choose one representative $\lambda_0$
in each orbit, and assign degree $j$ to the generalized eigenspace
with eigenvalue $\lambda_0\alpha^j$. Infinite order makes $j$
unique. This is the required integer grading. Since the vertex
idempotents have cut degree zero, each piece retains its spectral
vertex decomposition. This is the open-orbit gradability argument
of \cite[Theorem~4.2 and Corollary~4.5]{AO10} in the present setting.
\end{proof}

Every $\Pi$-arrow preserves the cut grading and $U$ raises it by one.
Each cut piece of $P$ is a $\Pi$-direct summand, hence is injective.
We may choose \eqref{geo:coinduction} compatibly with this grading on
$W$. All $C_p$ then have cut degree one. If $h(t)$ is the resulting
cocharacter of the framing group, then
$h(t)C_ph(t)^{-1}=tC_p$. The framing action sends
$(a,b)$ to $(h(t)a,bh(t)^{-1})$, so
\[
 f_U(h(t)\cdot x)
 =\sum_p\Tr_W\bigl(h(t)^{-1}C_ph(t)a p(\alpha)b\bigr)
 =t^{-1}f_U(x).
\]
The inverse cocharacter therefore gives an algebraic action commuting
with the spectral action and satisfying
\begin{equation}\label{geo:weight-one}
 f_U(t\cdot x)=t f_U(x).
\end{equation}

\subsection{Positive integer multiplicities}

For $r\geq1$, write $K_r=K^{\oplus r}$, $W_r=W^{\oplus r}$ and
$U_r=U^{\oplus r}$. Direct sums preserve rigidity. Put
\begin{align*}
 X_{r,e}&=\mathfrak M^\bullet(e,W_r),&
 D_{r,e}&=\dim_\C X_{r,e},&
 \pi_{r,e}&:X_{r,e}\to Y(W_r),\\
 F_{r,e}&=R\pi_{r,e*}\Q_{X_{r,e}}[D_{r,e}],&
 E_{r,e}&=\phi^p_{f_{U_r}}F_{r,e},&
 \phi^p_f&=\phi_f[-1].
\end{align*}
Empty varieties contribute zero. By proper base change and
Proposition~\ref{geo:isolation},
\begin{equation}\label{geo:critical-complex}
 H_{r,e}:=(E_{r,e})_0
 =R\Gamma\bigl(\Gr_B(e,K_r),
      \phi^p_{f_{U_r}\pi_{r,e}}\Q_{X_{r,e}}[D_{r,e}]\bigr).
\end{equation}
The decomposition theorem, in Nakajima's normalization, gives
\begin{equation}\label{geo:decomposition}
 F_{r,e}\simeq\bigoplus_S\IC_S\otimes M_{r,e,S}.
\end{equation}
The $\IC_S$ are the simple perverse sheaves on the relevant affine
strata, extended to their closures; $M_{r,e,S}$ are bounded complexes
of finite-dimensional vector spaces. Record their cohomology by
\[
 a_{r,e,S}(t)=\sum_k t^{-k}\dim H^k(M_{r,e,S}).
\]
These are Nakajima's simple-character coefficients
\cite[equation~(3.18) and Theorems~3.19 and~3.22]{N11}. In the quantum
parameter convention of Section~\ref{ds:section}, their coefficients
are $a_{r,e,S}(v^2)$; the exact multiplication adjustment is
Lemma~\ref{ds:parameter-twist} and is applied explicitly below.

For a dominant highest monomial $m$, denote its normalized quantum
simple class by $L_v(m)$ and write $\chi_{q,v}$ for the quantum
character homomorphism in the convention of Section~\ref{ds:section}.
At $v=1$ these specialize to $[L(m)]$ and its ordinary $q$-character.

\begin{proposition}\label{geo:positive-class}
There is a finite class $C_r$ in the actual quantum Grothendieck ring
whose character is
\begin{equation}\label{geo:critical-character}
 \chi_{q,v}(C_r)=\sum_e P_{r,e}(v^2)
          \mathbf m(W_r,e),\qquad
 P_{r,e}(t)=\sum_k t^{-k}\dim H^k(H_{r,e}).
\end{equation}
Here $\mathbf m(W_r,e)$ is the normalized torus monomial with
commutative image $m^r\prod_{i,s}A_{i,s-1}^{-e_{i,s}}$; the
translation from the framing convention is verified in
\eqref{geo:spectral-dictionary}. The class has the expansion
\begin{equation}\label{geo:positive-expansion}
 C_r=L_v(m^r)+\sum_{m'<m^r}\mu_{r,m'}L_v(m'),\qquad
 \mu_{r,m'}\in\N.
\end{equation}
The inequality $m'<m^r$ means that
$m'=m^r\prod_{i,s}A_{i,s-1}^{-e_{i,s}}$ for a nonzero finitely
supported vector $e\geq0$.
Its character support is contained in the dimension vectors of
submodules of $K_r$.
\end{proposition}

\begin{proof}
For each $e$, the complement of the central projective critical
component in the full critical locus is closed by
Proposition~\ref{geo:isolation}. Its proper image under $\pi_{r,e}$
is closed and avoids zero. Thus $E_{r,e}$ is supported only at zero
in a neighborhood of zero. Apply $\phi^p$ to the direct sum
\eqref{geo:decomposition}. The support of a direct summand is
contained in the support of the direct sum. Therefore every
$\phi^p_{f_{U_r}}\IC_S$ occurring there is supported at zero near
zero. Perverse-normalized vanishing cycles are exact for the perverse
$t$-structure. A perverse sheaf supported at one point is an ordinary
vector space in degree zero. Consequently
\[
 V_{r,S}:=(\phi^p_{f_{U_r}}\IC_S)_0
 \quad\text{is in degree zero},\qquad
 \mu_{r,S}:=\dim V_{r,S}\in\N.
\]
Taking stalks yields
\begin{equation}\label{geo:integer-decomposition}
 H_{r,e}\simeq\bigoplus_S V_{r,S}\otimes M_{r,e,S},\qquad
 P_{r,e}(t)=\sum_S\mu_{r,S}a_{r,e,S}(t).
\end{equation}
This also applies to every relevant $S$: each appears in at least one
standard complex. For the zero stratum, $\IC_{\{0\}}=\Q_{\{0\}}$ and
$f_{U_r}|_{\{0\}}=0$, so its normalized vanishing cycles are
$\Q_{\{0\}}$; hence $\mu_{r,0}=1$.

The finite IC/simple dictionary of
\cite[Theorem~3.17, equation~(3.18), and Theorem~3.19]{N11} now
turns \eqref{geo:integer-decomposition} into a positive linear
combination of actual simple classes, with highest class
$L_v(m^r)$ and coefficient one. In this identification we use the
spectral translation described below in \eqref{geo:spectral-dictionary}.
Formula~\eqref{geo:critical-complex} makes $H_{r,e}=0$ unless
$\Gr_B(e,K_r)$ is nonempty; there are only finitely many such $e$.
Thus the character and its positive simple expansion are finite,
and have the asserted support. The coefficients $\mu_{r,m'}$ are
the dimensions just computed, and contain no powers of $v$.
\end{proof}

\section{Tensor powers and the exact character}\label{geo:tensor-section}

\subsection{Derived hyperbolic restriction}

For positive integers $a,b$, split $W_{a+b}=W_a\oplus W_b$ and let
$\lambda(s)$ act as $1\oplus s$. The fixed path coefficients are
block diagonal, so $f_{U_{a+b}}$ is $\lambda$-invariant and its
restriction to the fixed base is $f_{U_a}\boxplus f_{U_b}$.
Let
\[
 Y^+\xrightarrow{\iota}Y(W_{a+b}),\qquad
 \kappa:Y^+\longrightarrow Y(W_{a+b})^\lambda
\]
be the inclusion of the attracting locus and its limit map. The
direct-sum map
\begin{equation}\label{geo:fixed-base}
 j:Y(W_a)\times Y(W_b)\longrightarrow Y(W_{a+b})^\lambda
\end{equation}
is finite and bijective \cite[Lemma~3.5.1]{VV01}. Over $\C$ it is a
proper homeomorphism, so its pushforward identifies the constructible
derived categories. We retain $j_*$ in the formulas.

\begin{lemma}\label{geo:central-support}
Let $Y$ have a $\C^*$-action fixing $0$, and let $E$ be an equivariant
constructible complex whose support near $0$ is contained in $\{0\}$.
Then
\[
 (R\kappa_!\iota^*E)_0\simeq E_0.
\]
\end{lemma}

\begin{proof}
If $y\ne0$ in $\kappa^{-1}(0)$ had a nonzero stalk, equivariance would
give a nonzero stalk at every $\lambda(s)y$. As $s$ tends to zero,
these points enter any neighborhood of $0$, contradicting the
support condition. Hence the restriction to $\kappa^{-1}(0)$ is
supported at its single point $0$. Compactly supported base change
then identifies its cohomology with $E_0$.
\end{proof}

For $E_{a+b,e}$, equivariance follows from that of the proper map,
the constant complex, and the invariant function. The complement of
the central critical component has a closed invariant proper image
avoiding zero, as in Proposition~\ref{geo:positive-class}. Its
complement is an invariant neighborhood with the required support
property. Lemma~\ref{geo:central-support} thus gives
\begin{equation}\label{geo:critical-restriction-stalk}
 (R\kappa_!\iota^*E_{a+b,e})_{(0,0)}\simeq H_{a+b,e}.
\end{equation}

We state the derived restriction formula with its ranks. Use the
symmetric framing $W^{\rm sym}=W\langle-1\rangle$, in which both
framing maps have degree $-1$, and write $\omega_j=\dim W_j^{\rm sym}$.
Use $\tau$ and $\mathsf C$ from Lemma~\ref{ds:parameter-twist},
with the pairing $\langle x,y\rangle=\sum_{i,s}x_{i,s}y_{i,s}$.
Let $\operatorname{Adj}=(\delta_{i\sim j})$ be the adjacency matrix.
Then $\mathsf C^*=\mathsf C$ and $\tau^*=\tau^{-1}$.
For $e=e_1+e_2$ put
\begin{equation}\label{geo:normal-ranks}
 \begin{split}
 d_{12}&=\langle e_1,\tau^{-1}(\omega_2-\mathsf C e_2)\rangle
                   +\langle e_2,\tau\omega_1\rangle,\\
 d_{21}&=\langle e_2,\tau^{-1}(\omega_1-\mathsf C e_1)\rangle
                   +\langle e_1,\tau\omega_2\rangle.
 \end{split}
\end{equation}
For the action $1\oplus s$ on the two framing blocks, the positive
normal directions are maps from the first block to the second.
The degree-zero deformation complex gives their rank as
\[
 d_{12}=\langle e_1,\tau^{-1}\omega_2\rangle
 +\langle e_2,\tau\omega_1\rangle
 +\langle e_1,\operatorname{Adj}\tau^{-1}e_2\rangle
 -\langle e_1,e_2\rangle-\langle e_1,\tau^{-2}e_2\rangle.
\]
This expands the first formula in \eqref{geo:normal-ranks};
interchanging the two blocks gives $d_{21}$. These are the attracting
and repelling normal ranks. The exact standard-complex formula is
\begin{equation}\label{geo:vv-derived}
 R\kappa_!\iota^*F_{a+b,e}
 \simeq\bigoplus_{e_1+e_2=e}
 j_*\bigl(F_{a,e_1}\boxtimes F_{b,e_2}\bigr)[d_{21}-d_{12}].
\end{equation}
This is \cite[Lemma~4.1(a)]{VV01}, with the rank identities of its
Lemma~3.5.2; it is restated in \cite[Section~3.5]{N11}. In these
conventions the total dimension difference is $d_{12}+d_{21}$.
Integration along the attracting affine bundle of dimension
$d_{12}$ shifts the constant complex by $-2d_{12}$. After normalizing
the two factors by their dimensions, the total shift is therefore
\[
 (d_{12}+d_{21})-2d_{12}=d_{21}-d_{12},
\]
as in \eqref{geo:vv-derived}. The quoted theorem gives a direct-sum
isomorphism of complexes.

\begin{proposition}\label{geo:derived-tensor}
There is an isomorphism of bounded complexes of vector spaces
\begin{equation}\label{geo:derived-tensor-equation}
 H_{a+b,e}\simeq\bigoplus_{e_1+e_2=e}
       (H_{a,e_1}\otimes H_{b,e_2})[d_{21}-d_{12}].
\end{equation}
Consequently
\begin{equation}\label{geo:polynomial-tensor}
 P_{a+b,e}(t)=\sum_{e_1+e_2=e}
       t^{d_{21}-d_{12}}P_{a,e_1}(t)P_{b,e_2}(t).
\end{equation}
\end{proposition}

\begin{proof}
Hyperbolic restriction commutes with normalized vanishing cycles
for an invariant function and a monodromic constructible complex
\cite[Theorem~3.7 and the specialization following its proof]{Des25}.
Here the function is invariant, the complexes are equivariant, and
the affine-base action is linearizable by a finite set of homogeneous
coordinate generators. Thus
\[
 R\kappa_!\iota^*\phi^p_{f_{U_{a+b}}}F_{a+b,e}
 \simeq
 \phi^p_{f_{U_a}\boxplus f_{U_b}}
       R\kappa_!\iota^*F_{a+b,e}.
\]
Apply this to \eqref{geo:vv-derived}. Proper pushforward through $j$
commutes with vanishing cycles. The derived Thom--Sebastiani theorem
for arbitrary constructible complexes gives
\[
 \bigl(\phi^p_{f_{U_a}\boxplus f_{U_b}}
       (F_{a,e_1}\boxtimes F_{b,e_2})\bigr)_{(0,0)}
       \simeq H_{a,e_1}\otimes H_{b,e_2}
\]
\cite[Section~0, theorem]{Massey99}. Its normalization is
$\phi^p=\phi[-1]$, so this equation has no additional shift. It
applies on the possibly singular affine bases. Taking the stalk
and using \eqref{geo:critical-restriction-stalk} proves
\eqref{geo:derived-tensor-equation}. Finally, a shift $[d]$ multiplies
$\sum_k t^{-k}\dim H^k$ by $t^d$, which gives
\eqref{geo:polynomial-tensor}.
\end{proof}

\subsection{The quantum multiplication factor}

Take the formal inverse
\[
 \mathsf C^{-1}=\tau^{-1}(1-\tau^{-1}\operatorname{Adj}+\tau^{-2})^{-1},
\]
expanded in nonnegative powers of $\tau^{-1}$ inside the parentheses,
from the lower spectral boundary toward higher degrees.
For finitely supported $x,y$ define
\begin{equation}\label{geo:epsilon}
 A(x,y)=\langle \mathsf C^{-1}x,\tau^{-1}y\rangle,\qquad
 \varepsilon(x,y)=A(x,y)-A(y,x).
\end{equation}
The pairing is finite because its second argument has finite
support. Put $\nu_j=\omega_j-\mathsf C e_j$. Expanding all terms and
using the adjoint identities gives
\begin{align}
 A(\nu_1,\nu_2)
 &=A(\omega_1,\omega_2)
   -\langle \mathsf C^{-1}\omega_1,\tau^{-1}\mathsf C e_2\rangle
   -\langle e_1,\tau^{-1}\omega_2\rangle
   +\langle e_1,\tau^{-1}\mathsf C e_2\rangle\notag\\
 &=A(\omega_1,\omega_2)
   -\langle e_2,\tau\omega_1\rangle
   -\langle e_1,\tau^{-1}(\omega_2-\mathsf C e_2)\rangle\notag\\
 &=A(\omega_1,\omega_2)-d_{12}.
 \label{geo:A-expansion}
\end{align}
Subtracting the equation with $1$ and $2$ interchanged yields
\begin{equation}\label{geo:epsilon-expansion}
 \varepsilon(\nu_1,\nu_2)
 =\varepsilon(\omega_1,\omega_2)+d_{21}-d_{12}.
\end{equation}

In Nakajima's cohomological convention, multiplication of normalized
monomials of exponent $\nu_1,\nu_2$ is multiplied by
$t^{\varepsilon(\nu_1,\nu_2)}$. In the convention of
Section~\ref{ds:section}, let $\mathcal N$ be the skew form in the
$Y$-monomial torus. Lemma~\ref{ds:parameter-twist} gives
\begin{equation}\label{geo:twist}
 t=t_{\rm DS}=v^2,\qquad
 \beta=2\varepsilon-\mathcal N,\qquad
 \beta(\mathsf C e,x)=\beta(x,\mathsf C e)=0.
\end{equation}
Here $t$ records geometric cohomological shift and $t_{\rm DS}$ is the
deformation parameter of \cite{DS26}; the normalized DS product
has factor $t_{\rm DS}^{\mathcal N/2}=v^{\mathcal N}$.
Thus its monomial multiplication differs by the explicit central
factor $v^{-\beta(\nu_1,\nu_2)}$. For the present framing split,
$\omega_1=a\omega$ and $\omega_2=b\omega$, so
\[
 \beta(\nu_1,\nu_2)=\beta(a\omega,b\omega)
       =ab\beta(\omega,\omega)=0,\qquad
 \varepsilon(a\omega,b\omega)=0.
\]
Equations \eqref{geo:epsilon-expansion}--\eqref{geo:twist} therefore
give the exact exponent
\begin{equation}\label{geo:ray-exponent}
 \mathcal N(\nu_1,\nu_2)=2(d_{21}-d_{12}).
\end{equation}
Substituting $t=v^2$ in \eqref{geo:polynomial-tensor} and comparing
each normalized monomial now proves
\begin{equation}\label{geo:class-ray}
 C_aC_b=C_{a+b},\qquad C_r=C_1^r.
\end{equation}
The comparison uses the injective quantum character homomorphism of
\cite[Theorems~3.19 and~3.22]{N11}, with precisely the parameter
adjustment in \eqref{geo:twist}.

The spectral convention in these formulas
corresponds to the original highest monomial as follows. A summand
$J_i\langle r+2\rangle$ of $P$ has asymmetric framing at degree $r+2$
and symmetric framing at degree $r+1$. Its native highest variable
is $Y_{i,r+1}$. A vertex $(i,s)$ of $V$ contributes the native root
$A_{i,s}^{-1}$. Translating every spectral index by $-1$ gives
\begin{equation}\label{geo:spectral-dictionary}
 \left(\prod_{i,r}Y_{i,r+1}^{w_{i,r}}\right)
 \prod_{i,s}A_{i,s}^{-e_{i,s}}
 \longmapsto m\prod_{i,s}A_{i,s-1}^{-e_{i,s}}.
\end{equation}
The normalized torus representatives obey the same dictionary, and
\[
 A_{i,s-1}=Y_{i,s-2}Y_{i,s}\prod_{j\sim i}Y_{j,s-1}^{-1}.
\]
This translation preserves all pairings above, tensor products,
and simplicity. We use the right-hand monomials from now on.

\subsection{The scalar-positive ray and real simplicity}

\begin{theorem}\label{geo:rigid-simple}
Let $K=(P_w,U)$ be a finite-dimensional graded $B$-module, with
$P_w$ as in \eqref{op:dominant-data}, and suppose
$\Ext_B^{1,0}(K,K)=0$. Then $L(m)$ is real and
\begin{equation}\label{geo:simple-ray}
 C_r=L_v(m^r),\qquad L_v(m)^r=L_v(m^r)\quad(r\geq1).
\end{equation}
Moreover, for every $e$,
\begin{equation}\label{geo:zero-stratum-coefficient}
 P_{r,e}(t)=a_{r,e,0}(t).
\end{equation}
\end{theorem}

\begin{proof}
Choose one finite Hernandez--Leclerc strip containing the support
of $K$, the injective socle vertices in
\eqref{op:reduced-copresentation}, and all $Y$-indices in
\eqref{geo:spectral-dictionary} for $e\leq\dim K$. The same set
of indices contains the monomial support for $K_r$ for every $r$. Lemma
\ref{op:window-restriction} identifies $K_r$ there with its exact
generic kernel, and its degree is $r g^{\rm full}$.

We verify the inputs of Theorem~\ref{ds:scalar-ray} in this fixed
seed. Proposition~\ref{geo:positive-class} gives a finite expansion
of each $C_r$ in actual simple classes with nonnegative integer
coefficients and leading coefficient one. Formula
\eqref{geo:spectral-dictionary} makes it pointed at degree
$r g^{\rm full}$. Every leading monomial of a simple term with
positive multiplicity occurs in this positive character. It therefore
has degree $r g^{\rm full}+Pf$ for a nonnegative correction vector
$f$ supported in the chosen mutable strip, in the notation of
\eqref{ds:torus}. The newly added frozen row lies below the support
of $w$, so its degree coordinates are zero. Thus all the terms belong
to the required actual simple basis in this one finite seed.
Equation \eqref{geo:class-ray} gives
$C_r=C_1^r$ in the quantum ring of that seed, with the exact
parameter convention verified in \eqref{geo:ray-exponent}.
Finally, if a nonzero $e$ occurs in the character of $C_1$, then
\eqref{geo:critical-complex} implies $\Gr_B(e,K)\ne\varnothing$.
Proposition~\ref{op:generic-and-strict} gives
$g^{\rm full}\cdot e<0$. These are all the hypotheses of the
scalar-positive ray theorem. It follows that
$C_r=L_v(m^r)$ and that every power of $L_v(m)$ is the displayed
simple class.

Specialization at $v=1$ is the ordinary Grothendieck ring, whose
simple classes form a basis and whose tensor-product coefficients
are composition multiplicities. The equality
$[L(m)^{\otimes r}]=[L(m^r)]$ therefore gives an object of length
one. In particular $L(m)$ is real. Comparing the monomial
coefficients of $C_r=L_v(m^r)$ gives
$P_{r,e}(v^2)=a_{r,e,0}(v^2)$. The substitution
$\Z[t,t^{-1}]\to\Z[v,v^{-1}]$, $t\mapsto v^2$, is injective;
this proves \eqref{geo:zero-stratum-coefficient}.
\end{proof}

\subsection{Euler characteristic and the full character}

\begin{lemma}\label{geo:weight-one-euler}
Let $X$ be smooth of pure complex dimension $D$, let $f:X\to\C$ be
regular, and suppose that a $\C^*$-action satisfies $f(t\cdot x)=tf(x)$.
If $Z\subset f^{-1}(0)$ is a proper invariant union of critical
components, then
\begin{equation}\label{geo:weight-one-euler-equation}
 \chi\bigl(Z,\phi_f[-1]\Q_X[D]\bigr)=(-1)^D\chi(Z).
\end{equation}
\end{lemma}

\begin{proof}
At a fixed critical point $x$, linearize the compact circle action
holomorphically near $x$ and choose an invariant sufficiently small
Milnor ball. The weight-one action transports the Milnor fiber at
$\delta$ to that at $e^{i\theta}\delta$. At $\theta=2\pi$ it is the
identity, so its monodromy is the identity. If the germ of $f$ is
nonzero, criticality gives $f\in\mathfrak m_x^2$. A'Campo's
Lefschetz-number theorem gives zero for the Lefschetz number of its
monodromy \cite[Th\'eor\`eme~1 bis]{AC73}; see also the precise
statement in \cite[Theorem~0.1]{GCLN23}. Thus its Milnor fiber has Euler
characteristic zero. If the germ is identically zero, its nearby
fiber is empty and has the same Euler characteristic.

The vanishing-cycle triangle gives at $x$
\[
 \chi\bigl((\phi_f[-1]\Q_X[D])_x\bigr)
 =(-1)^{D-1}\bigl(\chi(\text{Milnor fiber at }x)-1\bigr)
 =(-1)^D.
\]
The stalk Euler function is constructible and constant along the
$\C^*$-orbits. Euler integration localizes it to the fixed locus:
each nonfixed orbit has Euler characteristic zero, and an algebraic
stratification by such orbit fibrations gives the localization
identity. The same identity applies to the constant function on
$Z$. Therefore
\[
 \chi(Z,\phi_f[-1]\Q_X[D])
 =(-1)^D\chi(Z^{\C^*})=(-1)^D\chi(Z),
\]
which proves \eqref{geo:weight-one-euler-equation}.
\end{proof}

Define the ordinary quiver Grassmannian polynomial of a finite
graded $B$-module by
\begin{equation}\label{geo:F-definition}
 F_K(y)=\sum_e\chi(\Gr_B(e,K))\prod_{i,s}y_{i,s}^{e_{i,s}},
\end{equation}
where $\chi$ is the topological Euler characteristic.

\begin{theorem}\label{geo:full-character}
For every rigid $(P_w,U)$ as in Theorem~\ref{geo:rigid-simple},
\begin{equation}\label{geo:full-character-equation}
 \chi_q L(m)=m\sum_e\chi(\Gr_B(e,K))
                     \prod_{i,s}A_{i,s-1}^{-e_{i,s}}.
\end{equation}
\end{theorem}

\begin{proof}
Apply Lemma~\ref{geo:weight-one-euler} to $X_{1,e}$, the action
\eqref{geo:weight-one}, and the proper component
\eqref{geo:central-critical-equality}. Equation
\eqref{geo:critical-complex} gives
\begin{equation}\label{geo:euler-sign}
 P_{1,e}(-1)=(-1)^{D_{1,e}}\chi(\Gr_B(e,K)).
\end{equation}
Theorem~\ref{geo:rigid-simple} has already identified
$P_{1,e}(t)=a_{1,e,0}(t)$. The parity theorem for the zero-stratum
coefficient is
\begin{equation}\label{geo:nakajima-parity}
 a_{1,e,0}(t)\in t^{D_{1,e}}\Z_{\geq0}[t^{-2}]
 \qquad\text{\cite[equation~(3.18) and Remark~3.20]{N11}}.
\end{equation}
It implies
$a_{1,e,0}(-1)=(-1)^{D_{1,e}}a_{1,e,0}(1)$.
Combining this with \eqref{geo:euler-sign} gives
\[
 \chi(\Gr_B(e,K))=a_{1,e,0}(1).
\]
The right-hand side is the ordinary simple-character coefficient.
The monomial identification is \eqref{geo:spectral-dictionary}.
There is no collision between distinct finite dimension vectors:
the exponent map is $-\mathsf C$, whose formal inverse was displayed
above. This proves \eqref{geo:full-character-equation}
coefficient by coefficient.
\end{proof}

\subsection{The original truncation}

Return to the original highest-monomial window
\[
 \{(i,r):\xi_i-2\ell\leq r\leq\xi_i,\quad
                         r\equiv\xi_i\pmod2\}
\]
and its mutable vertex set
\begin{equation}\label{geo:mutable-window}
 W_{\ell,\xi}=\{(i,s):\xi_i-2\ell+2\leq s\leq\xi_i,\quad
                         s\equiv\xi_i\pmod2\}.
\end{equation}
Let $K(m)$ denote the finite generic injective kernel prescribed by
the mutable degree vector in \cite{DS26}. It is distinct in notation
from the full module $K$.

\begin{proposition}\label{geo:original-truncation}
For a rigid full kernel $K$ of highest monomial $m$,
\begin{equation}\label{geo:finite-kernel}
 K(m)\simeq\Gamma_{W_{\ell,\xi}}K,\qquad
 \chi_q^{\leq\xi}L(m)
 =m\,F_{K(m)}\bigl(y_{i,s}=A_{i,s-1}^{-1}\bigr).
\end{equation}
The truncation here is the original deletion of monomials containing
a $Y$-variable outside the highest-monomial window.
\end{proposition}

\begin{proof}
Lemma~\ref{op:window-restriction} restricts the reduced cofree
presentation to the positive and negative parts of the original
mutable degree vector. Its generic kernel is
$\Gamma_{W_{\ell,\xi}}K$, proving the first assertion. A submodule
of $K$ supported on $W_{\ell,\xi}$ lies in this largest supported
submodule. Consequently their quiver Grassmannians, for these
dimension vectors, agree as varieties.

We check the monomial deletion explicitly. A degree-$t$ component
of $J_j$ at color $i$ is dual to paths of length
$t\geq\operatorname{dist}(i,j)$. If $w_{j,r}>0$, then
$r\geq\xi_j-2\ell$. Every degree $s$ at color $i$ in
$J_j\langle r+2\rangle$ therefore satisfies
\[
 s\geq\xi_j-2\ell+2+\operatorname{dist}(i,j)
       \geq\xi_i-2\ell+2.
\]
Thus $K$ has no support below the lower boundary of
\eqref{geo:mutable-window}.

Let $e$ be the dimension vector of a submodule. Suppose that some
$e_{i,s}>0$ has $s>\xi_i$. Among these coordinates choose one
maximizing the excess $E=s-\xi_i$, and among the coordinates with
that excess choose $\xi_i$ maximal. For a neighbor $j$, a positive
$e_{j,s+1}$ would have excess $E+2$ if $\xi_j=\xi_i-1$. If
$\xi_j=\xi_i+1$, it would have the same excess $E$ and larger
height. Both contradict the choice. Hence all $e_{j,s+1}$ vanish.
The exponent of the out-of-window variable $Y_{i,s}$ in
$m\prod_{j,t}A_{j,t-1}^{-e_{j,t}}$ is then
\[
 -e_{i,s}-e_{i,s+2}+\sum_{j\sim i}e_{j,s+1}<0.
\]
This monomial is deleted by the original truncation.

Conversely, suppose that $e$ is supported on $W_{\ell,\xi}$. For
$(i,s)$ in that set, the two same-color variables of
$A_{i,s-1}$ have indices $s-2,s$ in the highest-monomial window.
For a neighbor with $\xi_j=\xi_i-1$, its index $s-1$ lies between
$\xi_j-2\ell$ and $\xi_j$; for a neighbor with
$\xi_j=\xi_i+1$, the same inequalities follow from
$\xi_i-2\ell+2\leq s\leq\xi_i$. Thus all neighboring variables
also lie in that window. The monomial is retained. Applying this
criterion to \eqref{geo:full-character-equation} proves
\eqref{geo:finite-kernel}.
\end{proof}

\begin{corollary}\label{geo:bijection-and-character}
The frozen-free real simple objects are in bijection with all rigid
objects of the original finite category, including their decoration.
For every real simple $L(m)$ in the original category, let $M_m$ be
the unique rigid object with mutable degree $g(m)$. Then
\begin{equation}\label{geo:all-real-character}
 \chi_q^{\leq\xi}L(m)
   =m\,F_{K(m)}\bigl(y_{i,s}=A_{i,s-1}^{-1}\bigr),
 \qquad K(m)\simeq\Hom_{\cC_A}(T,M_m).
\end{equation}
The corresponding full rigid operator has underlying module $P_w$
and satisfies \eqref{geo:full-character-equation}.
\end{corollary}

\begin{proof}
Given a rigid categorical object $X$, take its normalized lift by
Proposition~\ref{op:normalized-lift}. Theorem~\ref{geo:rigid-simple}
produces the real simple $L(m)$ at exactly that column-minimum-zero
dominant vector. Conversely, Theorem~\ref{ds:real-rigid} gives for a
real simple the unique rigid object with its mutable degree vector
and identifies its Hom module with the prescribed finite generic
kernel. The two constructions are inverse: on the categorical side
uniqueness is the rigidity/index statement in that theorem; on the
dominant side the mutable differences and column minima determine
$w$ uniquely by \eqref{op:column-differences}. This proves the
frozen-free bijection.

For an arbitrary real $L(m)$, put
$d_i=\min_k w_{i,k}$ and remove $d_i$ full columns. By
Lemma~\ref{ds:frozen}, the result is an actual simple $L(m_0)$ and
$L(m)$ is its tensor product with the corresponding frozen simples.
Multiplication by each frozen simple permutes the actual simple
basis up to its specified quantum normalization. At $v=1$, this
implies that a composition series for $L(m_0)^{\otimes2}$ remains a
composition series after multiplying by the squared frozen factor,
with distinct simple classes. Since $L(m)^{\otimes2}$ is simple,
$L(m_0)^{\otimes2}$ has length one. Thus $L(m_0)$ is real.

Lift its rigid categorical object to $K_0$, and add
$\bigoplus_iF_{i^*}^{d_i}$. These are projective-injective in the
same exact category, so \eqref{op:ext-one} shows that their direct
sum $K$ with $K_0$ remains rigid. Its underlying projective type is
exactly $P_w$. Theorems~\ref{geo:rigid-simple} and
\ref{geo:full-character}, followed by Proposition
\ref{geo:original-truncation}, give the asserted formulas for
$L(m)$. The finite generic kernel and the Hom module are the same
ones identified in Theorem~\ref{ds:real-rigid}.
\end{proof}

\section{Tensor factorization and indecomposability}\label{geo:factor-section}

\begin{lemma}\label{geo:ext-extremum}
Let $K$ be a rigid full kernel and let $M$ be a finite-dimensional
graded $B$-module. Then
\begin{equation}\label{geo:ext-extremum-equation}
 \max_{N\subset M}g_K^{\rm full}\cdot\dim N
             =\dim\Ext_B^{1,0}(M,K).
\end{equation}
\end{lemma}

\begin{proof}
Put $d=\dim\Hom_B^0(M,K)$ and form the evaluation map
$M\to K^{\oplus d}$ using a basis of this Hom space. Let $U$ be its
kernel and $V$ its image. From $0\to V\to K^{\oplus d}\to Q\to0$,
rigidity and injective dimension at most one give
$\Ext_B^{1,0}(V,K)=0$. Applying $\Hom_B^0(-,K)$ to
$0\to U\to M\to V\to0$ now shows that
$\Hom_B^0(M,K)\to\Hom_B^0(U,K)$ is surjective. Every map from $M$
to $K$ vanishes on $U$ by its definition, so
$\Hom_B^0(U,K)=0$. The same long exact sequence, using
$\Ext_B^{2,0}(V,K)=0$, gives
$\Ext_B^{1,0}(M,K)\simeq\Ext_B^{1,0}(U,K)$. Equation
\eqref{op:euler-pairing} therefore makes $U$ attain the right-hand
side of \eqref{geo:ext-extremum-equation}.

For any $N\subset M$, the exact sequence with quotient $M/N$ and
injective dimension one make
$\Ext_B^{1,0}(M,K)\to\Ext_B^{1,0}(N,K)$ surjective. Again by
\eqref{op:euler-pairing},
\[
 g_K^{\rm full}\cdot\dim N
 \leq\dim\Ext_B^{1,0}(N,K)
 \leq\dim\Ext_B^{1,0}(M,K).
\]
This is the required upper bound.
\end{proof}

\begin{lemma}\label{geo:vertex-coefficient}
If $e$ is a vertex of the convex hull of the dimension vectors of
submodules of $M$, then $M$ has exactly one submodule of dimension
$e$, and $\chi(\Gr_B(e,M))=1$.
\end{lemma}

\begin{proof}
For two such submodules $N,N'$, the equality
$2e=\dim(N\cap N')+\dim(N+N')$ expresses $e$ as the midpoint of
two points of that convex hull. Extremality makes both vectors
equal to $e$. Thus $N=N\cap N'=N'$. The Grassmannian has one
underlying point and Euler characteristic one.
\end{proof}

\begin{proposition}\label{geo:orthogonality}
If $L(m_1)$ and $L(m_2)$ are real and their tensor product is simple,
their full rigid kernels satisfy
\[
 \Ext_B^{1,0}(K_1,K_2)=\Ext_B^{1,0}(K_2,K_1)=0.
\]
The full kernel of their tensor product is $K_1\oplus K_2$.
\end{proposition}

\begin{proof}
The pairwise-simple tensor theorem
\cite[Theorem~1.1]{H10} implies that every mixed product
$L(m_1)^{\otimes a}\otimes L(m_2)^{\otimes b}$ is simple and real:
all pairwise factors are simple by realness and the given simple
product, and the same test applies to its square. Its highest
monomial is $m_1^am_2^b$.

Suppose that the maximum of
$g_2^{\rm full}\cdot\dim N$ for $N\subset K_1$ is positive.
A linear function on the finite submodule polytope attains its
maximum at a vertex $e$. Lemma~\ref{geo:vertex-coefficient} and
\eqref{geo:full-character-equation} give coefficient one for the
monomial of exponent $e$ in $L(m_1)$. Taking the highest monomial
from $L(m_2)^{\otimes b}$ gives a positive coefficient at the same
root exponent $e$ in the simple product of highest monomial
$m_1m_2^b$. Corollary~\ref{geo:bijection-and-character} identifies
this coefficient with a Grassmannian coefficient of its full rigid
kernel. Since it is nonzero, that Grassmannian is nonempty.
Proposition~\ref{op:generic-and-strict} consequently gives
\[
 (g_1^{\rm full}+b g_2^{\rm full})\cdot e<0\qquad(b\geq1).
\]
The positive coefficient of $b$ contradicts this inequality for
large $b$. The maximum is therefore zero, since the zero submodule
attains zero. Lemma~\ref{geo:ext-extremum} gives
$\Ext_B^{1,0}(K_1,K_2)=0$. Reversing the two modules proves the
other vanishing.

Their direct sum is rigid and has underlying projective type
$P_{w_1+w_2}$. The full kernel of the real tensor product has the
same type and is rigid by Corollary
\ref{geo:bijection-and-character}. Both operators lie in the open
orbit of the same irreducible affine operator space, so they are
isomorphic.
\end{proof}

\begin{lemma}\label{geo:F-product}
For finite-dimensional graded $B$-modules,
$F_{K_1\oplus K_2}=F_{K_1}F_{K_2}$.
\end{lemma}

\begin{proof}
For a submodule $N\subset K_1\oplus K_2$, record
$N_1=N\cap K_1$ and its image $N_2\subset K_2$. Once these are
fixed, $N/N_1$ is the graph of a unique $B$-map
$N_2\to K_1/N_1$. Conversely, each such map gives a submodule with
that intersection and image. The fibers are therefore the affine
spaces $\Hom_B^0(N_2,K_1/N_1)$.

On the product of the two quiver Grassmannians, this Hom space is
the kernel of a morphism of vector bundles: write a homogeneous
linear map between the universal graded bundles and impose the
finitely many equations of commuting with the arrows. Stratify by
the ranks of those equations. On each stratum its kernel is a
vector bundle, so the fibers have Euler characteristic one and
Euler characteristic is multiplicative. Summing over strata and
over $\dim N_1+\dim N_2=e$ gives the coefficient of $y^e$ in the
claimed identity.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:rigid-real-main} and
\ref{thm:character-main}]
The bijection and exact character formula are Corollary
\ref{geo:bijection-and-character}. It remains to identify prime
objects.

Suppose a frozen-free real simple factors as a tensor product of
two nontrivial simples $L(m_1)$ and $L(m_2)$. Applying the
only-if direction of \cite[Theorem~1.1]{H10} to the four factors
in the square of this product shows that each factor is real.
Column minima show that both are frozen-free: a zero entry of
$w_1+w_2$ is a zero entry of each nonnegative vector. Proposition
\ref{geo:orthogonality} identifies its full kernel with
$K_1\oplus K_2$. Both summands are nonzero, since their highest
monomials are nontrivial, and neither contains a full interval.
Proposition~\ref{op:normalized-lift} then gives a nontrivial
decomposition of the associated rigid categorical object.

Conversely, decompose a normalized rigid lift as
$K=K_1\oplus K_2$ with two nonzero summands. Each summand is
rigid. Its underlying projective multiplicities are nonnegative,
and the zero column minima of their sum force zero column minima
for each. Theorem~\ref{geo:rigid-simple} supplies real simples
$L(m_1)$ and $L(m_2)$ with $m=m_1m_2$. Their full characters and
Lemma~\ref{geo:F-product} give
\[
 \chi_q L(m_1)\,\chi_q L(m_2)=\chi_q L(m).
\]
Injectivity of the $q$-character map \cite{FR99} identifies the
corresponding Grothendieck classes. A tensor product with the class
of one simple has length one, so
$L(m_1)\otimes L(m_2)\simeq L(m)$. Both factors are nontrivial
because $K_1,K_2$ are nonzero. Indecomposability of the categorical
object is equivalent to that of its normalized lift by
Proposition~\ref{op:normalized-lift}. Thus primality is equivalent
to indecomposability, completing both theorems.
\end{proof}

\section{A counterexample for truncated shifted algebras}\label{tr:section}

In this section the Cartan matrix and symmetrizing integers are
\begin{equation}\label{tr:cartan}
 C=\begin{pmatrix}2&-1\\-3&2\end{pmatrix},\qquad (d_1,d_2)=(3,1),
 \qquad q_i=q^{d_i}.
\end{equation}
Thus vertex 1 is long. A rational $\ell$-weight is a pair of nonzero rational
functions regular and nonzero at zero. Its normalization divides each
component by its value at zero. For $b\in\C^*$, let $z_{i,b}$ have component
$1-bx$ at $i$ and component 1 at the other vertex. We abbreviate
$z_{i,q^k}$ to $z_{i,k}$. All products of these symbols below have finite
support. Define the normalized truncation roots by
\begin{equation}\label{tr:roots}
 a_{1,k}=\frac{z_{1,k}z_{1,k+6}}{z_{2,k+3}},\qquad
 a_{2,k}=\frac{z_{2,k}z_{2,k+2}}
 {z_{1,k-1}z_{1,k+1}z_{1,k+3}}.
\end{equation}
The same formulas with $q^k$ replaced by $b$ define $a_{i,b}$ on every
$q^{\Z}$-orbit. We write $\Psi\preceq P$ when $P/\Psi$ is a product of
nonnegative integral powers of the $a_{i,b}$.

\subsection{Polynomial truncations and the finite-chain assertion}

Let $P=(P_i(x))$ have polynomial components with constant term 1, put
$\lambda_i=\deg P_i$, and let
\begin{equation}\label{tr:shift}
 \mu_i=\lambda_i-\sum_j a_jc_{ji},\qquad a_j\in\N.
\end{equation}
In the adjoint shifted algebra, the invertible generators $\phi_i^\pm$
and the auxiliary series $A_i^\pm$ satisfy
\begin{equation}\label{tr:adjoint-constant}
 A_{i,0}^+=(\phi_i^+)^{-1},\qquad
 A_{i,0}^-=z_i'(\phi_i^-)^{-1},\qquad
 \prod_j(z_j')^{c_{ji}}=\operatorname{lc}(P_i).
\end{equation}
Here $\operatorname{lc}(P_i)$ is the leading coefficient, and the two
Cartan leading terms are $\prod_j(\phi_j^+)^{c_{ji}}$ and
$\prod_j(\phi_j^-)^{c_{ji}}$, respectively. The positive Cartan recursion is
\begin{equation}\label{tr:cartan-recursion}
 \psi_i^+(x)=P_i(x)
 \frac{\displaystyle\prod_{j\ne i}\prod_{p=1}^{-c_{ji}}
 A_j^+(q_j^{c_{ji}+2p}x)}{A_i^+(x)A_i^+(q_i^2x)}.
\end{equation}
An empty product is 1. Hernandez's polynomial truncation imposes
\begin{equation}\label{tr:truncation-relations}
 \begin{gathered}
 A_i^+(x)\in U[x],\quad \deg A_i^+=a_i,\qquad
 A_i^-(x)\in U[x^{-1}],\quad \deg_{x^{-1}}A_i^-=a_i,\\
 A_{i,0}^+A_{i,0}^-=(-q_i)^{a_i},\qquad
 A_i^+(x)=(xq_i^{-1})^{a_i}A_i^-(x).
 \end{gathered}
\end{equation}
We use the original algebra of \cite[Definition 10.3]{H23}. In
\eqref{tr:truncation-relations}, $U$ denotes that quotient, and the degree
conditions include invertible extreme coefficients.

Let $Q(P)$ be the set of normalized highest $\ell$-weights of its simple
objects in shifted category $\cO$, allowing every $\mu$ in
\eqref{tr:shift}. On a highest vector the commuting coefficients of
$A_i^+$ have a common polynomial eigenvalue with nonzero constant term.
Factoring these polynomials in \eqref{tr:cartan-recursion} gives
\begin{equation}\label{tr:necessary-order}
 \Psi\in Q(P)\quad\Longrightarrow\quad
 P/\Psi=\prod_{i,b}a_{i,b}^{n_{i,b}},\qquad n_{i,b}\in\N.
\end{equation}
The root of an $A_i^+$ eigenpolynomial is counted with its algebraic
multiplicity. This is also the order statement of
\cite[Theorem 11.9]{H23}.

Let $\chi(P)$ denote the mixed character of \cite[Section 11]{HICM26}.
It is multiplicative in the linear factors of $P$.
Write $P\longrightarrow\Psi$ if its support contains
the normalized weight $\Psi$. These labels suppress the constant parts,
as in \cite[Remark 10.3]{HICM26}; the full constants are fixed by
\eqref{tr:adjoint-constant} and \eqref{tr:truncation-relations}.
Conjecture 11.4 asserts
\begin{enumerate}[label=(\roman*)]
 \item $P\longrightarrow\Psi$ implies $\Psi\in Q(P)$;
 \item if $\Psi\in Q(P)$, there are polynomial parameters
 $P=P_0,P_1,\ldots,P_N$ with $P_j\longrightarrow P_{j+1}$ and
 $P_N\longrightarrow\Psi$.
\end{enumerate}
The argument below applies to any character assignment multiplicative in
the linear factors and satisfying these two assertions.

Set
\begin{equation}\label{tr:data}
 P_L=z_{2,-3},\qquad P_R=z_{2,1},\qquad P=P_LP_R,\qquad
 t=\frac{z_{1,-6}z_{1,-4}z_{1,0}z_{1,2}z_{2,-3}}
 {z_{2,-7}z_{2,-1}}.
\end{equation}
Multiplying the three expressions in \eqref{tr:roots} gives
\begin{equation}\label{tr:three-roots}
 \frac{P}{t}=a_{1,-8}a_{2,-7}a_{2,-1}.
\end{equation}
We will prove
\begin{equation}\label{tr:three-properties}
 t\in Q(P),\qquad t\notin Q(P_L)Q(P_R),\qquad
 P'\preceq P\text{ and }P'\text{ polynomial}\ \Longrightarrow\ P'=P.
\end{equation}

\subsection{Root independence and polynomial isolation}

\begin{lemma}\label{tr:independence}
The truncation roots $a_{i,b}$ are multiplicatively independent among
finite products.
\end{lemma}
\begin{proof}
Different $q^{\Z}$-orbits of $b$ do not share a linear factor, since $q$ is
not a root of unity. Fix one orbit and encode a finite exponent sequence by
a Laurent polynomial in $s$, with multiplication by $s$ shifting an index
by one. The map from root exponents to linear-factor exponents is
\[
 M(s)=\begin{pmatrix}
 1+s^6&-(s^{-1}+s+s^3)\\-s^3&1+s^2
 \end{pmatrix}.
\]
Its determinant is
\[
 (1+s^6)(1+s^2)-s^3(s^{-1}+s+s^3)=1-s^4+s^8.
\]
This is nonzero in the integral domain $\Z[s,s^{-1}]$. Multiplication by
the adjugate shows that $M(s)f=0$ implies $f=0$. Apply this to each of the
finitely many orbits present in a relation.
\end{proof}

\begin{lemma}\label{tr:isolation}
The only polynomial parameter $P'$ with $P'\preceq P$ is $P$.
\end{lemma}
\begin{proof}
On the component containing the even long indices and odd short indices,
assign the following nonnegative weights to the linear factors, periodically
with period 24:
\begin{center}
\small
\begin{tabular}{c|rrrrrrrrrrrr}
$k$&0&2&4&6&8&10&12&14&16&18&20&22\\ \hline
$w(z_{1,k})$&0&2&1&5&4&6&6&4&5&1&2&0\\
$w(z_{2,k+1})$&0&4&5&6&10&7&10&6&5&4&0&3
\end{tabular}
\end{center}
For all even $k$ the table gives
\[
 w(z_{1,k})+w(z_{1,k+6})-w(z_{2,k+3})=1,
\]
and, for all odd $k$, it gives
\[
 w(z_{2,k})+w(z_{2,k+2})-
 w(z_{1,k-1})-w(z_{1,k+1})-w(z_{1,k+3})=1.
\]
Each identity follows for the twelve residue classes by reading the table;
periodicity covers every integer. On the opposite parity component, and
on every other $q^{\Z}$-orbit, assign the constant weights 3 at the long
vertex and 5 at the short vertex. The two root weights there are
$2\cdot3-5=1$ and $2\cdot5-3\cdot3=1$. Thus $w(a_{i,b})=1$ for every
truncation root, while $w(P)=w(z_{2,21})+w(z_{2,1})=0$.

If $P/P'=\prod a_{i,b}^{n_{i,b}}$, put $N=\sum n_{i,b}$. Every linear
factor of the polynomial tuple $P'$ has nonnegative multiplicity and
nonnegative weight. Consequently
\[
 0\le w(P')=w(P)-N=-N.
\]
It follows that every $n_{i,b}$ is zero and $P'=P$.
\end{proof}

\subsection{A geometric simple module}

We first construct a simple over the geometric algebra and compute its
entire support. The fixed-point and completed-localization constructions
used here are those of \cite[Sections 2--4]{VV25}.

In the $D_4$ unfolding of \eqref{tr:cartan}, retain the short center $c$
and the long leaf $a$ of residue $4$ modulo $6$. Put
\[
 V_c=\C^2,\qquad V_a=\C,\qquad W_c=\C^2,\qquad W_a=0.
\]
The nonzero arrow is $c\to a$. Hence the representation space is
\[
 N=\Hom(W_c,V_c)\oplus\Hom(V_c,V_a)\simeq\mathbb A^6.
\]
Write its coordinates as $A=(A_L,A_R)$ and $B$, where $A_L,A_R\in\C^2$
and $B\in(\C^2)^*$. The original flavor and gauge cocharacters are
\begin{equation}\label{tr:cocharacters}
 \rho_2=(-5/2,-1/2),\qquad
 \gamma_1=-4/3,\qquad \gamma_2=(-7/2,-1/2).
\end{equation}
The flavor index is $2d_i+2d_i\rho_{i,s}$, so the two framing factors are
$z_{2,-3}$ and $z_{2,1}$. The gauge index is $2d_i\gamma_{i,s}$, giving
$-8$ at the long vertex and $-7,-1$ at the short vertex.

The short-vertex regrading following \cite[(3.1.72)]{VV25} subtracts 2
from its geometric degrees. Thus the red degrees are $-7,-3$, and the
target black degrees are
\begin{equation}\label{tr:target-loading}
 c(-9),\quad a(-8),\quad c(-3).
\end{equation}
The original torus characters remain those of \eqref{tr:cocharacters}.
The flag conditions in these degrees are
\begin{equation}\label{tr:flag-conditions}
 A(W^{\le k})\subseteq F^{\le k},\qquad
 B(F^{\le k})\subseteq F^{<k}.
\end{equation}
They can also be checked before regrading: the first framing vector has
degree $-5$ and must lie in the center line of degree $-7$; the arrow
condition is $B(V_c^{\le k})\subset V_a^{<k-1}$. At $k=-7$ the long
degree $-8$ is excluded by the strict inequality, so $B$ kills that line.
At $k=-1$ it is allowed.

For \eqref{tr:target-loading}, the variety of flags over $N$ is therefore
\begin{equation}\label{tr:small-resolution}
 X=\{(L,A_L,A_R,B):L\in\mathbb P(V_c),\ A_L\in L\subseteq\ker B\}.
\end{equation}
The choices for $A_L,A_R,B$ over $L$ have dimensions $1,2,1$. Thus $X$
is a rank-four vector bundle on $\mathbb P^1$, smooth of dimension 5.
Its projective projection has image
\[
 Z=\{BA_L=0\}\subset N.
\]
The equation $b_1a_1+b_2a_2=0$ is irreducible. Its singular locus is
$S=\{A_L=B=0\}\simeq\mathbb A^2_{A_R}$, of codimension 3 in $Z$.
Away from $S$, the line is $\C A_L$ if $A_L\ne0$ and $\ker B$ if
$B\ne0$; these agree when both are defined. Over $S$ the fiber is
$\mathbb P^1$. The map is small since $3>2\dim\mathbb P^1$. Consequently
\begin{equation}\label{tr:small-ic}
 \pi_*\C_X[5]=\IC_Z.
\end{equation}
The local system on the smooth locus of $Z$ has rank one and is constant.

For each loading $\nu$, let
$K_\nu=(\pi_\nu)_*\C_{X_\nu}[\dim X_\nu]$. The convolution algebra is
the locally unital sum of the equivariant groups
$\Ext_G^\bullet(K_\nu,K_{\nu'})$, with
$G=\GL(V_c)\times\GL(V_a)$. The decomposition theorem expresses each
$K_\nu$ as a finite sum of shifted simple perverse sheaves. After these
decompositions, a morphism has a well-defined perverse Ext degree; negative
degrees vanish and degrees add under composition. Quotienting by positive
perverse Ext degrees leaves matrix algebras on the multiplicity spaces of
the simple perverse summands. The block belonging to $\IC_Z$ therefore
defines a simple module $S_Z$ and
\begin{equation}\label{tr:support-ic}
 e_\nu S_Z\ne0\quad\Longleftrightarrow\quad
 \IC_Z\text{ occurs, up to shift, in }K_\nu.
\end{equation}
Indeed, the degree-zero maps between its copies supply every matrix unit,
so any nonzero vector generates the multiplicity module. This also proves
the assertion for the locally unital direct sum over all loadings. Each
individual multiplicity space is finite dimensional. The construction is
the convolution--Ext description of \cite[Proposition 5.1 and Theorem
5.2]{Ginzburg98}. Positive-degree equivariant parameters act by positive
perverse Ext and annihilate $S_Z$. In particular this is a nilpotent module
for the completed-localization correspondence.

The module descends through the full cyclotomic ideal. To see this, set
\[
 U=\{(A,B):\det A\ne0, B\ne0\}\subset N.
\]
The set $U\cap Z$ is dense and nonempty; it contains $A=1$, $B=(0,1)$.
At every point of $U$, the framing generates $V_c\oplus V_a$. A loading
with a black degree greater than the maximum red degree $-3$ would give a
proper subspace $F^{\le-3}$ containing $A(W_c)$ and stable under $B$.
But $A(W_c)=V_c$ and $B(V_c)=V_a$, so this is impossible. Hence
$X_\nu|_U$ is empty for every violating loading. Since $\IC_Z|_U\ne0$,
\eqref{tr:support-ic} shows that every such $e_\nu$, and its generated
two-sided ideal, annihilates $S_Z$. The target loading is integral and its
weight space is nonzero by \eqref{tr:small-ic}; restriction to the integral
idempotent corner is thus a nonzero simple module. This last assertion
follows directly: if $eM\ne0$ and $M$ is simple, then any nonzero
$eAe$-submodule $L\subseteq eM$ satisfies $AL=M$ and
$eAL=eAeL=L$, so $L=eM$.

\begin{lemma}\label{tr:all-loadings}
The supported integral loadings have short degrees $x\le y$ and long
degree $\ell$ precisely as follows:
\begin{equation}\label{tr:loading-inequalities}
 x\le-7<y\le-3,\qquad x\le\ell<y,\qquad
 x,y\text{ odd},\quad \ell\equiv4\pmod6.
\end{equation}
Each supported loading has multiplicity one. Equivalently,
\begin{equation}\label{tr:all-loading-parameters}
 \ell=-8-6n,\quad x=-9-6n-2m,\quad y=-3-2\epsilon,\qquad
 n,m\in\N,\quad \epsilon\in\{0,1\}.
\end{equation}
\end{lemma}
\begin{proof}
If $x=y$, there is no line in the flag. Its image is a linear subspace
obtained by setting whole framing columns or $B$ to zero. If that subspace
meets $U$, the image is $N$ and its only simple summand is $\IC_N$.
Thus $\IC_Z$ cannot occur.

Suppose $x<y$ and denote the center line by $L$. Nonemptiness over $U$
forces $x\le-7$, $y\le-3$, and $\ell<y$. The first inequality prevents
$A_L=0$, the second prevents the two independent framing columns from
being confined to $L$, and the third prevents $B=0$. The right column is
then free. The four possible remaining conditions are
\begin{center}
\small
\begin{tabular}{cccl}
\toprule
Framing&Arrow&Condition on $L$&Map over $U$\\
\midrule
$y\le-7$&$\ell<x$&none&$U\times\mathbb P^1\to U$\\
$-7<y$&$\ell<x$&$A_L\in L$&isomorphism onto $U$\\
$y\le-7$&$x\le\ell$&$BL=0$&isomorphism onto $U$\\
$-7<y$&$x\le\ell$&$A_L\in L\subseteq\ker B$&isomorphism onto $U\cap Z$\\
\bottomrule
\end{tabular}
\end{center}
In the first three rows the direct image over the smooth connected set
$U$ is a sum of shifts of its constant sheaf. It cannot contain a summand
with proper support $U\cap Z$. In the fourth row the global variety is
exactly \eqref{tr:small-resolution}, and \eqref{tr:small-ic} gives
multiplicity one. This proves \eqref{tr:loading-inequalities}. The allowed
odd values of $y$ are $-5,-3$. The congruence for $\ell$ then gives
$\ell=-8-6n$, and the odd values $x\le\ell$ give
$x=\ell-1-2m$. These are \eqref{tr:all-loading-parameters}.
\end{proof}

The completed-localization isomorphism
\cite[Theorem 4.3.1]{VV25} now transfers $S_Z$ to the completed geometric
algebra. Restriction to the original algebra preserves simplicity.
A vector and its image under a
chosen completed action involve finitely many generalized Cartan
blocks. Smoothness makes the action on each source block factor through
a finite quotient by a Cartan-ideal power. Density gives an
uncompleted representative modulo these powers in the chosen target
blocks. Its action has finite support; Chinese remainders in the Cartan
subalgebra retain the chosen output blocks and annihilate the other
output blocks, to their respective nilpotent orders. Thus every
completed image of a vector is already an uncompleted image.
The generated submodule is the same, so simplicity follows. This is the
comparison of \cite[Proposition 4.2.9]{VV25}; all its support bounds are
explicit here. In the original cocharacter coordinates,
\[
 \sum_{i,s}d_i\gamma_{i,s}=-8-6n-m-\epsilon\le-8.
\]

\subsection{The current action and the polynomial relations}

Let $\mathfrak A=\mathcal A_\mu^\rho$ be the specialized
$K$-theoretic Coulomb algebra of \cite[Sections 3.2 and 4.2]{VV25},
with determinant covers, $\lambda=(0,2)$, $\mu=(4,-1)$, and the flavor
cocharacter \eqref{tr:cocharacters}. We construct the shifted action
in this unlocalized algebra. The gauge dimensions are $a_1=1,a_2=2$,
and the orientation is $2\to1$. Put $D_i=\det(V_i)^{1/2}$ and
$\check z_{i,s}=q^{2d_i\rho_{i,s}}$. Let $S_{i,N}$ and $Q_{i,N}$
be the classes of the $N$th
tautological line powers on the negative and positive minuscule
correspondences, respectively, for $N\in\Z$.

For the following calculation define
\[
 J_i^- =\prod_{j\to i}D_j^{-c_{ji}},\qquad
 J_i^+ =\prod_{i\to j}D_j^{-c_{ji}},\qquad
 b_i=-\sum_{i\to j}a_jc_{ji},\qquad
 \eta_i=-\sum_{i\to j}a_jc_{ij}.
\]
In the present orientation these are
\[
 (J_1^-,J_1^+,b_1,\eta_1)=(D_2^3,1,0,0),\qquad
 (J_2^-,J_2^+,b_2,\eta_2)=(1,D_1,1,3).
\]
Define currents, for all $r\in\Z$, by
\begin{equation}\label{tr:geometric-currents}
 \begin{aligned}
 \widehat E_{i,r}&=(-1)^{a_i+1}(J_i^-)^{-1}
 q_i^{2(r+a_i)}S_{i,r+a_i},\\
 \widehat F_{i,r}&=(-1)^{b_i+1}q_i^{\eta_i-1}J_i^+
 q_i^{2(r-b_i)}Q_{i,r-b_i}.
 \end{aligned}
\end{equation}
Explicitly,
\begin{equation}\label{tr:g2-currents}
 \begin{array}{ll}
 \widehat E_{1,r}=q^{6r+6}D_2^{-3}S_{1,r+1},&
 \widehat F_{1,r}=-q^{6r-3}Q_{1,r},\\
 \widehat E_{2,r}=-q^{2r+4}S_{2,r+2},&
 \widehat F_{2,r}=q^{2r}D_1Q_{2,r-1}.
 \end{array}
\end{equation}
The Drinfeld generators will act by
$x_{i,r}^+=(q_i-q_i^{-1})^{-1}\widehat E_{i,r}$ and
$x_{i,r}^-=(q_i-q_i^{-1})^{-1}\widehat F_{i,r}$.

To check all relations, use the faithful geometric embedding of
\cite[Lemma 5.1.2]{VV25}. Let $w_{i,s}$ be the gauge characters and let
$T_{i,s}$ be the difference shifts, so
\[
 T_{i,s}w_{j,t}^{1/2}
 =q_i^{\delta_{ij}\delta_{st}}w_{j,t}^{1/2}T_{i,s}.
\]
Define the following finite products:
\begin{align*}
 B_i(x)&=\prod_s(1-w_{i,s}x),&
 W_{i,s}&=\prod_{t\ne s}(1-w_{i,t}/w_{i,s}),\\
 W_{i,s}^-&=\prod_{j\to i}\prod_t\prod_{p=1}^{-c_{ji}}
 (1-q_j^{c_{ji}+2p}w_{j,t}/w_{i,s}),\\
 W_{i,s}^+&=\prod_{i\to j}\prod_t\prod_{p=1}^{-c_{ji}}
 (1-q_i^{-2}q_j^{c_{ji}+2p}w_{j,t}/w_{i,s}),&
 Z_i(u)&=P_i(u^{-1}).
\end{align*}
The embedding sends the geometric classes to
\begin{align}
 \iota(S_{i,N})&=-(-q_i^2)^{-a_i}
 \sum_s(q_i^{-2}w_{i,s})^{N-a_i}D_i^2
 \frac{Z_i(w_{i,s})W_{i,s}^-}{W_{i,s}}T_{i,s}^{-1},
 \label{tr:S-image}\\
 \iota(Q_{i,N})&=(-q_i^2)^{b_i}q_i^{-\eta_i}
 \sum_s w_{i,s}^{N+b_i}(J_i^+)^{-2}
 \frac{W_{i,s}^+}{W_{i,s}}T_{i,s}.
 \label{tr:Q-image}
\end{align}
All factors in $J_i^\pm$ have color different from $i$, and thus commute
with the color-$i$ shifts. Substituting $N=r+a_i$ and $N=r-b_i$ gives
\begin{align}
 \iota(\widehat E_{i,r})&=D_i^2(J_i^-)^{-1}
 \sum_s w_{i,s}^r\frac{Z_i(w_{i,s})W_{i,s}^-}{W_{i,s}}T_{i,s}^{-1},
 \label{tr:E-image}\\
 \iota(\widehat F_{i,r})&=-q_i^{-1}(J_i^+)^{-1}
 \sum_s(q_i^2w_{i,s})^r\frac{W_{i,s}^+}{W_{i,s}}T_{i,s}.
 \label{tr:F-image}
\end{align}
The scalar simplifications, valid for every integer $r$, are
\begin{align*}
 (-1)^{a_i+1}q_i^{2(r+a_i)}[-(-q_i^2)^{-a_i}]q_i^{-2r}&=1,\\
 (-1)^{b_i+1}q_i^{\eta_i-1}q_i^{2(r-b_i)}
 (-q_i^2)^{b_i}q_i^{-\eta_i}&=-q_i^{2r-1}.
\end{align*}
In \cite[Theorem 7.1]{FT19}, set its quantum parameter equal to $q$ and
its flavor variables to $\mathsf z_{i,s}=q_i\check z_{i,s}$. Its framing
polynomial is then
$\prod_s(1-q_i\mathsf z_{i,s}/u)=\prod_s(1-q_i^2\check z_{i,s}/u)=Z_i(u)$.
The incoming and outgoing factors are the ones above, and its current
scalars satisfy
\[
 (q_i-q_i^{-1})\frac{-q_i}{1-q_i^2}=1,\qquad
 (q_i-q_i^{-1})\frac{1}{1-q_i^2}=-q_i^{-1}.
\]
Thus the images of $x_{i,r}^\pm$ are exactly those in that theorem.
Its scope is every coweight satisfying \eqref{tr:shift}
\cite[Section 7(i)]{FT19}. The complete Drinfeld and Serre relations
therefore hold after the faithful embedding and hence in $\mathfrak A$.
The calculation takes place with universal gauge variables. The freeness
in \cite[Proposition 3.2.2(a)]{VV25} permits the identities to be checked
after scalar localization. Clearing scalar denominators then specializes
them to every non-root-of-unity $q$.

The two Cartan expansions are those of the rational functions
\begin{equation}\label{tr:geometric-cartan}
 \Psi_i(x)=K_iP_i(x)
 \frac{\displaystyle\prod_{j\ne i}\prod_{p=1}^{-c_{ji}}
 B_j(q_j^{c_{ji}+2p}x)}{B_i(x)B_i(q_i^2x)},\qquad
 K_i=D_i^2\prod_{j\ne i}D_j^{c_{ji}}.
\end{equation}
Their coefficients lie in the gauge representation ring because the
extreme coefficients of the denominators are invertible determinant
characters.

\begin{lemma}\label{tr:surjective}
The current action just constructed maps onto $\mathfrak A$.
\end{lemma}
\begin{proof}
The leading Cartan terms are $K_1=D_1^2D_2^{-3}$ and
$K_2=D_1^{-1}D_2^2$. Hence
\begin{equation}\label{tr:determinant-recovery}
 D_1=K_1^2K_2^3,\qquad D_2=K_1K_2^2.
\end{equation}
For $m\ge1$, put $p_{i,m}=\sum_s w_{i,s}^m$. Multiplying the coefficient
of $x^m$ in $\log(\Psi_i/(K_iP_i))$ by $m$ gives two linear equations in
$p_{1,m},p_{2,m}$, with matrix
\[
 \begin{pmatrix}
 1+q^{6m}&-(q^{-m}+q^m+q^{3m})\\
 -q^{3m}&1+q^{2m}
 \end{pmatrix}.
\]
Its determinant is $1-q^{4m}+q^{8m}$. If this vanished, multiplication by
$1+q^{4m}$ would give $1+q^{12m}=0$, contrary to the assumption on $q$.
Both power sums therefore belong to the image. Newton identities and
\eqref{tr:determinant-recovery} recover the symmetric gauge polynomials
and their inverse determinants. For these dimensions it suffices to use
$m=1$ for color 1 and $m=1,2$ for color 2.

Equations \eqref{tr:geometric-currents} then recover every $S_{i,N}$ and
$Q_{i,N}$, since their prefactors are invertible and $r$ ranges over
$\Z$. The geometric generation in the proof of
\cite[Proposition 4.2.2]{VV25} uses the gauge representation ring and
all representation-ring decorations of the positive and negative minuscule
correspondences. Such decorations are generated over the symmetric gauge
ring by powers of the singled-out tautological line. Explicitly, in the
$\GL_2$ factor, if its two characters are $x,y$ and $D_2^2=xy$, then
\[
 x^uy^vD_2^w=D_2^{2v+w}x^{u-v}\qquad(u,v,w\in\Z).
\]
The $\GL_1$ assertion is immediate. Thus every required decoration is
already in the image. The generation statement follows in the source from
signed basic cocharacters in the abelianized algebra (Lemma 4.2.4), passage
to the Iwahori algebra with the nil-Hecke algebra (Lemma 4.2.5), and the
full spherical idempotent (Lemma 4.2.3). It proves the asserted
surjectivity.
\end{proof}

Choose $z'=(q^{-6},q^{-4})$. Then
$\prod_j(z_j')^{c_{ji}}=\operatorname{lc}(P_i)$, namely $1,q^{-2}$.
Install the adjoint generators by
\begin{equation}\label{tr:adjoint-action}
 \phi_i^+=D_i,\qquad
 \phi_i^-=z_i'(-q_i)^{-a_i}D_i^{-1}.
\end{equation}
Their quasi-commutations follow from the displayed shift relation. At zero
the leading Cartan relation is $K_i=\prod_j(\phi_j^+)^{c_{ji}}$.
At infinity \eqref{tr:geometric-cartan} has leading coefficient
\[
 \operatorname{lc}(P_i)
 \prod_j(-q_j)^{-a_jc_{ji}}D_j^{-c_{ji}}
 =\prod_j(\phi_j^-)^{c_{ji}}.
\]
For a neighbor with $-c_{ji}=r$, the exponent calculation uses
$\sum_{p=1}^r(-r+2p)=r$; the denominator contributes
$q_i^{2a_i}D_i^4$. These account for every sign and power.
The auxiliary polynomials are
\begin{equation}\label{tr:A-polynomials}
 A_i^+(x)=D_i^{-1}\prod_s(1-w_{i,s}x),\qquad
 A_i^-(x)=(-q_i)^{a_i}D_i\prod_s(1-w_{i,s}^{-1}x^{-1}).
\end{equation}
They give \eqref{tr:cartan-recursion}, and their constants are precisely
\eqref{tr:adjoint-constant}. Since $\prod_s w_{i,s}=D_i^2$,
\[
 (xq_i^{-1})^{a_i}(-q_i)^{a_i}D_i
 \prod_s(1-w_{i,s}^{-1}x^{-1})
 =D_i^{-1}\prod_s(1-w_{i,s}x).
\]
Together with $A_{i,0}^+A_{i,0}^-=(-q_i)^{a_i}$, this proves all
relations \eqref{tr:truncation-relations}. The action thus factors through
the specified Hernandez polynomial truncation.

\subsection{The highest weight and category \texorpdfstring{$\cO$}{O}}

On the target loading, $D_1=D_2=q^{-4}$. Substitution in
\eqref{tr:geometric-cartan} gives
\begin{equation}\label{tr:actual-highest}
 \begin{aligned}
 \Psi_{*,1}(x)&=q^4(1-q^{-6}x)(1-q^{-4}x)(1-x)(1-q^2x),\\
 \Psi_{*,2}(x)&=q^{-4}
 \frac{1-q^{-3}x}{(1-q^{-7}x)(1-q^{-1}x)}.
 \end{aligned}
\end{equation}
Its shift is $(4,-1)$ by \eqref{tr:shift}. At infinity the leading
coefficients are $(q^{-4},-q)$; at zero they are $(q^4,q^{-4})$.
Their products are $(1,-q^{-3})$. Formula \eqref{tr:adjoint-action}
gives $\phi^+=(q^{-4},q^{-4})$ and
$\phi^-=(-q^{-5},q^{-2})$, in agreement with both Cartan leading terms.

The normalized ordinary inverse $q$-character root satisfies
\begin{equation}\label{tr:ordinary-telescope}
 (A^{\mathrm{ord}}_{i,q^k})^{-1}
 =a_{i,k}/a_{i,k-2d_i}.
\end{equation}
For full $\ell$-weights the constants in this ratio are
$(q^{-6},q^3)$ for $i=1$ and $(q^3,q^{-2})$ for $i=2$.
These follow either from \eqref{tr:geometric-cartan} or from the Cartan
action of a negative Drinfeld generator. In the original gauge indices,
Lemma~\ref{tr:all-loadings} gives
\[
 (1,-8-6n),\quad(2,-7-6n-2m),\quad(2,-1-2\epsilon).
\]
Let $\Psi_{n,m,\epsilon}$ denote the full $\ell$-weight of this loading.
Telescoping \eqref{tr:ordinary-telescope} gives
\begin{equation}\label{tr:full-support-ratio}
 \frac{\Psi_{n,m,\epsilon}}{\Psi_*}
 =\prod_{r=0}^{n-1}(A^{\mathrm{ord}}_{1,q^{-8-6r}})^{-1}
 \prod_{s=0}^{3n+m-1}(A^{\mathrm{ord}}_{2,q^{-7-2s}})^{-1}
 (A^{\mathrm{ord}}_{2,q^{-1}})^{-\epsilon}.
\end{equation}
Thus its ordinary Cartan weight is
\begin{equation}\label{tr:ordinary-weight}
 (q^{4+3n+3m+3\epsilon}, q^{-4-3n-2m-2\epsilon}).
\end{equation}
A fixed such weight determines $n$ and $m+\epsilon$, since the two
linear forms have independent coefficient vectors and $q$ is not a root
of unity. Its multiplicity is at most 2. When both values of $\epsilon$
occur, their normalized weights differ: the exponent of $z_{2,1}$ is
$\epsilon$. Every individual $\ell$-weight space is therefore one
dimensional by Lemma~\ref{tr:all-loadings}.

All ordinary weights are below the target by
\eqref{tr:full-support-ratio}, and each ordinary weight space is finite
dimensional. The positive and negative Cartan leading operators differ,
after inversion, by the fixed central scalars computed above. Hence the
module belongs to Hernandez's category $\cO_{(4,-1)}$. The target is the
unique maximal ordinary weight, so every positive Drinfeld current kills
its one-dimensional weight space. Lemma~\ref{tr:surjective} makes the
pullback of the geometric simple simple. A nonzero target vector thus
generates $L(\Psi_*)$. Equations \eqref{tr:A-polynomials} show that it is
an object of the polynomial truncation at $P$. Normalizing
\eqref{tr:actual-highest} gives $t$ in \eqref{tr:data}, proving
\begin{equation}\label{tr:actuality}
 t\in Q(P).
\end{equation}

\subsection{Excluding a product of the two one-factor parameters}

We need a polynomiality statement at a vector highest for one color. Its
proof also specifies the mode convention. Put
$[A,B]_s=AB-sBA$.

\begin{lemma}\label{tr:color-polynomial}
Let $M$ be a module over a polynomial truncation. Suppose that $v$ is a
common Cartan eigenvector killed by $x_{i,0}^+$, that its rational Cartan
eigenvalue is $\Psi_i(x)$, and that the eigenvalue of $A_i^+(x)$ on $v$ is
$a_i(x)$. Then $a_i(x)\Psi_i(x)$ is a polynomial.
\end{lemma}
\begin{proof}
Define
\[
 x_i^{-,+}(x)=-\sum_{r>0}x_{i,r}^-x^r,\qquad
 C_i(x)=(q_i-q_i^{-1})x_i^{-,+}(x)A_i^+(x)
 =\sum_{r>0}C_{i,r}x^r.
\]
The Cartan--current relation
\cite[(11.24)]{H23} is
\[
 (w-x)[A_i^+(x),C_i(w)]_{q_i}
 =(q_i-q_i^{-1})
 \bigl(xC_i(w)A_i^+(x)-wC_i(x)A_i^+(w)\bigr).
\]
Its coefficient of $w$ gives
\[
 -x[A_i^+(x),C_{i,1}]_{q_i^{-1}}
 =-(q_i-q_i^{-1})C_i(x)A_{i,0}^+.
\]
Since $A_i^+$ is polynomial and $A_{i,0}^+$ is invertible, $C_i(x)$ is
polynomial as an operator. Now $A_i^+(x)v=a_i(x)v$ and
$x_{i,0}^+v=0$. The positive--negative current commutator yields
\[
 x_{i,0}^+C_i(x)v
 =-a_i(x)\left(
 \Psi_i(x)-\Psi_{i,0}^+
 -\sum_{0<r\le\mu_i}\Psi_{i,r}^-x^r\right)v.
\]
The sum is empty if $\mu_i\le0$. The left side and the subtracted terms
on the right are polynomial. Since $v\ne0$, so is $a_i(x)\Psi_i(x)$.
\end{proof}

\begin{proposition}\label{tr:product-exclusion}
The element $t$ does not belong to $Q(P_L)Q(P_R)$.
\end{proposition}
\begin{proof}
Suppose that $t=uv$ with $u\in Q(P_L)$ and $v\in Q(P_R)$.
By \eqref{tr:necessary-order}, \eqref{tr:three-roots}, and
Lemma~\ref{tr:independence}, the roots assigned to the left factor have
the form
\[
 P_L/u=a_{1,-8}^{a}a_{2,-7}^{b}a_{2,-1}^{c},\qquad
 a,b,c\in\{0,1\}.
\]
The normalized $A_i^+$ eigenpolynomials on its highest vector are
$(1-q^{-8}x)^a$ and $(1-q^{-7}x)^b(1-q^{-1}x)^c$.
By \eqref{tr:cartan-recursion}, the exponents of $A_i^+u_i$ at
$(2,1)$, $(1,-2)$, and $(2,-5)$ are, respectively,
\[
 -c,\qquad c-a,\qquad a-b.
\]
For example, at $(2,1)$ the denominator comes only from
$a_{2,-1}^{c}$; at $(1,-2)$ the denominator of $a_{1,-8}^{a}$ and
the numerator contributed by $a_{2,-1}^{-c}$ give $c-a$; at $(2,-5)$
the factors $a_{1,-8}^{-a}$ and $a_{2,-7}^{-b}$ give $a-b$.
Lemma~\ref{tr:color-polynomial} makes these exponents nonnegative.
It follows successively that $c=0$, $a=0$, and $b=0$. Hence $u=P_L$
and the right normalized highest weight is forced to be
\begin{equation}\label{tr:forced-right}
 r=\frac{t}{P_L}=
 \frac{z_{1,-6}z_{1,-4}z_{1,0}z_{1,2}}{z_{2,-7}z_{2,-1}}.
\end{equation}
Its long $A_1^+$ eigenpolynomial is a nonzero scalar times
$1-q^{-8}x$.

Let $v_0$ be a highest vector of a putative simple with this label, and
let $N_2=U_2^-v_0$, where $U_2^-$ is generated by all negative currents
of color 2. Cartan--current commutators make $N_2$ stable under the full
Cartan algebra. The cross-color relation
$[x_{1,s}^+,x_{2,t}^-]=0$ makes every vector in $N_2$ highest for color 1.
The fundamental Cartan commutators in
\cite[proof of Theorem 9.12]{H23} show that $A_1^+$ commutes with
all color-2 currents. Thus its eigenpolynomial throughout $N_2$ remains
\begin{equation}\label{tr:fixed-long-A}
 \kappa(1-q^{-8}x),\qquad \kappa\ne0.
\end{equation}

As a color-2 highest module, $N_2$ has a unique simple highest quotient.
Its normalized highest rational function is
$(1-q^{-7}x)^{-1}(1-q^{-1}x)^{-1}$. By
\cite[Theorems 5.4--5.5 and Example 5.2(iii)]{H23}, that quotient is
the fusion product of the two negative prefundamentals, with its
nonzero highest constant. The rank-one character includes the three-step
prefix of the factor at $-1$, and hence contains the weight lowered by
\begin{equation}\label{tr:three-step-prefix}
 (A^{\mathrm{ord}}_{2,q^{-1}})^{-1}
 (A^{\mathrm{ord}}_{2,q^{-3}})^{-1}
 (A^{\mathrm{ord}}_{2,q^{-5}})^{-1}
 =a_{2,-1}/a_{2,-7}
\end{equation}
after normalization. Indeed, the rank-one negative
prefundamental at an index $k$ has one term for each length $d\ge0$,
whose normalized factor is
$\prod_{j=0}^{d-1}(A^{\mathrm{ord}}_{2,q^{k-2j}})^{-1}$;
taking $d=3$ at $k=-1$ and $d=0$ at $k=-7$ gives the stated term.

The depth-three ordinary weight space of $N_2$ is finite dimensional,
as it lies in the category-$\cO$ module under consideration. Generalized
eigenspaces for the color-2 Cartan operators pass surjectively to the
corresponding quotient space. The nonzero lifted generalized eigenspace
is stable under all commuting Cartan operators, and therefore contains
a common eigenvector. The triangular $q$-character statement
\cite[Theorem 5.11]{H23} restricts its full weight ratio to three
ordinary inverse roots, all of color 2. Its color-2 coordinate determines
the full ratio uniquely. On each spectral $q^\Z$-orbit separately,
for a finite color-2 truncation-root
exponent sequence $h_k$, the color-2 linear-factor exponents are
$h_k+h_{k-2}$. Their vanishing gives $h_k=-h_{k-2}$, whose only
finite-support solution is zero. Combined with the finite difference
in \eqref{tr:ordinary-telescope}, this proves injectivity on finite
ordinary color-2 root products as well.

Consequently the full lifted weight is obtained from \eqref{tr:forced-right}
by \eqref{tr:three-step-prefix}. The contributions to its long coordinate
are
\[
 \frac{z_{1,-4}}{z_{1,2}},\qquad
 \frac{z_{1,-6}}{z_{1,0}},\qquad
 \frac{z_{1,-8}}{z_{1,-2}},
\]
so that coordinate is
\[
 r'_1=\frac{z_{1,-8}z_{1,-6}^{2}z_{1,-4}^{2}}{z_{1,-2}}.
\]
Apply Lemma~\ref{tr:color-polynomial} to its common Cartan eigenvector
at color 1. In view of \eqref{tr:fixed-long-A}, the asserted polynomial
is a nonzero scalar multiple of
\[
 \frac{(1-q^{-8}x)^2(1-q^{-6}x)^2(1-q^{-4}x)^2}{1-q^{-2}x}.
\]
The denominator has no common root with the numerator because $q$ is
not a root of unity. This contradiction proves the proposition.
\end{proof}

\subsection{The finite-chain contradiction}

\begin{proof}[Proof of Theorem~\ref{thm:truncation-main}]
Suppose that assertions (i) and (ii) of Conjecture 11.4 hold. By (i),
every weight in the support of $\chi(P_L)$ belongs to $Q(P_L)$, and every
weight in the support of $\chi(P_R)$ belongs to $Q(P_R)$. Multiplicativity
and Proposition~\ref{tr:product-exclusion} imply that $t$ is absent from
$\chi(P)$.

On the other hand, \eqref{tr:actuality} and (ii) give a finite chain of
polynomial parameters $P=P_0,P_1,\ldots,P_N$ with $t$ in
$\chi(P_N)$. Assertion (i) and \eqref{tr:necessary-order} give
$P_{j+1}\preceq P_j$ for each step. Transitivity gives $P_j\preceq P$,
and Lemma~\ref{tr:isolation} forces $P_j=P$ for every $j$. Hence $t$
belongs to $\chi(P)$, a contradiction.
\end{proof}

\bibliographystyle{alpha}
\bibliography{references}
\end{document}